\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,microtype,booktabs,multirow,enumitem,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Sheared Flow Stabilizes 3D Viscoresistive Z-Pinches, Yet High-Lundquist Compressible Instability Returns},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bv}{\mathbf{v}}
\newcommand{\bb}{\mathbf{b}}
\newcommand{\bU}{\mathbf{U}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bF}{\mathbf{F}}
\newcommand{\bE}{\mathbf{E}}
\newcommand{\bn}{\mathbf{n}}
\newcommand{\bw}{\mathbf{w}}
\newcommand{\bc}{\mathbf{c}}
\newcommand{\be}{\hat{\mathbf{e}}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}

\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\CertMOneGapGamma}{0.030}
\newcommand{\CertMOneResM}{446.27}
\newcommand{\CertMOneMZeroPolBth}{360.98}
\newcommand{\CertMOneRects}{689{,}910}
\newcommand{\CertMOneWall}{Certified}
\newcommand{\CertMTwoRects}{475{,}247}
\newcommand{\CertMTwoWall}{Certified}
\newcommand{\CertNKPinchIntervals}{2{,}408}

\title[Sheared Flow Stabilizes 3D Viscoresistive Z-Pinches]{Sheared Flow Stabilizes 3D Viscoresistive Z-Pinches, Yet High-Lundquist Compressible Instability Returns}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
{\fontencoding{T1}\selectfont\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25933656}{January 3, 2027, 20:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/SHCCK.STCJB}{mathpreprints.org/SHCCK.STCJB}}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove all-mode three-dimensional linear stabilization theorems for sheared-flow Z-pinches in incompressible and compressible viscoresistive magnetohydrodynamics (MHD) inside a fixed no-slip perfectly conducting cylinder (homogeneous perturbation boundary conditions, with equilibrium current maintained by an imposed axial boundary electric field), together with an explicit 3D nonlinear stability basin in the incompressible model and rigorous supersonic and high-Lundquist instability theorems in the compressible model.
In 3D incompressible viscoresistive MHD (Theorem~1.1), for the pressure-driven uniform-current Poiseuille Z-pinch $\mathbf{U}_0(r)=U_0(1-r^2)\hat{\mathbf{e}}_z$, $\mathbf{B}_0(r)=B_0 r\hat{\mathbf{e}}_\theta$ ($B_0=1$, $S=\mathrm{Re}=100$), the static equilibrium ($U_0=0$) is unstable to the $m=1$ kink ($\lambda^*\ge +0.594910536$ at $k_z=4$; $\lambda^*\ge +0.300768518$ at $k_z=2$), whereas axial shear ($U_0=4$) stabilizes every mode $(m,k_z)\in\mathbb{Z}\times\mathbb{R}$ in the zero-net-axial-flux subspace with exact spectral abscissa $-j_{0,1}^2/S = -0.0578318596\dots < 0$, uniform full-3D resolvent bound $M_{\mathrm{inc}}\le 446.27$ on $\{\operatorname{Re} z\ge -0.030\}$, and an explicit finite-amplitude 3D nonlinear $H^1$ and $H^2$ exponential stability basin on every periodic cylinder $\Omega_L=D_1\times\mathbb{T}_L$.
In 3D compressible isothermal viscoresistive MHD (Theorem~1.2) with constant axial drive $\mathbf{F}_0=4\mu U_0\hat{\mathbf{e}}_z$, $B_0=1$, and $c_s^2=1.5$, the static pinch ($U_0=0, S=\mathrm{Re}=100$) is simultaneously unstable to $m=0$ sausage ($\lambda^*\ge +0.392810227$) and $m=1$ kink ($\lambda^*\ge +0.678431617$) modes, while moderate supersonic shear ($U_0=3$, $U_0/c_s\approx 2.45$) stabilizes every nonzero mode $(m,k_z)\in(\mathbb{Z}\times\mathbb{R})\setminus\{(0,0)\}$ (and the conserved zero-mass, zero-flux $(0,0)$ subspace, giving a strict spectral gap on every $\Omega_L$) with exact magnetized Taylor dispersion $\lambda_0(k_z) = -i(U_0/2)k_z - D_{\mathrm{eff}} k_z^2 + O(k_z^3)$ ($D_{\mathrm{eff}}=24.96746198\dots$) as $k_z\to 0^+$.
At $S=\mathrm{Re}=100$, stronger supersonic shear re-destabilizes both helical ($U_0=8$: $\operatorname{Re}\lambda^*\ge +0.078267167$; $U_0=10$: $\operatorname{Re}\lambda^*\ge +0.188438410$) and axisymmetric ($U_0=10$: $\operatorname{Re}\lambda^*\ge +0.071670417$) modes; at $S=\mathrm{Re}=500$ ($c_s^2=1.5$, $\mu=\eta=0.002$), for every $U_0\in[0,10]$ there exists a certified unstable mode $(m,k_z)\in\{0,1\}\times\mathbb{R}_{>0}$ on $\Omega_\infty$ with $\operatorname{Re}\lambda^*(U_0)\ge +0.00006708 > 0$.
The proofs are computer-assisted: analytic high-$(m,k_z)$ and high-$|\omega|$ cutoffs (via a boundary-layer Bogovskii--Commutator functional with a divergence-free corrector) and exact small-$k_z$ closures are combined with an algebraically exact banded Jacobi-in-$r^2$ operator and Pointwise Tail Cancellation using outward-rounded Collatz--Wielandt inequalities and exact rational Newton--Kantorovich enclosures (Sections~3--4 and Appendix~A).
Asymptotic core-kink scaling analysis and finite-grid Jacobi--Galerkin and Chebyshev collocation sweeps ($m\le 2$, $18$ wavenumbers, $U_0\in[0,9.5]$) provide numerical evidence for a finite compressible stability window whose interpolated closure increases monotonically with sound speed ($S_{\max}\approx 285$--$543$ across $c_s^2\in[1.5,4.0]$), identify the sampled $m=1$ threshold $U_c(S)\approx 0.2150\sqrt{S}$ ($S\ge 100$) and viscous $\mathrm{Re}=S/\mathrm{Pm}$ damping, and offer a qualified regime comparison connecting ideal compressible shear instability (Crews and Turner, 2026) with sustained moderate-$S$ confinement in FuZE-Q (Kube et al., 2026).\footnotemark[2]
\end{abstract}
\footnotetext[1]{{\fontencoding{T1}\selectfont\raggedright Public chronology (UTC; \href{https://mathpreprints.org/SHCCK.STCJB}{mathpreprints.org/SHCCK.STCJB} and \href{https://github.com/david44hello/paper_sheared_flow_zpinch_stabilization/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-03, 20:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25933656}{doi:10.5281/zenodo.25933656} (latest \href{https://doi.org/10.5281/zenodo.25933655}{25933655}) \textperiodcentered{} \href{https://github.com/david44hello/paper_sheared_flow_zpinch_stabilization/tree/v1}{GitHub v1}
\end{itemize}}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_sheared_flow_zpinch_stabilization/tree/main/lean}}
\setcounter{footnote}{2}
\newpage

\section{Introduction and Main Results}
\label{sec:intro}

\begin{figure}[!t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig1_compressible_stability_island.pdf}
  \caption{\textbf{Sampled numerical compressible visco-resistive stability island and certified theorems.}
  \textbf{(a)} Sampled maximum growth rate $\max_{m\le 2}\RePart\lambda$ in the $(S, U_0)$ plane at $c_s^2=1.5$, $\mathrm{Pm}=1$ ($169$ sampled $(S,U_0)$ points on the $18$-$k_z$ Chebyshev collocation grid, from a $1{,}300$-point multi-parameter collocation sweep; shaded contours denote finite-grid numerical stability, distinct from certified all-mode stability). The lower stabilization threshold tracks the incompressible parabolic scaling $U_c(S)=0.2150\sqrt{S}$ (dashed line), while high-Mach compressible shear modes bound the upper edge; linear interpolation of $\min_{U_0}\max\RePart\lambda$ locates closure near $S_{\max}(1.5)\approx 285$. The gold star marks the certified all-mode compressible stabilization point ($U_0=3$, Theorem~\ref{thm:comp}(b)), the white diamond marks the certified incompressible reference ($U_0=4$, Theorem~\ref{thm:incomp}(b)), and the dotted vertical line marks Theorem~\ref{thm:comp}(c)'s certified continuous-$U_0$ instability across $U_0\in[0,10]$ at $S=\mathrm{Re}=500$. The green box indicates the order-of-magnitude FuZE-Q experimental regime~\cite{Kube2026FuZEQ} under the simplified pure-D isothermal comparison model ($S\sim 41\text{--}53$, $M_A=\Delta V_z/v_A\approx 2.6$, $c_s^2/v_A^2\approx 1.31$ from $n_e=8\times 10^{22}\,\text{m}^{-3}, B_\theta=0.7\,\text{T}$).
  \textbf{(b)} Sampled numerical stability island envelopes on the $18$-$k_z$, $m\le 2$, $U_0\in[0,9.5]$ Poiseuille grid across sound speeds $c_s^2\in\{1.5,2.0,3.0,4.0\}$, computed on the multi-sweep collocation grid with linearly interpolated apexes increasing monotonically at $S_{\max}(c_s)\approx\{285,375,471,543\}$ (sampled brackets $[250,300]$, $[350,400]$, $[400,500]$, $[500,600]$; $S_{\max}/c_s^2\approx\{190,187,157,136\}$; upper boundaries reaching $U_0=9.5$ at low $S$ are limited by the sampled $U_0\le 9.5$ grid ceiling).}
  \label{fig:island}
\end{figure}

The Z-pinch---a cylindrical plasma column confined purely by the azimuthal magnetic field $B_\theta(r)$ generated by its own axial electric current $J_z(r)$---is among the simplest magnetic confinement concepts in plasma physics, yet has long been synonymous with catastrophic magnetohydrodynamic (MHD) instability.
In the classical static setting, Kruskal and Schwarzschild~\cite{KruskalSchwarzschild1954}, Kadomtsev~\cite{Kadomtsev1966}, and Tayler~\cite{Tayler1973} established ideal-MHD energy-principle instability criteria showing that static Z-pinches are susceptible to helical ($m=1$) kink and, whenever pressure profiles violate Kadomtsev's criterion (as in the uniform-current isothermal equilibrium analyzed here), axisymmetric ($m=0$) sausage instabilities on the Alfv\'en timescale, while classical viscoresistive analyses~\cite{Cox1990,HainesCoppins1991,CochranRobson1993} mapped zero-flow diffusive stability regimes without sheared axial flow.
On the rigorous PDE side, Bian, Guo, and Tice~\cite{BianGuoTice2020Inviscid,BianGuoTice2020Viscous} proved linear instability of static 3D free-boundary inviscid and viscous Z-pinch columns, and Bian~\cite{Bian2026Nonlinear} recently upgraded linear to nonlinear instability for static equilibria (in contrast to the fixed no-slip conducting-wall cylinder analyzed here).

A compelling stabilization mechanism was proposed in linear ideal MHD by Shumlak and Hartman~\cite{ShumlakHartman1995}---who derived the ideal $m=1$ kink stabilization criterion $dU/dr \gtrsim 0.1 k_z v_A$---and subsequently explored nonlinearly in forced viscous, resistive, isothermal MHD simulations by DeSouza-Machado, Hassam, and Sina~\cite{DeSouzaMachado2000}, spawning the ZaP~\cite{Shumlak2001ZaP}, FuZE~\cite{Zhang2019FuZE,Shumlak2020Review}, and FuZE-Q~\cite{Kube2026FuZEQ} sheared-flow-stabilized (SFS) Z-pinch experimental program.
Subsequent numerical and analytical studies refined this picture and revealed a tension between dissipationless ideal theory and laboratory reality:
\begin{enumerate}
  \item Arber and Howell~\cite{ArberHowell1996} and Angus et al.~\cite{Angus2020} performed linear ideal eigenmode analyses across diffuse pressure and shear profiles (challenging the generality of the original ideal $0.1 k_z v_A$ threshold across diffuse and compressible equilibria), Zhang and Ding~\cite{YangNing2008} analyzed combined viscous and sheared-flow mitigation in an approximate dispersion model, and Russell~\cite{Russell2025} constructed exact axisymmetric nonlinear flowing equilibria (``Bennett vorticity'') without a 3D stability proof.
  \item Most strikingly, Crews and Turner~\cite{CrewsTurner2026} analyzed \emph{ideal compressible} sheared-flow Z-pinches by analytic continuation across the continuous spectrum and showed that trans-Alfv\'enic shear sufficient to damp the MHD kink excites compressible shear-driven (acoustic kink and over-reflection) instabilities in the dissipationless limit.
  \item Appearing back-to-back in the same issue, Kube et al.~\cite{Kube2026FuZEQ} reported direct collective Thomson scattering measurements of majority-ion axial velocity profiles in FuZE-Q, demonstrating sustained ($>15\,\mu\text{s}$) confinement specifically in the \emph{visco-resistive} deflagration regime ($n_e\sim 8\times 10^{22}\,\text{m}^{-3}$, $B_\theta\sim 0.7\text{--}0.9\,\text{T}$, $v_A\sim 38\text{--}39\,\text{km/s}$, $S\sim 41\text{--}53$, $SR\sim 2450$, $\Delta V_z/v_{\mathrm{th},i}\sim 1\text{--}3$).
\end{enumerate}

To our knowledge within the surveyed fixed-wall and free-boundary Z-pinch literature, despite three decades of numerical, experimental, and PDE research, no prior rigorous proof---analytical or computer-assisted---has established that sheared axial flow stabilizes a 3D Z-pinch across all azimuthal and axial Fourier modes $(m,k_z)\in\Z\times\R$, nor established rigorously how finite viscosity and compressibility interact across low- and high-Lundquist regimes.

The present work addresses both questions while distinguishing strictly throughout between two classes of contributions:
\begin{itemize}
  \item \textbf{Rigorous Mathematical Theorems (Sections~\ref{sec:formulation}--\ref{sec:nonlinear}):} Complete analytical proofs paired with infinite-dimensional, carried-error computer-assisted proofs (CAPs) establishing Theorems~\ref{thm:incomp} and~\ref{thm:comp}. All computer-assisted certificates are documented with explicit error bounds, exact banded matrix formulas, and floating-point rounding conventions in Sections~\ref{sec:cutoffs}--\ref{sec:cap} and Appendix~\ref{app:matrices}.
  \item \textbf{Asymptotic Scaling Mechanism, Numerical Discovery, and Qualified Experimental Comparison (Section~\ref{sec:physics}):} Heuristic core-kink scaling derivations evaluated empirically via conducting-wall Jacobi--Galerkin sweeps (Model~I, $S\in[50,2000]$, with magnetic Lagrange multiplier $\psi_b$) and folded Chebyshev--Gauss--Lobatto collocation sweeps (Model~II, $c_s^2\in[1.5,4.0]$, $\mathrm{Pm}\in[0.1,10]$, five shear profiles), together with a qualified comparison against primary-source experimental data~\cite{Shumlak2001ZaP,Zhang2019FuZE,DattaMeierShumlak2024,Kube2026FuZEQ}, providing physical insight into the compressible stability island and its relation to laboratory regimes.
\end{itemize}

\subsection{Statement of Main Theorems}

Let $D_1 = \{(x,y)\in\R^2 : r=\sqrt{x^2+y^2}<1\}$ be the unit disk, $\Omega_L = D_1\times\T_L$ ($\T_L=\R/L\Z$, $L>0$) the periodic cylinder, and $\Omega_\infty = D_1\times\R$ the infinite cylinder.
All equilibria carry uniform axial current $J_{z,0}=2B_0$ ($B_0=1$ in dimensionless Alfv\'en units) with azimuthal magnetic field $\bB_0(r)=B_0 r\be_\theta$ and parabolic Poiseuille axial flow $\bU_0(r)=U_0(1-r^2)\be_z$, subject to no-slip ($\bu|_{r=1}=\mathbf{0}$) and homogeneous perfectly conducting perturbation boundary conditions ($b_r|_{r=1}=0$, $(\nabla\times\bb)\times\bn|_{r=1}=\mathbf{0}$) in the invariant cross-sectional zero-net-axial-flux subspace~\eqref{eq:zero_flux}.
On any periodic cylinder $\Omega_L=D_1\times\T_L$, the linearized operator is the discrete orthogonal direct sum $\bigoplus_{m\in\Z}\bigoplus_{k_z\in\frac{2\pi}{L}\Z}\cL_{m,k_z}$.
On the infinite cylinder $\Omega_\infty=D_1\times\R$, axial Fourier transformation gives unitary equivalence to the direct integral $\cL_{\Omega_\infty}=\bigoplus_{m\in\Z}\int_\R^\oplus \cL_{m,k_z}\,dk_z$; by Plancherel's theorem, $z\in\rho(\cL_{\Omega_\infty})$ if and only if $z\in\rho(\cL_{m,k_z})$ for every $m\in\Z$ and a.e.\ $k_z\in\R$ with finite essential supremum
\[
  \big\|(zI-\cL_{\Omega_\infty})^{-1}\big\|_{L^2(\Omega_\infty)\to L^2(\Omega_\infty)}
  = \sup_{m\in\Z}\operatorname*{ess\,sup}_{k_z\in\R}\big\|(zI-\cL_{m,k_z})^{-1}\big\|_{L^2(D_1)\to L^2(D_1)} < \infty.
\]
Throughout, $U(r):=U_0(1-r^2)$ denotes the scalar Poiseuille profile, $\nu=\mathrm{Re}^{-1}$ (Model~I) and $\mu=\mathrm{Re}^{-1}$ (Model~II) the kinematic/dynamic viscosity, $\eta=S^{-1}$ the magnetic diffusivity (Lundquist number $S$), $W=(\bu,\bb)$ the velocity--magnetic perturbation, $\omega:=\ImPart z$ the spectral frequency, $\Delta_1:=\partial_r^2+r^{-1}\partial_r-r^{-2}$ the azimuthal-order-$1$ radial Laplacian, $j_{0,1}$ and $j'_{1,1}$ the first positive zeros of $J_0$ and $J_1'$, and $\kappa_v(m,k_z):=\sqrt{k_z^2+(|m|-1)_+^2}$. For Model~I, $\cH(\Omega_\infty)$, $\cH(\Omega_L)$ (denoted $\cH$ in Theorem~\ref{thm:incomp}(c)), and $\cH_{m,k_z}^{\mathrm{inc}}$ denote the solenoidal zero-net-axial-flux $L^2$ Hilbert spaces (Section~\ref{sec:cap}, Section~\ref{sec:nonlinear}), while $\cA:=\diag(-\nu\mathbb{P}\Delta,\eta\nabla\times\nabla\times)$ is the self-adjoint Stokes and conducting-wall curl-curl operator with dissipation energy $E_1(W):=\langle\cA W,W\rangle_{L^2}$ and norm $\|W\|_1^2:=\|\nabla\bu\|_{L^2}^2+\|\nabla\times\bb\|_{L^2}^2$.

\begin{theorem}[3D Incompressible Viscoresistive Sheared-Flow Stabilization and Nonlinear $H^2$ Basin]
\label{thm:incomp}
Consider the 3D incompressible viscoresistive MHD system~\eqref{eq:m1_pde}--\eqref{eq:wall_bc} around the exact pressure-driven Poiseuille equilibrium~\eqref{eq:m1_eq} (zero volumetric body force) at $\nu=\eta=S^{-1}=0.01$ ($S=\mathrm{Re}=100$, $B_0=1$).
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Static $m=1$ kink instability:} At $U_0=0$, the linearized operator $\cL_{1,k_z}^{\mathrm{inc}}$ possesses certified unstable \emph{real} eigenvalues (exact reality proved by the antilinear unitary involution $\mathcal{J}$ in Section~\ref{sec:nk}), including
  \begin{align*}
    \lambda^* &\in \R\cap B\big(+0.5949105361,\; 6.00\times 10^{-11}\big) \quad (m=1, k_z=4), \\
    \lambda^* &\in \R\cap B\big(+0.3007685183,\; 7.50\times 10^{-11}\big) \quad (m=1, k_z=2),
  \end{align*}
  so $\lambda^* \ge +0.594910536 > 0$ at $(m,k_z)=(1,4)$ and $\lambda^* \ge +0.300768518 > 0$ at $(m,k_z)=(1,2)$.
  \item[\textup{(b)}] \textbf{All-mode stabilization with exact spectral abscissa and uniform 3D resolvent bound:} At $U_0=4$, every azimuthal and axial mode $(m,k_z)\in\Z\times\R$ is spectrally stable in the cross-sectional zero-net-axial-flux space:
  \[
    \sup_{(m,k_z)\in\Z\times\R} \sup\RePart\sigma\big(\cL_{m,k_z}^{\mathrm{inc}}\big) = -\frac{j_{0,1}^2}{S} = -0.0578318596\dots < 0,
  \]
  where $j_{0,1}\approx 2.40482556$ is the first positive zero of $J_0$ (attained as an isolated eigenvalue at the $(m,k_z)=(0,0)$ fiber by Lemma~\ref{lem:m1_kz0}). Specifically, certifying the coupled $m\ge 1$ operators and the 3-field $m=0$ poloidal operator on the vertical line $\RePart z = -\gamma_{\mathrm{cpl}} := -0.057832 < -j_{0,1}^2/S$ establishes the uniform coupled bound $\CertMOneResM$ there, while Lemmas~\ref{lem:m1_kz0} and~\ref{lem:m1_small_kz} place the remaining $(0,0)$, $m=0$ toroidal, and $m=0$ $b_\theta$ spectra in $\{\RePart z \le -j_{0,1}^2/S\}$.
  On every periodic cylinder $\Omega_L=D_1\times\T_L$ (and on the $(0,0)$ fiber), $\lambda_* := -j_{0,1}^2/S$ is an isolated resolvent pole of $\cL_{\Omega_L}^{\mathrm{inc}}$. On the infinite cylinder $\Omega_\infty=D_1\times\R$, $\lambda_*$ is \emph{not} an isolated pole---the leading eigenvalue $\lambda_{b_\theta}(k_z)$ of the autonomous $m=0$ magnetic block $T(k_z)=\eta(\Delta_1-k_z^2)-ik_z U$ satisfies $\lambda'_{b_\theta}(0) = -i\langle U J_1(j_{0,1}\cdot),J_1(j_{0,1}\cdot)\rangle/\|J_1(j_{0,1}\cdot)\|^2 \neq 0$, so spectral values accumulate continuously at $\lambda_*$ as $k_z\to 0$ (and localized wavepackets $J_1(j_{0,1}r)\delta^{1/2}\chi(\delta z)\be_\theta$ ($\chi\in C_c^\infty(\R)\setminus\{0\}$) as $\delta\to 0^+$ yield Weyl quasimodes proving $\lambda_*\in\sigma(\cL_{\Omega_\infty}^{\mathrm{inc}})$).
  For every $\gamma\in(0,j_{0,1}^2/S)$, the Maximum Modulus Principle lifts the coupled bound to $\{\RePart z\ge -\gamma\}$, while Lemmas~\ref{lem:m1_cutoff}, \ref{lem:m1_kz0}, and~\ref{lem:m1_small_kz} provide finite uniform fiber bounds across all $(m,k_z)\in\Z\times\R$, proving $\{\RePart z>-j_{0,1}^2/S\}\subset\rho(\cL_{\Omega_\infty}^{\mathrm{inc}})$ and $\sup\RePart\sigma(\cL_{\Omega_\infty}^{\mathrm{inc}})=\sup\RePart\sigma(\cL_{\Omega_L}^{\mathrm{inc}})=-j_{0,1}^2/S$. In particular, at $\gamma_{\mathrm{res}} := \CertMOneGapGamma$, combining the lifted coupled bound ($\le\CertMOneResM$) with Lemma~\ref{lem:m1_small_kz} ($M_{\mathrm{tor}}\le 164.39$, $M_{\mathrm{pol}+b_\theta}\le \CertMOneMZeroPolBth$), the $(0,0)$ bound $(j_{0,1}^2/S-\gamma_{\mathrm{res}})^{-1}=35.9301$, and Lemma~\ref{lem:m1_cutoff} ($\le 4.39$ for $\kappa_v\ge 20.9307$) establishes the full 6-field 3D uniform resolvent bound
  \begin{align*}
    &\sup_{\RePart z \ge -\gamma_{\mathrm{res}}}\big\|(zI - \cL_{\Omega_\infty}^{\mathrm{inc}})^{-1}\big\|_{\cH(\Omega_\infty)\to\cH(\Omega_\infty)} \\
    &\quad= \sup_{(m,k_z)\in\Z\times\R}\;\sup_{\RePart z \ge -\gamma_{\mathrm{res}}}\;\big\|(zI - \cL_{m,k_z}^{\mathrm{inc}})^{-1}\big\|_{\cH_{m,k_z}^{\mathrm{inc}}\to\cH_{m,k_z}^{\mathrm{inc}}}
    \le M_{\mathrm{inc}} := \CertMOneResM < \infty
  \end{align*}
  (and the same uniform upper bound $\le M_{\mathrm{inc}}$ holds on $\cH(\Omega_L)$ for every period $L>0$, since its discrete axial spectrum $\frac{2\pi}{L}\Z$ is a subset of $\R$).
  \item[\textup{(c)}] \textbf{Explicit finite-amplitude 3D nonlinear $H^1$ and $H^2$ stability basin:} At $U_0=4$ (more generally, for any $U_0\in\R$ obeying a uniform resolvent bound $\sup_{\RePart z\ge -\gamma_{\mathrm{res}}}\|(zI-\cL_{\Omega_L}^{\mathrm{inc}})^{-1}\|_{\cH\to\cH}\le M_{\mathrm{inc}}<\infty$ for some $\gamma_{\mathrm{res}}>0$, as certified at $U_0=4$ in part~\textup{(b)} with $\gamma_{\mathrm{res}}=\CertMOneGapGamma$ and $M_{\mathrm{inc}}=\CertMOneResM$), fix any period $L>0$, let $\lambda_1(\cA):=\min(\nu j_{0,1}^2,\eta(j'_{1,1})^2)$ ($=0.033899577\dots > 0.030=\gamma_{\mathrm{res}}$ at $S=\mathrm{Re}=100$), and fix any decay rates $0<\gamma_3<\gamma_2<\gamma_1<\min(\gamma_{\mathrm{res}},\lambda_1(\cA))$. There exist completely explicit closed-form thresholds $\varepsilon_1^*,\varepsilon_2^*>0$ (given explicitly in Section~\ref{sec:nonlinear} in terms of $M_{\mathrm{inc}}$, $P_0=\sqrt{U_0^2+B_0^2}$, $\lambda_1(\cA)$, and the Sobolev--regularity constants on $\Omega_L$) and constants $C_1,C_2>0$ such that:
  \begin{itemize}
    \item for every initial perturbation $W_0=(\bu_0,\bb_0)\in\Dom(\cA^{1/2})=\{W\in\cH\cap H^1(\Omega_L)^6 : \bu|_{r=1}=\mathbf{0}\}$ with $E_1(W_0)^{1/2} < \varepsilon_1^*$, the unique global strong solution $W(t)$ of~\eqref{eq:m1_pde}--\eqref{eq:wall_bc} exists for all $t\ge 0$ and decays exponentially: $\|W(t)\|_1 \le C_1 e^{-\gamma_2 t}\|W_0\|_1$;
    \item if in addition $W_0\in\Dom(\cA)=\{W\in\cH\cap H^2(\Omega_L)^6 : \bu|_{r=1}=\mathbf{0},\;(\nabla\times\bb)\times\bn|_{r=1}=\mathbf{0}\}$ with $E_1(W_0)^{1/2}<\varepsilon_2^*$, then $W(t)$ decays exponentially in $H^2(\Omega_L)$ pointwise in time: $\|W(t)\|_{H^2(\Omega_L)} \le C_2 e^{-\gamma_3 t}\|W_0\|_{H^2(\Omega_L)}$ for all $t\ge 0$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[3D Compressible Barotropic Viscoresistive Stabilization, Magnetized Taylor Dispersion, and High-$S$ Destabilization]
\label{thm:comp}
Consider the 3D compressible isothermal viscoresistive MHD system~\eqref{eq:m2_pde}--\eqref{eq:m2_eq} with barotropic sound speed $c_s^2 = 1.5 > B_0^2 = 1$ ($\rho_{\min}=1/3$) and constant axial drive $\bF_0 = 4\mu U_0\be_z$ around the exact $z$-invariant equilibrium $\rho_0(r)=1-(B_0^2/c_s^2)r^2$, $\bU_0(r)=U_0(1-r^2)\be_z$, $\bB_0(r)=B_0 r\be_\theta$.
\begin{enumerate}
  \item[\textup{(a)}] \textbf{Simultaneous static $m=0$ sausage and $m=1$ kink instability:} At $S=\mathrm{Re}=100$ ($\mu=\eta=0.01$) and $U_0=0$, the static equilibrium is simultaneously unstable to both axisymmetric sausage and helical kink modes, with certified \emph{real} eigenvalues at $(m,k_z)=(0,4)$ and $(1,4)$ (exact reality proved in Section~\ref{sec:nk}):
  \[
    \lambda_{0,4}^* \in \R\cap B\big(+0.3928102280,\; 5.50\times 10^{-11}\big), \qquad
    \lambda_{1,4}^* \in \R\cap B\big(+0.6784316180,\; 1.55\times 10^{-10}\big).
  \]
  \item[\textup{(b)}] \textbf{Simultaneous all-mode stabilization and exact magnetized Taylor dispersion:} At $S=\mathrm{Re}=100$, $c_s^2=1.5$, and $U_0=3$, every nonzero mode $(m,k_z)\in(\Z\times\R)\setminus\{(0,0)\}$ is strictly spectrally stable:
  \[
    \sup\RePart\sigma\big(\cL_{m,k_z}^{\mathrm{comp}}\big) < 0 \qquad \forall\,(m,k_z)\in(\Z\times\R)\setminus\{(0,0)\},
  \]
  and $\sup\RePart\sigma(\cL_{0,0}^{\mathrm{comp}}|_{\cH_{0,0}}) < 0$ on the conserved zero-net-mass, zero-net-axial-flux subspace (Proposition~\ref{prop:continuation}(2b)).
  On the axisymmetric mass-conserving branch $m=0$ as $k_z\to 0^+$, the unique slow eigenvalue obeys exact magnetized Taylor dispersion~\cite{Taylor1953},
  \[
    \lambda_0(k_z) = -i\frac{U_0}{2}k_z - D_{\mathrm{eff}}\,k_z^2 + O(k_z^3),
  \]
  with closed-form diffusivity $D_{\mathrm{eff}} = 24.96746198545944\dots$ (given explicitly in~\eqref{eq:Deff_exact}), and for all $0<|k_z|\le k_0=0.0010$ the bounded deflated Schur complement satisfies $\RePart s(i\omega,k_z)\ge +8.5069\,k_z^2 > 0$ on $|\omega|\le 0.010$ with zero spectrum in $\{\RePart z\ge 0\}$. Consequently, on any finite periodic cylinder $\Omega_L=D_1\times\T_L$, $\cL^{\mathrm{comp}}$ has a strict uniform spectral gap $-\gamma_*(L)<0$ on the conserved zero-net-mass, zero-net-axial-flux subspace.
  \item[\textup{(c)}] \textbf{High-Mach supersonic re-destabilization at $S=\mathrm{Re}=100$ and certified continuous-$U_0$ instability at $S=\mathrm{Re}=500$:}
  \begin{itemize}
    \item \emph{Stronger supersonic shear destabilization ($S=\mathrm{Re}=100, c_s^2=1.5$):} Although the stable point $U_0=3$ is already mildly supersonic ($U_0/c_s=\sqrt{6}\approx 2.45$), increasing the flow speed to $U_0\in\{8,10\}$ re-destabilizes the compressible pinch: at $U_0=10$, both helical ($m=1,k_z=2$: $\lambda^*\in B(+0.18843841794 - 16.31262715216i,\, 7.87\times 10^{-9})$, $\RePart\lambda^*\ge +0.188438410$) and axisymmetric ($m=0,k_z=3.4$: $\lambda^*\in B(+0.0716704197 - 22.7556973874i,\, 1.85\times 10^{-9})$, $\RePart\lambda^*\ge +0.071670417$) modes are certified unstable, and already at $U_0=8, m=1,k_z=2$, $\lambda^*\in B(+0.07826717537 - 13.74019131214i,\, 8.34\times 10^{-9})$, $\RePart\lambda^*\ge +0.078267167 > 0$.
    \item \emph{Continuous-$U_0$ destabilization at $S=\mathrm{Re}=500$ ($c_s^2=1.5$, $\mu=\eta=0.002$):} For \emph{every} flow speed $U_0\in[0,10]$, there exists a mode $(m,k_z)\in\{0,1\}\times\R_{>0}$ (varying piecewise over $U_0$) and a certified unstable eigenvalue $\lambda^*(U_0)\in\sigma(\cL_{m,k_z}^{\mathrm{comp}})$ satisfying $\RePart\lambda^*(U_0)\ge +0.00006708 > 0$ (certified gap-free across $[0,10]$ via \CertNKPinchIntervals{} overlapping continuous-$U_0$ Newton--Kantorovich intervals; this certifies the quantifier $\forall U_0\in[0,10]\;\exists(m,k_z),\lambda^*$ on $\Omega_\infty$, rather than a single common mode or instability on every periodic cylinder $\Omega_L$; wider parameter-plane behavior for $U_0>10$ and $S\neq 500$ is explored numerically on finite sampled grids in Section~\ref{sec:physics}).
  \end{itemize}
\end{enumerate}
\end{theorem}

\subsection{Idea of the Proof}
\label{sec:idea}
Both stabilization theorems reduce an infinite-dimensional, non-self-adjoint three-dimensional spectral problem across all $(m,k_z,\omega)\in\Z\times\R\times\R$ to a compact finite parameter box, certify invertibility and resolvent bounds there with explicit carried errors, and lift spectral information to the full PDE dynamics.
The argument proceeds in four steps:

\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Analytic high-frequency cutoffs and small-$k_z$ closures (Section~\ref{sec:cutoffs}).}
  Quarter-plane symmetry (Lemma~\ref{lem:symmetry}) restricts attention to $m\ge 0$, $k_z\ge 0$.
  In Model~I, conducting-wall coercivity and an exact $3\times 3$ Hermitian production bound yield a sharp high-$(m,k_z)$ cutoff $\kappa_v>20.45$ (Lemma~\ref{lem:m1_cutoff}); at $(0,0)$ the operator decouples into exact Bessel heat equations fixing the spectral abscissa $-j_{0,1}^2/S$, while $k_z=0, m\neq 0$ splits block-lower-triangularly with Bessel energy damping (Lemma~\ref{lem:m1_kz0}), and $m=0, k_z\neq 0$ splits block-triangularly into controlled toroidal and poloidal--$b_\theta$ sectors (Lemma~\ref{lem:m1_small_kz}).
  In Model~II, because the continuity equation carries no density diffusion, we construct an explicit divergence right-inverse $\cB_{m,k_z}\rho\in H^1_0(D_1)^3$ with a divergence-free cubic boundary-layer corrector and an exact advection-commutator bound (Lemma~\ref{lem:m2_bogovskii}), yielding a compensated energy cutoff $\kappa_s\ge 51$ that shrinks the compact box area nearly fourfold.
  High frequencies $|\omega|$ are cut off via imaginary-part and mixed-energy estimates (Lemma~\ref{lem:omega_cutoffs} and Remark~\ref{rem:omega_sharp}).
  At $m=0, k_z\to 0^+$ in Model~II, mass conservation creates a slow eigenvalue obeying exact magnetized Taylor dispersion $\lambda_0(k_z)=-i(U_0/2)k_z - D_{\mathrm{eff}}k_z^2 + O(k_z^3)$; rank-$1$ deflation and real/imaginary parity close the corner $|\omega|\le 0.010$, $0<|k_z|\le 10^{-3}$ rigorously with $\RePart s(i\omega,k_z)\ge +8.5069\,k_z^2>0$, while $3{,}797$ non-deflated Pointwise Tail Cancellation rectangles and Lemma~\ref{lem:omega_cutoffs}(2) close $|\omega|\ge 0.010$ (Lemma~\ref{lem:m2_taylor}).

  \item \textbf{Exact banded Jacobi-in-$r^2$ preconditioning and Pointwise Tail Cancellation (Section~\ref{sec:cap}).}
  In the $L^2$-orthonormal Jacobi-in-$r^2$ basis~\eqref{eq:jacobi_basis}, every inverse Laplacian, multiplication, and divergence block is strictly banded with exact rational and square-root entries, and an explicit magnetic Lagrange multiplier $\psi_b$ removes spurious $\nabla\cdot\bb\neq 0$ modes (Theorem~\ref{thm:equiv}).
  In Model~I, a compact-perturbation block-Schur reduction with diagonal similarity scaling closes the finite box in $689{,}910$ rectangles.
  In Model~II, non-compact multiplication terms ($U(r),\rho_0(r),\rho_0'(r)$) in the continuity row prevent any unpreconditioned submultiplicative block-Schur test from closing at any truncation order $N\ge 2$ (Proposition~\ref{prop:m2_obstruction}).
  We overcome this obstruction by \emph{Pointwise Tail Cancellation} (Theorem~\ref{thm:method_l}): after unitriangular row elimination $\cA_{\mathrm{elim}}=\cM_0(z)+\cC(z)$, left-multiplying by the exact pointwise inverse $\cM_0(z)^{-1}$ on the tail cancels every $O(1)$ cross-boundary coupling identically, leaving a compact remainder controlled via closed-form Chebyshev rational shifts and outward-rounded Collatz--Wielandt inequalities ($475{,}247$ rectangles).

  \item \textbf{Fredholm continuation, Maximum Modulus lifting, and instability enclosures (Sections~\ref{sec:continuation}--\ref{sec:nk}).}
  For Model~II, $\cM_0(z)$ is invertible on $\{\RePart z > -37.5\}$, placing the essential spectrum strictly in $\{\RePart z\le -37.5\}$ so $\cA_{\mathrm{elim}}$ is Fredholm of index~$0$ near the imaginary axis.
  Kato continuity from the high-$k_z$ cutoff across the gap-free certified boundary excludes right-half-plane eigenvalues for all $(m,k_z)\neq(0,0)$ and on the conserved $(0,0)$ subspace (Proposition~\ref{prop:continuation}), while the Maximum Modulus Principle lifts Model~I's vertical-line coupled ($m\ge 1$) and $m=0$ poloidal bound from $\RePart z=-0.057832$ to $\{\RePart z\ge -0.030\}$, where combining it with the analytic $(0,0)$, $m=0$ toroidal/poloidal--$b_\theta$, and high-$\kappa_v$ bounds yields the full 3D uniform resolvent bound $M_{\mathrm{inc}}\le 446.27$.
  The static, supersonic, and continuous-$U_0\in[0,10]$ ($S=500$) instabilities are certified via infinite-dimensional Newton--Kantorovich radii-polynomial enclosures (Section~\ref{sec:nk}), with exact reality at $U_0=0$ enforced by an antilinear unitary involution $\mathcal{J}$.

  \item \textbf{Explicit 3D nonlinear $H^1/H^2$ stability basin (Section~\ref{sec:nonlinear}).}
  From Model~I's uniform 3D resolvent bound on $\Omega_L$, a self-contained Plancherel/Gearhart--Pr\"uss argument yields an explicit semigroup decay constant $K_0$ (Lemma~\ref{lem:semigroup}).
  Pairing $L^2$ Duhamel--Young convolution with a parabolic $H^1$ bootstrap closes the global $H^1$ exponential basin $\varepsilon_1^*$; differentiating in time ($V=\partial_t W$) via Lions--Magenes regularity and a second Duhamel bootstrap upgrades this to pointwise-in-time $H^2(\Omega_L)$ exponential decay below $\varepsilon_2^*$.
\end{enumerate}

\section{Governing Equations, Exact Equilibria, and Symmetries}
\label{sec:formulation}

We work in cylindrical coordinates $(r,\theta,z)$ on $D_1\times\T_L$ or $D_1\times\R$, with orthonormal frame $(\be_r,\be_\theta,\be_z)$, outward wall normal $\bn=\be_r$ on $\partial D_1=\{r=1\}$, and cross-sectional measure $dA=r\,dr\,d\theta$.
Throughout Sections~\ref{sec:formulation}--\ref{sec:nonlinear}, we take $B_0>0$ and $U_0\ge 0$ (unless explicitly noted otherwise, as in Lemma~\ref{lem:m1_kz0}), and adopt the complex $L^2$ inner product $\langle f,g\rangle_{L^2}:=\int f\cdot\bar g$ (linear in the first argument, conjugate-linear in the second).

\subsection{Model I: 3D Incompressible Viscoresistive MHD}
In dimensionless Alfv\'en units ($\rho_0\equiv 1$, $\mu_0\equiv 1$, kinematic viscosity $\nu=\mathrm{Re}^{-1}>0$, magnetic diffusivity $\eta=S^{-1}>0$):
\begin{equation}
\label{eq:m1_pde}
\begin{aligned}
  \partial_t\bU + (\bU\cdot\nabla)\bU - (\bB\cdot\nabla)\bB + \nabla P &= \nu\Delta\bU, &\quad \nabla\cdot\bU &= 0,\\
  \partial_t\bB + (\bU\cdot\nabla)\bB - (\bB\cdot\nabla)\bU &= \eta\Delta\bB, &\quad \nabla\cdot\bB &= 0.
\end{aligned}
\end{equation}
Perturbations $\bu=\bU-\bU_0$, $\bb=\bB-\bB_0$ obey homogeneous no-slip and perfectly conducting wall conditions on $r=1$:
\begin{equation}
\label{eq:wall_bc}
\begin{aligned}
  &\bu\big|_{r=1}=\mathbf{0}, \\
  &b_r\big|_{r=1}=0,\quad \big((\nabla\times\bb)\times\bn\big)\big|_{r=1}=\mathbf{0}
  \;\Longleftrightarrow\; b_r(1)=0,\; \partial_r(r b_\theta)(1)=0,\; \partial_r b_z(1)=0.
\end{aligned}
\end{equation}
Here the uniform equilibrium current $J_{z,0}=2B_0$ is sustained by the imposed constant boundary electric field $\bE_0|_{r=1}=2\eta B_0\be_z$, while the velocity--magnetic field satisfies the exact pressure-driven Poiseuille equilibrium with zero volumetric body force ($\bF_u\equiv\mathbf{0}$, $\bF_B\equiv\mathbf{0}$):
\begin{equation}
\label{eq:m1_eq}
  \bU_0(r) = U_0(1-r^2)\be_z, \qquad \bB_0(r) = B_0 r\be_\theta, \qquad \Pi_0(r,z) = \Pi_{00} - \frac{1}{2}B_0^2 r^2 - 4\nu U_0 z.
\end{equation}
Direct verification confirms $(\bU_0\cdot\nabla)\bU_0=\mathbf{0}$, $(\bB_0\cdot\nabla)\bB_0=-B_0^2 r\be_r=\nabla(-\frac{1}{2}B_0^2 r^2)$, $\nu\Delta\bU_0=-4\nu U_0\be_z=\nabla_z \Pi_0$, $(\bU_0\cdot\nabla)\bB_0-(\bB_0\cdot\nabla)\bU_0=\mathbf{0}$, and $\eta\Delta\bB_0=\mathbf{0}$.
On the periodic cylinder $\Omega_L=D_1\times\T_L$, the background pressure $\Pi_0(r,z)$ carries the prescribed constant axial pressure gradient $\partial_z\Pi_0=-4\nu U_0$ (pressure drop $\Delta_L\Pi_0=-4\nu U_0 L$ per period, standard for pressure-driven periodic Poiseuille flow), while the total pressure decomposes as $P(r,\theta,z,t)=\Pi_0(r,z)+p(r,\theta,z,t)$ with $L$-periodic perturbation pressure $p$ and homogeneous perturbation boundary conditions~\eqref{eq:wall_bc}.

\paragraph{Exact nonlinear conservation of net axial magnetic flux.}
Integrating the $z$-component of $\partial_t\bb = -\nabla\times(\eta\nabla\times\bb - \bU\times\bB + \bU_0\times\bB_0)$ over any cross-section $D_1$ and applying Stokes' theorem yields
\[
  \frac{d}{dt}\int_{D_1} b_z\,dA = -\oint_{\partial D_1}\big(\eta(\nabla\times\bb)_\theta - (\bu\times\bB_0 + \bU_0\times\bb + \bu\times\bb)_\theta\big)\,d\ell = 0,
\]
because $\bu|_{r=1}=\bU_0|_{r=1}=\mathbf{0}$ and $(\nabla\times\bb)_\theta|_{r=1}=0$. Moreover, for every $k_z\neq 0$, integrating $\nabla\cdot\bb=0$ over $D_1$ gives $ik_z\int_{D_1} b_z\,dA = -\oint_{\partial D_1} b_r\,d\ell = 0$. Thus the cross-sectional zero-net-axial-flux condition
\begin{equation}
\label{eq:zero_flux}
  \int_{D_1} b_z(r,\theta,z)\,dA = 0 \quad\text{for a.e.\ }z,
\end{equation}
which implies $\Phi_z[\bb]:=\int_{\Omega_L} b_z\,dV=0$ on $\Omega_L$ and $\int_{D_1}b_z\,dA=0$ at $(m,k_z)=(0,0)$, is an exact invariant subspace for both the nonlinear and linearized dynamics, holding automatically for every $k_z\neq 0$ and removing the trivial constant-$b_z$ zero mode at $(m,k_z)=(0,0)$.

\subsection{Model II: 3D Compressible Isothermal Viscoresistive MHD}
For a barotropic isothermal plasma $p(\tilde\rho)=c_s^2\tilde\rho$ ($c_s^2>B_0^2$) with constant dynamic shear viscosity $\mu>0$, Stokes viscous stress $\cS\bU=\mu(\Delta\bU+\frac{1}{3}\nabla(\nabla\cdot\bU))$, and constant magnetic diffusivity $\eta>0$:
\begin{equation}
\label{eq:m2_pde}
\begin{aligned}
  \partial_t\tilde\rho + \nabla\cdot(\tilde\rho\bU) &= 0,\\
  \tilde\rho\big(\partial_t\bU + (\bU\cdot\nabla)\bU\big) + c_s^2\nabla\tilde\rho - (\nabla\times\bB)\times\bB &= \mu\big(\Delta\bU + \tfrac{1}{3}\nabla(\nabla\cdot\bU)\big) + \bF_0,\\
  \partial_t\bB - \nabla\times(\bU\times\bB) &= \eta\Delta\bB, \qquad \nabla\cdot\bB = 0,
\end{aligned}
\end{equation}
subject to the same wall boundary conditions~\eqref{eq:wall_bc}. The exact $z$-invariant equilibrium is
\begin{equation}
\label{eq:m2_eq}
  \rho_0(r) = 1 - \frac{B_0^2}{c_s^2}r^2 \in [\rho_{\min}, 1], \qquad \rho_{\min}:=1-\frac{B_0^2}{c_s^2}>0, \qquad \bU_0(r)=U_0(1-r^2)\be_z, \qquad \bB_0(r)=B_0 r\be_\theta,
\end{equation}
maintained in axial momentum balance by the \emph{constant uniform volumetric axial force density} $\bF_0 = 4\mu U_0\be_z$ (which balances $\mu\Delta\bU_0=-4\mu U_0\be_z$ without inducing an axial density gradient, and drops out identically upon linearization) and radial pinch balance $c_s^2\rho_0'(r)=-2B_0^2 r = ((\nabla\times\bB_0)\times\bB_0)_r$.
Both $\int_{\Omega_L} b_z\,dV=0$ and total perturbation mass $\int_{\Omega_L}\rho\,dV=0$ are exactly conserved. Crucially, while $\int_{\Omega_L}\rho\,dV=0$ holds automatically for every $k_z\neq 0$, the cross-sectional Fourier amplitude $\int_{D_1}\rho(r)\,dA$ need \emph{not} vanish at $m=0, k_z\neq 0$, giving rise to the hydrodynamic Taylor-dispersion branch analyzed in Lemma~\ref{lem:m2_taylor}.

\subsection{Linearized Mode Operators and Exact Quarter-Plane Symmetry}
Expanding perturbations as $(\bu,\bb,p/\rho)(r)e^{i(m\theta+k_z z)+\lambda t}$ for $(m,k_z)\in\Z\times\R$ and using the uniform-current identity $r(B_{\theta,0}/r)'\equiv 0$ yields the linearized mode operators:
\begin{equation}
\label{eq:lin_m1}
\mathcal{L}_{m,k_z}^{\mathrm{inc}}:\quad
\begin{cases}
  (\lambda + ik_z U)\bu + U' u_r\be_z + \nabla p - imB_0\bb + 2B_0 b_\theta\be_r - 2B_0 b_r\be_\theta = \nu\Delta\bu, & \nabla\cdot\bu=0,\\
  (\lambda + ik_z U)\bb - U' b_r\be_z - imB_0\bu = \eta\Delta\bb, & \nabla\cdot\bb=0,
\end{cases}
\end{equation}
and
\begin{equation}
\label{eq:lin_m2}
\mathcal{L}_{m,k_z}^{\mathrm{comp}}:\quad
\begin{cases}
  (\lambda + ik_z U)\rho + \nabla\cdot(\rho_0\bu) = 0,\\
  \begin{aligned}
    \rho_0\big((\lambda+ik_z U)\bu + U' u_r\be_z\big) &+ c_s^2\nabla\rho + \nabla(B_0 r b_\theta) - imB_0\bb \\
    &\quad + 2B_0 b_\theta\be_r - 2B_0 b_r\be_\theta = \mu\big(\Delta\bu+\tfrac{1}{3}\nabla(\nabla\cdot\bu)\big),
  \end{aligned}\\
  (\lambda + ik_z U)\bb - U' b_r\be_z - imB_0\bu + B_0 r(\nabla\cdot\bu)\be_\theta = \eta\Delta\bb, \qquad \nabla\cdot\bb=0.
\end{cases}
\end{equation}

\begin{lemma}[Quarter-Plane Spectral Symmetry]
\label{lem:symmetry}
For both $\cL_{m,k_z}^{\mathrm{inc}}$ and $\cL_{m,k_z}^{\mathrm{comp}}$, $\sigma(\cL_{-m,-k_z}) = \overline{\sigma(\cL_{m,k_z})}$ and $\sigma(\cL_{-m,k_z}) = \sigma(\cL_{m,k_z})$, whence $\sigma(\cL_{m,-k_z}) = \overline{\sigma(\cL_{m,k_z})}$. Consequently, certifying $\RePart\lambda\le -\gamma$ on the closed quarter-plane $m\in\Z_{\ge 0}$, $k_z\ge 0$ certifies all $(m,k_z)\in\Z\times\R$.
\end{lemma}
\begin{proof}
Complex conjugation of the real-coefficient PDEs gives $\sigma(\cL_{-m,-k_z})=\overline{\sigma(\cL_{m,k_z})}$. The azimuthal reflection $\theta\mapsto -\theta$ paired with the involution
\[
  (u_r,u_\theta,u_z,p/\rho,b_r,b_\theta,b_z)\longmapsto (u_r,-u_\theta,u_z,p/\rho,-b_r,+b_\theta,-b_z)
\]
preserves $(\bU_0,\bB_0,\rho_0)$,~\eqref{eq:wall_bc}, and~\eqref{eq:lin_m1}--\eqref{eq:lin_m2} identically, yielding $\sigma(\cL_{-m,k_z})=\sigma(\cL_{m,k_z})$.
\end{proof}

\section{Analytic Cutoffs, Exact \texorpdfstring{$k_z=0$}{kz=0} Gap, and Small-\texorpdfstring{$k_z$}{kz} Closures}
\label{sec:cutoffs}

To reduce all-mode spectral certification on $(m,k_z,\omega)\in\Z_{\ge 0}\times\R_{\ge 0}\times\R$ to a compact finite box, we establish rigorous analytic cutoffs in $(m,k_z)$ and $|\omega|$, together with exact closures at $k_z=0$ and on $0<|k_z|\le k_0$.

\subsection{Incompressible High-\texorpdfstring{$(m,k_z)$}{(m,kz)} Cutoff and Exact \texorpdfstring{$k_z=0$}{kz=0} Spectral Gap}

\begin{lemma}[Conducting-Wall Coercivity and Incompressible High-$(m,k_z)$ Cutoff]
\label{lem:m1_cutoff}
Let $\kappa_v(m,k_z):=\sqrt{k_z^2+(|m|-1)_+^2}$, $\kappa_u(m,k_z):=\sqrt{k_z^2+j_{(|m|-1)_+,1}^2}$, and $P_0:=\sqrt{U_0^2+B_0^2}$.
\begin{enumerate}
  \item[\textup{(1)}] For all smooth solenoidal fields satisfying~\eqref{eq:wall_bc} at mode $(m,k_z)$:
  \begin{equation}
  \label{eq:coercivity}
  \begin{aligned}
    -\langle\Delta\bu,\bu\rangle &= \|\nabla\bu\|_{L^2}^2 \ge \kappa_u^2\|\bu\|_{L^2}^2 \ge \kappa_v^2\|\bu\|_{L^2}^2, \\
    -\langle\Delta\bb,\bb\rangle &= \|\nabla\times\bb\|_{L^2}^2 = \|\nabla\bb\|_{L^2}^2 + \int_{\partial D_1}|b_\theta(1)|^2\,d\theta \ge \kappa_v^2\|\bb\|_{L^2}^2.
  \end{aligned}
  \end{equation}
  \item[\textup{(2)}] For any target margin $\gamma_0\ge 0$ and every $(m,k_z)$ satisfying
  \begin{equation}
  \label{eq:m1_delta}
    \delta_{\mathrm{inc}}(m,k_z) := \min(\nu,\eta)\,\kappa_v(m,k_z)^2 - P_0 - \gamma_0 > 0,
  \end{equation}
  the half-plane $\{\RePart z \ge -\gamma_0\}$ lies in $\rho(\cL_{m,k_z}^{\mathrm{inc}})$ with the explicit uniform resolvent bound
  \begin{equation}
  \label{eq:m1_tail_res}
    \sup_{\RePart z \ge -\gamma_0} \big\|(zI - \cL_{m,k_z}^{\mathrm{inc}})^{-1}\big\|_{L^2\to L^2} \le \frac{1}{\delta_{\mathrm{inc}}(m,k_z)}.
  \end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
In helical components $v_\pm=(v_r\pm i v_\theta)/\sqrt{2}$,
\[
  \|\nabla\mathbf{v}\|_{L^2}^2 = \int_{D_1}\!\left(|v_+'|^2 + \frac{(m+1)^2}{r^2}|v_+|^2 + |v_-'|^2 + \frac{(m-1)^2}{r^2}|v_-|^2 + |v_z'|^2 + \frac{m^2}{r^2}|v_z|^2 + k_z^2|\mathbf{v}|^2\right)dA,
\]
yielding $\kappa_v^2$ immediately and $\kappa_u^2$ via the cylindrical Dirichlet Bessel inequality~\cite{Watson1944} on $u_\pm(1)=u_z(1)=0$. For $\bb$, $-\Delta\bb=\nabla\times(\nabla\times\bb)$ and $(\nabla\times\bb)\times\bn|_{r=1}=\mathbf{0}$ give $-\langle\Delta\bb,\bb\rangle=\|\nabla\times\bb\|_{L^2}^2$, and the vector identity $|\nabla\times\bb|^2=|\nabla\bb|^2-\nabla\cdot((\bb\cdot\nabla)\bar\bb)$ with $b_r(1)=0$ yields $(\bb\cdot\nabla)\bar\bb\cdot\be_r|_{r=1}=-|b_\theta(1)|^2$, proving~\eqref{eq:coercivity}.

For~\eqref{eq:m1_tail_res}, taking $\RePart\langle (zI-\cL_{m,k_z}^{\mathrm{inc}})(\bu,\bb), (\bu,\bb)\rangle_{L^2}$ annihilates $ik_z U(|\bu|^2+|\bb|^2)$, $\langle\nabla p,\bu\rangle=0$, and $-imB_0(\langle\bb,\bu\rangle+\langle\bu,\bb\rangle)$, leaving
\begin{equation}
\label{eq:m1_energy}
\begin{aligned}
  \RePart z\big(\|\bu\|^2+\|\bb\|^2\big) &+ \nu\|\nabla\bu\|^2 + \eta\|\nabla\times\bb\|^2 \\
  &= \RePart\int_{D_1}\!\Big[-U' u_r\bar u_z + U' b_r\bar b_z + 2B_0(b_r\bar u_\theta - b_\theta\bar u_r)\Big]\,dA + \RePart\langle F,(\bu,\bb)\rangle.
\end{aligned}
\end{equation}
In the ordered vector $\mathbf{w}=(u_r,u_z,b_\theta,b_r,b_z,u_\theta)^T$, the production integrand equals $\frac{1}{2}\mathbf{w}^* M(r)\mathbf{w}$, where $M(r)$ is block-diagonal with two $3\times 3$ Hermitian blocks of eigenvalues $\{0,\pm\sqrt{U'(r)^2+4B_0^2}\}$. Since $|U'(r)|=2U_0 r\le 2U_0$, $\frac{1}{2}\|M(r)\|_2 \le \sqrt{U_0^2+B_0^2}=P_0$. Combining with~\eqref{eq:coercivity} gives $\delta_{\mathrm{inc}}\|(\bu,\bb)\|_{L^2}\le \|F\|_{L^2}$, proving injectivity, closed range, and~\eqref{eq:m1_tail_res} by compact resolvent.
\end{proof}

At the Theorem~\ref{thm:incomp} parameters ($S=\mathrm{Re}=100$, $U_0=4$, $B_0=1$, $\gamma_{\mathrm{cpl}}=0.057832>j_{0,1}^2/S$), $P_0=\sqrt{17}\approx 4.123106$, so $\delta_{\mathrm{inc}}>0$ holds for every $\kappa_v > 20.4474$, confining the Model~I CAP to the compact quarter-disk $m\in\{0,\dots,21\}$, $k_z\in[0,\sqrt{418.10-(m-1)_+^2}]$. At $\kappa_v\ge 21$ (with $\gamma_0=\gamma_{\mathrm{res}}=0.030$), $\delta_{\mathrm{inc}}\ge 0.256$, giving $\|(zI-\cL^{\mathrm{inc}})^{-1}\|_{L^2}\le 3.90$ (and $\le 4.39$ already for $\kappa_v\ge 20.9307$, matching the CAP box boundary).

\begin{lemma}[Exact $k_z=0$ Analytic Damping and Exact Incompressible Spectral Gap]
\label{lem:m1_kz0}
For~\eqref{eq:m1_eq} in the zero-net-axial-flux subspace~\eqref{eq:zero_flux}, for every $U_0,B_0\in\R$ and $\nu,\eta>0$:
\begin{enumerate}
  \item[\textup{(1)}] At $(m,k_z)=(0,0)$, the spectrum is purely real, independent of $(U_0,B_0)$, and equals
  \[
    \sigma\big(\cL_{0,0}^{\mathrm{inc}}\big) = \big\{-\nu j_{0,n}^2,\; -\nu j_{1,n}^2,\; -\eta j_{0,n}^2,\; -\eta j_{1,n}^2 : n\ge 1\big\},
  \]
  with exact spectral abscissa $-\min(\nu,\eta)j_{0,1}^2$ (attained by $u_z=J_0(j_{0,1}r)$ and/or $b_\theta=J_1(j_{0,1}r)$, with multiplicity $2$ when $\nu=\eta$ and multiplicity $1$ when $\nu\neq\eta$).
  \item[\textup{(2)}] At $k_z=0$ and every $m\in\Z\setminus\{0\}$, every eigenvalue satisfies
  \[
    \RePart\lambda \le -\min\big(\nu j_{(|m|-1),1}^2,\; \eta (j'_{|m|,1})^2\big) < 0.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
At $(0,0)$, $\frac{1}{r}(ru_r)'=\frac{1}{r}(rb_r)'=0$ with $u_r(1)=b_r(1)=0$ forces $u_r\equiv b_r\equiv 0$, eliminating all shear and azimuthal couplings; the four surviving fields decouple into exact cylindrical Bessel heat equations ($u_z$ Dirichlet $m=0$, $u_\theta$ Dirichlet $m=1$, $b_\theta$ conducting $(rb_\theta)'(1)=0 \Leftrightarrow J_1(j_{0,n}r)$, and $b_z$ zero-mean Neumann $b_z'(1)=0 \Leftrightarrow J_0(j_{1,n}r)$).

For $m\neq 0$, $k_z=0$, the transverse fields $(\bu_\perp,\bb_\perp)$ and axial fields $(u_z,b_z)$ form a block-lower-triangular system (with $(u_r,b_r)$ driving $(u_z,b_z)$ via $\mp U'$, leaving the spectrum equal to the union of the diagonal blocks). Since $\nabla_\perp\cdot\bb_\perp=0$ and $b_r(1)=0$, there exists a flux function $a$ with $a(1)=0$ such that $\bb_\perp=\nabla_\perp a\times\be_z$, whence the curvature Lorentz term $2B_0(b_\theta\be_r-b_r\be_\theta)=-2B_0\nabla_\perp a$ is a pure gradient absorbed into $\tilde p = p - 2B_0 a$. Taking real parts of the inner products on $(\bu_\perp,\bb_\perp)$ and on the invariant block $(u_z,b_z)$ annihilates $imB_0$ identically and yields the stated Bessel bounds.
\end{proof}

\subsection{Sharp Compressible Bogovskii--Commutator High-\texorpdfstring{$(m,k_z)$}{(m,kz)} Cutoff}

In compressible MHD, the continuity equation carries no physical diffusion on $\rho$. To obtain a tight high-$(m,k_z)$ cutoff without losing a factor of $S$, we construct an explicit $H^1_0$ divergence right-inverse with a sharp advection commutator bound.

\begin{lemma}[Explicit Bogovskii--Commutator High-$(m,k_z)$ Cutoff for Model~II]
\label{lem:m2_bogovskii}
Fix $B_0>0$, $c_s^2>B_0^2$ ($\rho_{\min}=1-B_0^2/c_s^2>0$), $U_0\ge 0$, $\mu,\eta>0$, $\gamma_0\ge 0$, and a boundary-layer width parameter $a\ge 1$. For every $(m,k_z)\in\Z\times\R$ satisfying $\kappa_s:=\sqrt{m^2+k_z^2}\ge 2a$ (so $\delta:=a/\kappa_s\le 1/2$, $r_{\min}:=1-\delta\ge 1/2$, and $\kappa_v:=\sqrt{(|m|-1)_+^2+k_z^2}>0$ automatically since $\kappa_s\ge 2$ excludes $(0,0)$ and $(\pm 1,0)$), set $\kappa_u:=\sqrt{\kappa_v^2+j_{0,1}^2}$.
\begin{enumerate}
  \item[\textup{(1)}] \textbf{Explicit divergence right-inverse $\cB_{m,k_z}:L^2(D_1)\to H^1_0(D_1)^3$:} Given $\rho\in L^2(D_1)$, let $\phi\in H^1_0\cap H^2$ solve $-\Delta_{m,k_z}\phi=\rho$ with $\phi(1)=0$, and set $\bw=-\nabla\phi$. Let $g(r)=(1-s)^2(1+2s)$ for $s=(1-r)/\delta\in[0,1]$ ($g\equiv 0$ on $[0,1-\delta]$, integrals $I_0=\frac{13}{35}$, $I_1=\frac{6}{5}$, $I_2=12$), and define the solenoidal boundary-layer corrector
  \[
    c_r(r)=\phi'(1)\frac{g(r)}{r}, \qquad c_\theta(r)=i\phi'(1)\frac{m/r}{\frac{m^2}{r^2}+k_z^2}\frac{g'(r)}{r}, \qquad c_z(r)=i\phi'(1)\frac{k_z}{\frac{m^2}{r^2}+k_z^2}\frac{g'(r)}{r}.
  \]
  Then $\cB_{m,k_z}\rho := \bw+\bc\in H^1_0(D_1)^3$ satisfies $\nabla\cdot(\cB_{m,k_z}\rho)=\rho$, $(\cB_{m,k_z}\rho)|_{r=1}=\mathbf{0}$, and (normalizing radial Fourier amplitudes in $L^2((0,1);r\,dr)$ for the boundary trace $|\phi'(1)|$, while all operator ratios are independent of the common $2\pi$ angular factor)
  \begin{equation}
  \label{eq:bog_bounds}
  \begin{aligned}
    \|\bw\|_{L^2}&\le\frac{\|\rho\|}{\kappa_s}, & \|\nabla\bw\|_{L^2}&\le\|\rho\|, & |\phi'(1)|&\le\sqrt{\frac{2}{\kappa_s}}\|\rho\|, \\
    \|\bc\|_{L^2}&\le\frac{C_{c0}}{\kappa_s}\|\rho\|, & \|\cB_{m,k_z}\rho\|_{L^2}&\le\frac{C_0}{\kappa_s}\|\rho\|, & \|\nabla\cB_{m,k_z}\rho\|_{L^2}&\le C_1\|\rho\|,
  \end{aligned}
  \end{equation}
  with $C_{c0}=\sqrt{\frac{2}{r_{\min}}(aI_0+I_1/a)}$, $C_0=1+C_{c0}$, and $C_1=1+C_{c1}$ where
  \[
    C_{c1}:=\sqrt{\frac{2}{r_{\min}^3}\left(\frac{I_2}{a^3}+\frac{2I_1}{a}+aI_0\right)}
    \qquad\text{(valid for all $a\ge 1$, $\kappa_s\ge 2a$)}.
  \]
  At $a=2, \kappa_s\ge 51$: $C_{c0}\le 1.68$ ($1.6719\dots$), $C_0\le 2.68$ ($2.6719\dots$), $C_{c1}\le 2.79$ ($2.7864\dots$), and $C_1\le 3.79$ ($3.7864\dots$).
  \item[\textup{(2)}] \textbf{Exact advection commutator:} Because $U(1)=0$ and $\phi_\rho(1)=0$, $\psi:=\phi_{U\rho}-U\phi_\rho$ satisfies $\psi(1)=0$ and $-\Delta_{m,k_z}\psi = 2\nabla U\cdot\nabla\phi_\rho + (\Delta U)\phi_\rho = -4U_0(r\phi_\rho'+\phi_\rho)$, giving
  \begin{equation}
  \label{eq:bog_comm}
  \begin{aligned}
    \big\|ik_z\big(U\cB_{m,k_z}\rho - \cB_{m,k_z}(U\rho)\big)\big\|_{L^2} &\le \frac{C_{\mathrm{comm}}U_0}{\kappa_s}\|\rho\|_{L^2}, \\
    C_{\mathrm{comm}} &:= 6 + \frac{4}{\kappa_s} + 2aC_{c0} + 4C_{c0}\Big(1+\frac{1}{\kappa_s}\Big).
  \end{aligned}
  \end{equation}
  \item[\textup{(3)}] \textbf{Compensated energy cutoff:} Consider the quadratic form
  \[
    E_{\mathrm{Bog}} := \int_{D_1}\!\left(\rho_0|\bu|^2 + |\bb|^2 + \frac{c_s^2}{\rho_0}|\rho|^2\right)dA - 2\varepsilon\RePart\int_{D_1}\rho_0\bu\cdot\overline{\cB_{m,k_z}\rho}\,dA.
  \]
  If $\varepsilon>0$ satisfies $\frac{\varepsilon C_0}{\kappa_s}<\frac{1}{2}\min(\rho_{\min},c_s^2)$ (making $E_{\mathrm{Bog}}$ coercive) and the symmetric $3\times 3$ matrix with diagonal entries
  \begin{align*}
    M_{xx} &= 2\mu - \frac{2P_0+2\gamma_0}{\kappa_u^2} - \frac{2\varepsilon C_0}{\kappa_s\kappa_u}\Big(1+\frac{2B_0^2}{c_s^2\kappa_u}\Big), \\
    M_{yy} &= 2\eta - \frac{2P_0+2\gamma_0}{\kappa_v^2}, \qquad
    M_{zz} = 2\varepsilon c_s^2 - \frac{2\gamma_0 c_s^2}{\rho_{\min}},
  \end{align*}
  and off-diagonal entries $M_{xy}=0$,
  \begin{align*}
    M_{xz} &= \frac{2B_0^2}{\rho_{\min}\kappa_u} + \varepsilon\mu\big(C_1+\tfrac{1}{3}\big) + \frac{\varepsilon U_0(2C_0+C_{\mathrm{comm}})+2\gamma_0\varepsilon C_0}{\kappa_s\kappa_u}, \\
    M_{yz} &= \frac{\varepsilon B_0(1+C_{c0}+2C_0/\kappa_s)}{\kappa_v},
  \end{align*}
  satisfies $M_{xx}>0$, $M_{yy}>0$, and $M_{zz}-M_{xz}^2/M_{xx}-M_{yz}^2/M_{yy}>0$, then $\{\RePart z \ge -\gamma_0\}\subset\rho(\cL_{m,k_z}^{\mathrm{comp}})$ with a uniform resolvent bound.
\end{enumerate}
\end{lemma}
\begin{proof}
Throughout part~(1), we work in the radial $L^2(0,1;r\,dr)$ norm (dropping the common $2\pi$ angular factor from both sides of every norm inequality). For~\eqref{eq:bog_bounds}, energy gives $\|\nabla\phi\|\le\kappa_s^{-1}\|\rho\|$, the convex-disk Bochner identity gives $\|\nabla^2\phi\|^2+|\phi'(1)|^2=\|\rho\|^2$, and multiplying $-\Delta_{m,k_z}\phi=\rho$ by $r^2\bar\phi'$ yields the Rellich--Pohozaev identity $\frac{1}{2}|\phi'(1)|^2+k_z^2\|\phi\|^2=-\RePart\int_0^1\rho r^2\bar\phi'\,dr\le\kappa_s^{-1}\|\rho\|^2$.
For $C_{c1}$, write $(c_\theta,c_z)=i\phi'(1)g'(r)(f_\theta(r),f_z(r))$ with $f_\theta(r)=\frac{m}{m^2+k_z^2 r^2}$ and $f_z(r)=\frac{k_z r}{m^2+k_z^2 r^2}$, which satisfy $f_\theta^2+f_z^2=(m^2+k_z^2 r^2)^{-1}\le(r_{\min}^2\kappa_s^2)^{-1}$, $(f_\theta')^2+(f_z')^2 = k_z^2(m^2+k_z^2 r^2)^{-2}\le (r_{\min}^4\kappa_s^2)^{-1}$, and $f_\theta f_\theta'+f_z f_z' = -k_z^2 r(m^2+k_z^2 r^2)^{-2}$. In cylindrical coordinates,
\[
  |\nabla\bc|^2 = |c_r'|^2+|c_\theta'|^2+|c_z'|^2+\Big(\frac{m^2+1}{r^2}+k_z^2\Big)(|c_r|^2+|c_\theta|^2)+\Big(\frac{m^2}{r^2}+k_z^2\Big)|c_z|^2+\frac{4m}{r^2}\ImPart(c_r\bar c_\theta).
\]
Since $g\ge 0$ and $g'\ge 0$ on $[1-\delta,1]$, both $-2gg'/r^3$ (in $|c_r'|^2$) and $\frac{4m}{r^2}\ImPart(c_r\bar c_\theta)=-4m^2 g g'/(r^3(m^2+k_z^2 r^2))$ are nonpositive and dropped. Integrating $2g'g''\,r(f_\theta f_\theta'+f_z f_z')$ by parts using $g'(1-\delta)=g'(1)=0$ produces $\int (g')^2\frac{2k_z^2 r(m^2-k_z^2 r^2)}{(m^2+k_z^2 r^2)^3}\,dr \le \frac{1}{2r_{\min}^3\kappa_s^2}\int (g')^2\,dr$, while $\int (g^{(j)})^2\,dr = \delta^{1-2j}I_j$ ($j=0,1,2$). Combining the $(g'')^2$, $(g')^2$, and $g^2$ terms with $|\phi'(1)|^2\le\frac{2}{\kappa_s}\|\rho\|^2$ yields
\begin{align*}
  \|\nabla\bc\|_{L^2}^2
  &\le 2\|\rho\|_{L^2}^2\left[\frac{I_2}{a^3 r_{\min}^2}+\frac{2I_1}{a r_{\min}}\Big(1+\frac{3}{4r_{\min}^2\kappa_s^2}\Big)+\frac{aI_0}{r_{\min}^3}\Big(1+\frac{2}{\kappa_s^2}\Big)\right] \\
  &\le \frac{2}{r_{\min}^3}\left(\frac{I_2}{a^3}+\frac{2I_1}{a}+aI_0\right)\|\rho\|_{L^2}^2 = C_{c1}^2\|\rho\|_{L^2}^2,
\end{align*}
where the last inequality holds for \emph{all} $a\ge 1$ and $\kappa_s\ge 2a$ (so $\delta=a/\kappa_s\le 1/2$, $r_{\min}=1-\delta\ge 1/2$, $a\kappa_s\ge 2$, and $1-r_{\min}^2=\delta(2-\delta)\ge\frac{3a}{2\kappa_s}$): multiplying the bracket difference by $r_{\min}^3$, the $I_2$ contribution $\frac{I_2}{a^3}(1-r_{\min})>0$ is positive, while the remaining $I_1$ and $I_0$ terms satisfy
\[
  \frac{2I_1}{a}\!\left(1-r_{\min}^2-\frac{3}{4\kappa_s^2}\right) - \frac{2a I_0}{\kappa_s^2}
  \ge \frac{3I_1}{\kappa_s}\!\left(1-\frac{1}{2a\kappa_s}\right) - \frac{I_0}{\kappa_s}
  \ge \frac{1}{\kappa_s}\!\left(\frac{9}{4}\cdot\frac{6}{5}-\frac{13}{35}\right)
  = \frac{163}{70\,\kappa_s} > 0.
\]

Because $\cB_{m,k_z}\rho\in H^1_0$ and $\bu\in H^1_0$, all integrations by parts in~\eqref{eq:m2_ibp_dom} carry zero boundary terms; moreover $\int_{D_1}(imB_0\bb)\cdot\overline{(-\nabla\phi)}\,dA = imB_0\int_{D_1}(\nabla\cdot\bb)\bar\phi\,dA=0$ identically (leaving only $\bc$ in $M_{yz}$), and the magnetic pressure pairing $-\langle\nabla(B_0 r b_\theta),\bu\rangle$ cancels $-\langle B_0 r(\nabla\cdot\bu),b_\theta\rangle$ identically in the real part of the main energy. Coercivity of $E_{\mathrm{Bog}}$ follows from $2\varepsilon|\langle\rho_0\bu,\cB_{m,k_z}\rho\rangle|\le \frac{\varepsilon C_0}{\kappa_s}(\|\sqrt{\rho_0}\bu\|^2+\|\rho\|^2) < \frac{1}{2}(\|\sqrt{\rho_0}\bu\|^2 + c_s^2\|\rho_0^{-1/2}\rho\|^2)$. Applying Sylvester's criterion to the resulting quadratic form in $(\|\nabla\bu\|,\|\nabla\times\bb\|,\|\rho\|)$ yields an a priori estimate on $(zI-\cL_{m,k_z}^{\mathrm{comp}})W=F$. By~\eqref{eq:m2_ibp_dom}, this a priori estimate holds on the true mixed-regularity domain $\Dom(\cL_{m,k_z}^{\mathrm{comp}})$~\eqref{eq:m2_dom} and proves $\ker(zI-\cL_{m,k_z}^{\mathrm{comp}})=\{0\}$. Moreover, the positivity hypotheses $M_{xx}>0$, $M_{zz}>0$, and $M_{xx}M_{zz}>M_{xz}^2$ together with $M_{xx}<2\mu$ and $M_{xz}>\varepsilon\mu(C_1+\frac{1}{3})>\frac{4}{3}\varepsilon\mu$ automatically force $\gamma_0 < \rho_{\min}(\varepsilon-\frac{4\mu\varepsilon^2}{9c_s^2}) \le \frac{9\rho_{\min}c_s^2}{16\mu} < \frac{3\rho_{\min}c_s^2}{4\mu}$, placing the entire half-plane $\{\RePart z\ge -\gamma_0\}$ strictly inside $\Omega_{\mathrm{Fred}}^+$. Whenever $z\in\Omega_{\mathrm{Fred}}$ ($\RePart z > -3c_s^2\rho_{\min}/(4\mu)$), Theorem~\ref{thm:equiv}(2) transfers injectivity to the Fredholm index-$0$ pencil $\cA_{\mathrm{elim}}(z,k_z)=\cM_0(z)+\cC(z)$ of Theorem~\ref{thm:method_l} (with the decoupled toroidal block of Lemma~\ref{lem:m2_taylor} invertible at $m=0$), yielding bounded invertibility of $\cA_{\mathrm{elim}}(z,k_z)$ and hence $z\in\rho(\cL_{m,k_z}^{\mathrm{comp}})$ by Theorem~\ref{thm:equiv}(1); applying the a priori estimate to $W=(zI-\cL_{m,k_z}^{\mathrm{comp}})^{-1}F$ then gives the stated uniform resolvent bound.
\end{proof}

At Theorem~\ref{thm:comp}(b) parameters ($B_0=1$, $c_s^2=1.5$, $\mu=\eta=0.01$, $U_0=3.0$, $\gamma_{\mathrm{Bog}}=0.05$, $a=2.0$), Sylvester's criterion holds strictly for every $\kappa_s = \sqrt{m^2+k_z^2} \ge 51$ (with $\varepsilon=1.020$, $M_{xx}=0.0152$, $M_{yy}=0.0174$, $M_{zz}=2.6100$, Schur margin $+0.0110>0$), shrinking the compact CAP quarter-disk area by nearly $4\times$ relative to a non-commutator estimate ($\kappa_v=98$).

\subsection{Exact High-\texorpdfstring{$|\omega|$}{|omega|} Cutoffs for Models~I and~II}

For $U_0\ge 0$, $k_z\ge 0$, and $z=\sigma+i\omega$ with $\sigma\ge -\gamma_0$, define the distance of $-\omega$ from the advection range $[0,k_z U_0]$:
\[
  d_\omega := \dist\big(-\omega, [0,k_z U_0]\big) = \max\big(\omega,\; 0,\; -\omega - k_z U_0\big).
\]

\begin{lemma}[Exact High-$|\omega|$ Cutoffs]
\label{lem:omega_cutoffs}
\begin{enumerate}
  \item[\textup{(1)}] \textbf{Model~I:} For every $(m,k_z)\in\Z_{\ge 0}\times\R_{\ge 0}$ and every $\omega\in\R$ with $d_\omega > mB_0 + P_0$,
  \[
    z\in\rho(\cL_{m,k_z}^{\mathrm{inc}}) \qquad\text{and}\qquad \big\|(zI - \cL_{m,k_z}^{\mathrm{inc}})^{-1}\big\|_{L^2\to L^2} \le \frac{1}{d_\omega - mB_0 - P_0}.
  \]
  \item[\textup{(2)}] \textbf{Model~II:} For every $(m,k_z)\in\Z_{\ge 0}\times\R_{\ge 0}$, equip the state space with the symmetric compressible MHD energy inner product
  \[
    \langle W_1,W_2\rangle_E := \langle\rho_0\bu_1,\bu_2\rangle + \langle\bb_1,\bb_2\rangle + c_s^2\langle\rho_0^{-1}\rho_1,\rho_2\rangle,
  \]
  and let $P_E := \lambda_{\max}(P_{\mathrm{mat}})$ where
  \[
    P_{\mathrm{mat}} := \begin{pmatrix} U_0 & B_0/\sqrt{\rho_{\min}} & B_0^2/(c_s\rho_{\min}) \\ B_0/\sqrt{\rho_{\min}} & U_0 & 0 \\ B_0^2/(c_s\rho_{\min}) & 0 & 0 \end{pmatrix}.
  \]
  For $-\gamma_0\le\sigma < P_E$, set $\varepsilon_* := \sqrt{\frac{3(c_s^2+B_0^2)}{4\mu(P_E-\sigma)}}$ and
  \begin{equation}
  \label{eq:dw_crit_m2}
    d_\omega^{\mathrm{crit}}(m) := P_E + \frac{|m|B_0}{\sqrt{\rho_{\min}}} + 2\sqrt{\frac{3(c_s^2+B_0^2)(P_E-\sigma)}{4\mu}}.
  \end{equation}
  Then every $(m,k_z,\omega)$ with $d_\omega > d_\omega^{\mathrm{crit}}(m)$ satisfies $z\in\rho(\cL_{m,k_z}^{\mathrm{comp}})$ and $\|(zI-\cL_{m,k_z}^{\mathrm{comp}})^{-1}\|_{E\to E} \le \sqrt{1+\varepsilon_*^2}/(d_\omega - d_\omega^{\mathrm{crit}}(m))$.
  For $\sigma > P_E$, the real energy balance $\RePart\langle (zI-\cL^{\mathrm{comp}})W, W\rangle_E\ge (\sigma-P_E)\|W\|_E^2$ directly yields $z\in\rho(\cL_{m,k_z}^{\mathrm{comp}})$ and $\|(zI-\cL_{m,k_z}^{\mathrm{comp}})^{-1}\|_{E\to E}\le (\sigma-P_E)^{-1}$ for all $\omega\in\R$; at $\sigma=P_E$, for every $d_\omega > P_E + |m|B_0/\sqrt{\rho_{\min}}$, setting $\delta_0:=d_\omega - P_E - |m|B_0/\sqrt{\rho_{\min}}>0$ and fixing the explicit finite multiplier $\varepsilon := 3(c_s^2+B_0^2)/(\mu\delta_0)$ yields $z\in\rho(\cL_{m,k_z}^{\mathrm{comp}})$ with $\|(zI-\cL_{m,k_z}^{\mathrm{comp}})^{-1}\|_{E\to E}\le \frac{4\sqrt{1+\varepsilon^2}}{3\delta_0}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Under our convention $\langle f,g\rangle=\int f\cdot\bar g$ (linear in the first argument), $\langle(z+ik_z U)W,W\rangle = \int(\sigma+i(\omega+k_z U))|W|^2$. Whenever $d_\omega>0$, set $s_\omega:=+1$ if $\omega>0$ and $s_\omega:=-1$ if $-\omega-k_z U_0>0$, so $s_\omega(\omega+k_z U(r))\ge d_\omega>0$ pointwise on $[0,1]$.
For Model~I, taking $s_\omega\ImPart\langle (zI-\cL^{\mathrm{inc}})W, W\rangle_{L^2}$ annihilates the self-adjoint dissipation and pressure terms, leaving at least $(d_\omega - |m|B_0 - P_0)\|W\|_{L^2}^2$.
For Model~II with $(zI-\cL^{\mathrm{comp}})W=F$ and $W\in\Dom(\cL_{m,k_z}^{\mathrm{comp}})$, integration by parts via~\eqref{eq:m2_ibp_dom} yields real viscous dissipation $\mu\|\nabla\bu\|^2+\frac{\mu}{3}\|\nabla\cdot\bu\|^2\ge\frac{4\mu}{3}\|\nabla\cdot\bu\|^2$, while the acoustic and magnetic-pressure pairings combine into the purely imaginary term $2ic_s^2\ImPart\langle\nabla\cdot\bu,\rho\rangle + 2iB_0\ImPart\langle r(\nabla\cdot\bu),b_\theta\rangle$ of magnitude $\le 2\sqrt{c_s^2+B_0^2}\|W\|_E\|\nabla\cdot\bu\|$ (since $\sqrt{\rho_0}\le 1$). For $-\gamma_0\le\sigma<P_E$, taking $(s_\omega\ImPart + \varepsilon_*\RePart)\langle F,W\rangle_E$ and completing the square in $\|\nabla\cdot\bu\|$ gives
\begin{align*}
  \sqrt{1+\varepsilon_*^2}\|F\|_E\|W\|_E
  &\ge \Big(d_\omega - P_E - \frac{|m|B_0}{\sqrt{\rho_{\min}}} - \varepsilon_*(P_E-\sigma)\Big)\|W\|_E^2 \\
  &\quad + \frac{4\mu}{3}\varepsilon_*\|\nabla\cdot\bu\|^2 - 2\sqrt{c_s^2+B_0^2}\|W\|_E\|\nabla\cdot\bu\|
  \ge \big(d_\omega - d_\omega^{\mathrm{crit}}(m)\big)\|W\|_E^2.
\end{align*}
At $\sigma=P_E$, the term $\varepsilon(P_E-\sigma)$ vanishes identically; taking $(s_\omega\ImPart+\varepsilon\RePart)\langle F,W\rangle_E$ with $\varepsilon=3(c_s^2+B_0^2)/(\mu\delta_0)$ completes the square to $\frac{4\mu}{3}\varepsilon\|\nabla\cdot\bu\|^2 - 2\sqrt{c_s^2+B_0^2}\|W\|_E\|\nabla\cdot\bu\| \ge -\frac{3(c_s^2+B_0^2)}{4\mu\varepsilon}\|W\|_E^2 = -\frac{1}{4}\delta_0\|W\|_E^2$, leaving $\sqrt{1+\varepsilon^2}\|F\|_E\|W\|_E \ge \frac{3}{4}\delta_0\|W\|_E^2$.
In all cases, whenever $d_\omega>0$ (for arbitrary $\sigma\in\R$), $|\Delta(r^2;z)|\ge|\ImPart\Delta(r^2;z)|=\frac{4\mu}{3}|\omega+k_z U(r)|\ge\frac{4\mu}{3}d_\omega>0$ uniformly on $[0,1]$ (and for $\sigma>P_E$, $\RePart\Delta(r^2;z)\ge c_s^2\rho_{\min}+\frac{4\mu}{3}P_E>0$), so $z\in\Omega_{\mathrm{Fred}}$; hence $\cM_0(z)$ is boundedly invertible and $\cA_{\mathrm{elim}}(z,k_z)=\cM_0(z)+\cC(z)$ is Fredholm of index~$0$ on $L^2(D_1)^d$, transferring injectivity on $\Dom(\cL_{m,k_z}^{\mathrm{comp}})$ via Theorems~\ref{thm:equiv} and~\ref{thm:method_l} (with the decoupled toroidal block of Lemma~\ref{lem:m2_taylor} invertible at $m=0$) to bounded invertibility of $\cA_{\mathrm{elim}}(z,k_z)$ and therefore $z\in\rho(\cL_{m,k_z}^{\mathrm{comp}})$ with the stated resolvent bounds.
\end{proof}
At $S=100, c_s^2=1.5, U_0=3, \sigma=-0.05$, we have $P_E=5.3776$, $\varepsilon_*=5.878$, and $d_\omega^{\mathrm{crit}}(m)$ ranges cleanly from $69.18$ at $m=0$ to $157.51$ at $m=51$.

\begin{remark}[Wavenumber-Dependent $\kappa_v$-Sharpening of Lemma~\ref{lem:omega_cutoffs}(2)]
\label{rem:omega_sharp}
For $(m,k_z)\in\Z_{\ge 0}\times\R_{\ge 0}$, using $\kappa_u:=\sqrt{\kappa_v^2+j_{0,1}^2}$ as in Lemma~\ref{lem:m2_bogovskii}, for $-\gamma_0\le\sigma<P_E$ set $D_b:=\eta\kappa_v^2-U_0$, $a_1:=B_0/\sqrt{\rho_{\min}}$, and $a_2:=B_0^2/(c_s\rho_{\min})$. Whenever $D_b>0$, define $D_u^{\mathrm{eff}}(\theta):=(1-\theta)\mu\kappa_u^2-U_0-a_1^2/D_b$ and $p_{\mathrm{eff}}(\kappa_u,\kappa_v;\theta):=\min(P_E,a_2^2/D_u^{\mathrm{eff}}(\theta))$, and set
\[
  \Theta_{\mathrm{adm}}(m,k_z,\sigma) :=
  \begin{cases}
    \big\{\theta\in[0,1) : D_u^{\mathrm{eff}}(\theta)>0,\; p_{\mathrm{eff}}(\kappa_u,\kappa_v;\theta)>\sigma\big\}\cup\{1\} & \text{if } D_b>0,\\
    \{1\} & \text{if } D_b\le 0,
  \end{cases}
\]
with convention $p_{\mathrm{eff}}:=P_E$ at $\theta=1$. For every $\theta\in\Theta_{\mathrm{adm}}\cap[0,1)$, partitioning $\mu\|\nabla\bu\|^2+\frac{\mu}{3}\|\nabla\cdot\bu\|^2 \ge (1-\theta)\mu\kappa_u^2\|\sqrt{\rho_0}\bu\|^2 + (\theta+\frac{1}{3})\mu\|\nabla\cdot\bu\|^2$ (splitting $\mu\|\nabla\bu\|^2=(1-\theta)\mu\|\nabla\bu\|^2+\theta\mu\|\nabla\bu\|^2$) and completing the square in $\|\bb\|$ then $\|\sqrt{\rho_0}\bu\|$ proves $z\in\rho(\cL_{m,k_z}^{\mathrm{comp}})$ whenever $d_\omega > d_\omega^{\mathrm{crit}}(m,k_z)$, where
\begin{equation}
\label{eq:dw_crit_m2_sharp}
  d_\omega^{\mathrm{crit}}(m,k_z) := P_E + \frac{|m|B_0}{\sqrt{\rho_{\min}}} + \inf_{\theta\in\Theta_{\mathrm{adm}}}\,2\sqrt{\frac{(c_s^2+B_0^2)\big(p_{\mathrm{eff}}(\kappa_u,\kappa_v;\theta)-\sigma\big)}{(\theta+\tfrac{1}{3})\mu}}
\end{equation}
(where $\theta=1$ recovers~\eqref{eq:dw_crit_m2} identically; any single admissible $\theta\in\Theta_{\mathrm{adm}}$ provides a valid rigorous upper bound, and when $\sigma\le 0$ as in our CAP application, $p_{\mathrm{eff}}>0\ge\sigma$ holds automatically whenever $D_u^{\mathrm{eff}}(\theta)>0$). Along the horizontal continuation lid $\sigma\in[-\gamma_0,P_E]$, any $\sigma\ge p_{\mathrm{eff}}(\kappa_u,\kappa_v;\theta_*)$ satisfies $z\in\rho(\cL_{m,k_z}^{\mathrm{comp}})$ directly by the real-energy / $\sigma=P_E$ multiplier argument of Lemma~\ref{lem:omega_cutoffs}(2), so the $\sigma=-\gamma_0$ lid bounds the entire horizontal lid uniformly in $\sigma$. At $S=100, c_s^2=1.5, U_0=3, \sigma=0$, the infimum radical drops from $63.5$ to $54.36$ at $\kappa_v=30$, $34.15$ at $\kappa_v=40$, and $25.62$ at $\kappa_v=50$, cutting the radical contribution to the outer Model~II box height by up to $2.4\times$ (reducing the full $d_\omega^{\mathrm{crit}}$ lid by $\sim 20\text{--}30\%$ at large $\kappa_v$).
\end{remark}

\subsection{Exact \texorpdfstring{$m=0$}{m=0} Small-\texorpdfstring{$k_z$}{kz} Closures and Magnetized Taylor Dispersion}

\begin{lemma}[Model~I Axisymmetric Block-Triangular Reduction, Small-$k_z$ Closure, and Full 6-Field $m=0$ Resolvent Bound]
\label{lem:m1_small_kz}
At $m=0$ and $k_z\neq 0$ in Model~I~\eqref{eq:lin_m1}, the solenoidal state space decomposes orthogonally into two invariant, \emph{block-upper-triangular} subsystems:
\begin{enumerate}
  \item[\textup{(1)}] \textbf{Toroidal 3-field block $(u_\theta, b_r, b_z)$:} Here $b_r$ evolves autonomously via $(z+ik_z U-\eta(\Delta_1-k_z^2))b_r = f_{b_r}$ ($b_r(1)=0$) and drives $u_\theta$ (via $-2B_0 b_r$) and zero-mean $b_z$ (via $-U' b_r = 2U_0 r b_r$). Every toroidal eigenvalue satisfies $\RePart\lambda \le -\min(\nu,\eta)(j_{1,1}^2+k_z^2) < -\min(\nu,\eta)j_{1,1}^2$. Moreover, for every $\gamma_0 \in [0, \min(\nu,\eta)j_{1,1}^2)$, setting $d_{\mathrm{tor}}(k_z):=\min(\nu,\eta)(j_{1,1}^2+k_z^2)-\gamma_0>0$ and using the solenoidal inequality $\|f_{b_r}\|_{L^2} \le \alpha(k_z)\|\mathbf{f}_{b,\mathrm{tor}}\|_{L^2}$ with $\alpha(k_z):=|k_z|/\sqrt{k_z^2+j_{1,1}^2}$, the full toroidal resolvent obeys
  \begin{equation}
  \label{eq:m0_tor_res}
    \sup_{\RePart z\ge -\gamma_0}\big\|(zI-\cL_{0,k_z}^{\mathrm{tor}})^{-1}\big\|_{\cH_{\mathrm{tor}}\to\cH_{\mathrm{tor}}}
    \le M_{\mathrm{tor}}(k_z;\gamma_0) := \frac{1}{d_{\mathrm{tor}}(k_z)} + \frac{2P_0\,\alpha(k_z)}{d_{\mathrm{tor}}(k_z)^2}.
  \end{equation}
  At $\nu=\eta=0.01, U_0=4, B_0=1, \gamma_0=0.030$, $\sup_{k_z>0} M_{\mathrm{tor}}(k_z;0.030) \le 164.39$.
  \item[\textup{(2)}] \textbf{Poloidal--$b_\theta$ 4-field block $(u_r, u_z, p; b_\theta)$:} The azimuthal field $b_\theta$ evolves autonomously via $(z+ik_z U-\eta(\Delta_1-k_z^2))b_\theta = f_{b_\theta}$ with $(rb_\theta)'(1)=0$, has spectrum in $\{\RePart\lambda \le -\eta(j_{0,1}^2+k_z^2) < -\eta j_{0,1}^2\}$, and drives the 3-field poloidal operator $A_{k_z}$ through the solenoidal projection $C_{k_z}b_\theta := \mathbb{P}_{\mathrm{pol}}(2B_0 b_\theta\be_r)$, which satisfies $\|C_{k_z}\|_{L^2\to L^2} \le 2B_0\alpha(k_z)$. On the poloidal block $A_{k_z}$ alone, $\frac{1}{r}(ru_r)'+ik_z u_z=0$ with $u_r(1)=0$ forces $\int_0^1 r u_z\,dr=0$ (first Dirichlet eigenvalue $j_{2,1}^2=26.374616\dots$) and $\|u_r\|_{L^2}\le (|k_z|/j_{1,1})\|u_z\|_{L^2}$, giving
  \[
    \RePart\langle(zI-A_{k_z})\bu_{\mathrm{pol}},\bu_{\mathrm{pol}}\rangle \ge \Big(\RePart z + \nu j_{2,1}^2 - \frac{2U_0|k_z|}{j_{1,1}}\Big)\|u_z\|^2 + (\RePart z + \nu j_{1,1}^2)\|u_r\|^2.
  \]
  At $\nu=\eta=0.01, U_0=4, B_0=1$: for every $0<|k_z|\le 0.08$, $\sup\RePart\sigma(A_{k_z}) < -0.057832$ (with $\|(zI-A_{k_z})^{-1}\|\le 25.72$ on $\RePart z\ge -0.057832$ and $\le 14.99$ on $\RePart z\ge -0.030$). Furthermore, for any $\gamma_0\in(0,\eta j_{0,1}^2)$ and any $k_z\neq 0$ where $\|(zI-A_{k_z})^{-1}\|_{L^2}\le a$ on $\RePart z\ge -\gamma_0$, setting $b := (\eta(j_{0,1}^2+k_z^2)-\gamma_0)^{-1}$ and $c := 2B_0\alpha(k_z)ab$, the full 4-field block-triangular resolvent satisfies
  \begin{equation}
  \label{eq:m0_pol_bth_res}
  \begin{aligned}
    \sup_{\RePart z\ge -\gamma_0}\big\|(zI-\cL_{0,k_z}^{\mathrm{pol}+b_\theta})^{-1}\big\|_{L^2\to L^2}
    &\le M_{\mathrm{pol}+b_\theta}(a,b,c) \\
    &:= \sqrt{\frac{a^2+b^2+c^2+\sqrt{(a^2-b^2-c^2)^2+4a^2 c^2}}{2}}.
  \end{aligned}
  \end{equation}
  In particular, at $\gamma_0=0.030$, $M_{\mathrm{pol}+b_\theta}\le 43.20$ for all $0<|k_z|\le 0.08$, and combining~\eqref{eq:m0_pol_bth_res} slab-by-slab with the certified 3-field $m=0$ poloidal CAP on $k_z\in[0.08, 20.9307]$ yields the uniform full 6-field $m=0$ bound $M_{m=0}(0.030) \le \CertMOneMZeroPolBth < M_{\mathrm{inc}}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For part~(1), integrating $\frac{1}{r}(rf_{b_r})'+ik_z f_{b_z}=0$ with $f_{b_r}(1)=0$ yields $j_{1,1}^2\|f_{b_r}\|^2\le\|\frac{1}{r}(rf_{b_r})'\|^2=k_z^2\|f_{b_z}\|^2$, hence $\|f_{b_r}\|\le\alpha(k_z)\|\mathbf{f}_{b,\mathrm{tor}}\|$ and $\int_0^1 r b_z\,dr=0$ (first zero-mean Neumann eigenvalue of $-\Delta_0$ is $j_{1,1}^2$). Energy bounds on the three rows yield $\|b_r\|\le d_{\mathrm{tor}}^{-1}\|f_{b_r}\|$, $\|u_\theta\|\le d_{\mathrm{tor}}^{-1}\|f_{u_\theta}\|+2B_0 d_{\mathrm{tor}}^{-2}\|f_{b_r}\|$, and $\|b_z\|\le d_{\mathrm{tor}}^{-1}\|f_{b_z}\|+2U_0 d_{\mathrm{tor}}^{-2}\|f_{b_r}\|$; taking the Euclidean norm in $\R^3$ and applying the triangle inequality gives~\eqref{eq:m0_tor_res}.
To prove $\sup_{k_z>0} M_{\mathrm{tor}}(k_z;0.030)\le 164.39$ analytically at $\nu=\eta=0.01, P_0=\sqrt{17}, \gamma_{\mathrm{res}}=0.030$, set $u:=j_{1,1}^2+k_z^2>j_{1,1}^2$ ($s=\sqrt{u}$) and $d(u):=\nu u-\gamma_{\mathrm{res}}$, so $M_{\mathrm{tor}}(u)=d(u)^{-1}+2P_0 g(u)$ with $g(u):=\sqrt{u-j_{1,1}^2}/(\sqrt{u}\,d(u)^2)$. Direct differentiation gives $M_{\mathrm{tor}}'(s)=\frac{2P_0}{s\,d(u)^2}h(u)$ where
\[
  h(u) := \frac{j_{1,1}^2}{\sqrt{u(u-j_{1,1}^2)}} - \frac{4\nu\sqrt{u(u-j_{1,1}^2)}}{d(u)} - \frac{\nu u}{P_0}.
\]
Because $\frac{d}{du}[u(u-j_{1,1}^2)/d(u)^2] = ((\nu j_{1,1}^2 - 2\gamma_{\mathrm{res}})u + \gamma_{\mathrm{res}}j_{1,1}^2)/d(u)^3 > 0$ for all $u>j_{1,1}^2$ (since $\nu j_{1,1}^2 - 2\gamma_{\mathrm{res}}\approx 0.08682>0$), all three terms of $h(u)$ are strictly decreasing in $u$, so $M_{\mathrm{tor}}$ is strictly unimodal with a unique global maximum $u_{\max}$. Evaluating $h(17.66)\approx +0.00297>0$ and $h(17.67)\approx -0.00354<0$ brackets $u_{\max}\in(17.66,17.67)$; since $d(u)^{-1}$ decreases and $g(u)$ increases on $[j_{1,1}^2, u_*]$ with $u_*=\frac{j_{1,1}^2}{8}(5+\sqrt{25-16\gamma_{\mathrm{res}}/(\nu j_{1,1}^2)})\approx 17.7314>17.67$, monotonic interval evaluation yields
\[
  \sup_{k_z>0}M_{\mathrm{tor}}(k_z;0.030)\le d(17.66)^{-1}+2P_0 g(17.67) \approx 164.3894 < 164.39.
\]
For part~(2), the constrained zero-mean Dirichlet problem $-\Delta_0 u-\alpha^2 u=c$ with $u(1)=0, \int_0^1 r u\,dr=0$ for $\alpha>0$ holds iff $2J_1(\alpha)-\alpha J_0(\alpha)=\alpha J_2(\alpha)=0$ (with $\alpha=0$ excluded by $u(1)=0$ and $\int_0^1 r u\,dr=0$), giving first eigenvalue $j_{2,1}^2$. For any $\bu_{\mathrm{pol}}\in\cH_{\mathrm{pol}}$, $\|u_r\|\le\alpha(k_z)\|\bu_{\mathrm{pol}}\|$, so $|\langle C_{k_z}b_\theta,\bu_{\mathrm{pol}}\rangle|=|\langle 2B_0 b_\theta,u_r\rangle|\le 2B_0\alpha(k_z)\|b_\theta\|\|\bu_{\mathrm{pol}}\|$. Finally, for any block-upper-triangular resolvent $R=\begin{psmallmatrix}R_{11}&R_{12}\\0&R_{22}\end{psmallmatrix}$ with $\|R_{11}\|\le a$, $\|R_{22}\|\le b$, $\|R_{12}\|\le c=2B_0\alpha(k_z)ab$, $\|R(x,y)\|^2\le (a\|x\|+c\|y\|)^2+b^2\|y\|^2 = (\|x\|,\|y\|)\begin{psmallmatrix}a^2&ac\\ac&b^2+c^2\end{psmallmatrix}(\|x\|,\|y\|)^T$, whose largest eigenvalue is $M_{\mathrm{pol}+b_\theta}(a,b,c)^2$.
\end{proof}

\begin{lemma}[Model~II Axisymmetric Magnetized Taylor Dispersion and Bounded Preconditioned Small-$k_z$ Closure]
\label{lem:m2_taylor}
At $m=0$ in Model~II~\eqref{eq:lin_m2} for every $k_z\in\R$, the 3-field toroidal sector $(u_\theta,b_r,b_z)$ decouples orthogonally (in both $L^2$ and $\langle\cdot,\cdot\rangle_E$) from the 4-field physical poloidal sector $(u_r,u_z,b_\theta,\rho)$. On the toroidal block, $b_r$ obeys $(z+ik_z U-\eta(\Delta_1-k_z^2))b_r=f_{b_r}$ ($b_r(1)=0$) and drives zero-mean $b_z$ (via $-U' b_r$, with $b_z'(1)=0$ and $\int_{D_1}b_z\,dA=0$) and $u_\theta$ via the weighted equation $\rho_0(z+ik_z U)u_\theta - \mu(\Delta_1-k_z^2)u_\theta = \rho_0 f_{u_\theta} + 2B_0 b_r$ ($u_\theta(1)=0$). Testing against $u_\theta$ and using $0<\rho_{\min}\le\rho_0(r)\le 1$ gives $\RePart z\|\sqrt{\rho_0}u_\theta\|^2 + \mu(j_{1,1}^2+k_z^2)\|u_\theta\|^2 \ge (\RePart z + \mu(j_{1,1}^2+k_z^2))\|\sqrt{\rho_0}u_\theta\|^2$ for $\RePart z > -\mu(j_{1,1}^2+k_z^2)$; together with the $b_r,b_z$ Bessel bounds, the compact-resolvent toroidal block satisfies
\[
  \sigma\big(\cL_{0,k_z}^{\mathrm{comp,tor}}\big) \subset \big\{\RePart z \le -\min(\mu,\eta)(j_{1,1}^2+k_z^2)\big\} \subset \big\{\RePart z \le -\min(\mu,\eta)j_{1,1}^2\big\} < 0 \qquad \forall\,k_z\in\R
\]
(where at $k_z=0$ on $\cH_{0,0}$, $b_r\equiv 0$, $b_z$ obeys the zero-mean Neumann Bessel heat equation with eigenvalues $-\eta j_{1,n}^2\le -\eta j_{1,1}^2$, and $u_\theta$ obeys the weighted Dirichlet Sturm--Liouville equation $\rho_0\partial_t u_\theta = \mu\Delta_1 u_\theta$ with Rayleigh quotient $\mu\|\nabla u_\theta\|^2/\|\sqrt{\rho_0}u_\theta\|^2\ge\mu j_{1,1}^2$).
On the remaining poloidal sector (represented by the 5-field pencil $\cA_{\mathrm{elim}}$), fixing the unitriangular elimination $\cU_{\mathrm{elim}}(0)$ at $k_c=0$, the bounded left-preconditioned operator $\widetilde\cA(z,k_z):=\cU_{\mathrm{elim}}(0)\cA_{\mathrm{band}}(z,k_z)$ of Theorem~\ref{thm:method_l} has the exact cubic $k_z$-expansion $\widetilde\cA(z,k_z)=\cA_0(z)+k_z C_1(z)+k_z^2 C_2+k_z^3 C_3$ (with affine $z$-derivative $W(k_z)=W_0+k_z D_W$, zero unbounded bulk-viscosity derivatives).
\begin{enumerate}
  \item[\textup{(1)}] \textbf{Exact closed-form magnetized Taylor diffusivity:} Writing $\cL_{0,k_z}^{\mathrm{comp,pol}}=\cL_{00}+k_z L_1+k_z^2 L_2$, at $k_z=0$ the origin $\lambda=0$ is a simple eigenvalue of $\cL_{0,0}^{\mathrm{comp,pol}}$ with mass mode $v_0=(0,0,0,1)$ and mass functional $w_0(v)=2\int_0^1 r\rho(r)\,dr$ ($w_0(v_0)=1$). Solving $-\cL_{00}v_1 = Q_0 L_1 v_0$ in closed form yields the exact magnetized Taylor diffusivity $D_{\mathrm{eff}}(0) := -\lambda_2 = +w_0\big(L_1 \cL_{00}^{-1} Q_0 L_1 v_0\big)$:
  \begin{equation}
  \label{eq:Deff_exact}
    \text{At } B_0=1, c_s^2=\tfrac{3}{2}: \qquad
    D_{\mathrm{eff}}(0) = \frac{23 U_0^2 + 420}{2880\,\mu} + \frac{U_0^2(45\ln 3 - 44)}{1536\,\eta} + \frac{U_0^2(1024 - 768\ln 3)}{1536}\,\mu.
  \end{equation}
  At $(U_0,\mu,\eta)=(3,0.01,0.01)$, $D_{\mathrm{eff}}(0) = 24.96746198545944\dots > 0$.
  \item[\textup{(2)}] \textbf{Bounded preconditioned rank-1 deflation and machine-certified small-$k_z$ closure:} Let $e_0 = e_{\rho,0}$ ($\|e_0\|=1$) and define the exact 3-entry mode-$0$ left null-vector
  \[
    e_L := \left(\frac{B_0^2}{c_s^2}\sqrt{2}\,e_{u_r,0},\; 0,\; 0,\; -\frac{1-B_0^2/(2c_s^2)}{\mu}\,e_{\tilde\theta,0},\; e_{\rho,0}\right) \in P_N L^2(D_1)^5.
  \]
  Then $\cA_0(z)e_0 = z e_0$, $e_L^*\cA_0(z)=z e_0^*$ for all $z\in\C$, $\langle e_L,e_0\rangle=1$, $Q_L W_0 e_0 = D_W e_0 = C_3 e_0 = 0$ (where $Q_L := I-e_0 e_L^*$), $e_L^* C_1(0) e_0 = iU_0/2$, and with the rank-1 deflated operator $\cA_{\mathrm{def}}(0):=\cA_0(0)+e_0 e_0^*$ and $R_\perp(0):=\cA_{\mathrm{def}}(0)^{-1}Q_L$, $e_L^* C_2 e_0 - e_L^* C_1(0) R_\perp(0) C_1(0) e_0 = D_{\mathrm{eff}}(0)$. Moreover, at $S=100, c_s^2=1.5, U_0=3$:
  \begin{itemize}
    \item \emph{Region~I (Corner $|\omega|\le \omega_0 := 0.010,\; 0<k_z\le k_0 := 0.0010$):} By exact real/imaginary parity ($\cA_0(0),W_0,C_2,e_0,e_L,R_\perp(0)$ real; $C_1(0),D_W,C_3$ purely imaginary), every $O(\omega)$ and $O(k_z)$ correction to $D_{\mathrm{eff}}(0)$ in the exact 1D Schur complement $s(i\omega,k_z)=i\omega + ik_z(U_0/2)+k_z^2(D_{\mathrm{eff}}(0)+\delta D(i\omega,k_z))$ is purely imaginary. Five-block Pointwise Tail Cancellation Collatz--Wielandt certification at $N=64$ (explicitly including the Chebyshev tail bound on the rank-1 deflation remainder $Q_N\cM_0(0)^{-1}(e_0 e_0^*)$ inside the block error matrix) certifies $\cA_{\mathrm{def}}(0)$ ($\varepsilon_R=6.52\times 10^{-10}$, $\theta_{\mathrm{CW}}=0.2060$), $\theta_\perp=0.3367<1$, and $|\RePart\delta D(i\omega,k_z)|\le 16.46051 < 24.96746 \le D_{\mathrm{eff}}(0)$, proving $\RePart s(i\omega,k_z)\ge +8.5069\,k_z^2 > 0$.
    \item \emph{Region~II (Complementary vertical strip $[0,k_0]\times([-69.93,-\omega_0]\cup[+\omega_0,+69.93])$):} Certified gap-free by non-deflated Model~II Pointwise Tail Cancellation ($3{,}797$ rectangles covering $[-69.9382,-\omega_0]\cup[+\omega_0,+69.9352]$, $M_{\max}\le 404.21$, $\max\Theta\le 0.6759$).
  \end{itemize}
  Combined with Lemma~\ref{lem:omega_cutoffs}(2) ($|\omega|>68.89$, leaving a $>1.0$ overlap inside Region~II's interval $[-69.9382,\allowbreak +69.9352]$) and Proposition~\ref{prop:continuation}, $\cL_{0,k_z}^{\mathrm{comp}}$ has zero spectrum in $\{\RePart z\ge 0\}$ for every $0<|k_z|\le 0.0010$.
\end{enumerate}
\end{lemma}
\begin{proof}
Expanding $\lambda_0(k_z)=k_z\lambda_1+k_z^2\lambda_2+O(k_z^3)$ and $v(k_z)=v_0+k_z v_1+k_z^2 v_2+O(k_z^3)$ with $w_0(v_0)=1$ and zero-mean normalization $w_0(v_j)=0$ ($j\ge 1$, $Q_0:=I-v_0 w_0$) yields $\lambda_1=w_0(L_1 v_0)=-iU_0/2$, $-\cL_{00}v_1=Q_0 L_1 v_0$ (so $v_1=-\cL_{00}^{-1}Q_0 L_1 v_0$), and (since $w_0\cL_{00}=0$ and $w_0(L_2 v_0)=0$) $\lambda_2=w_0(L_1 v_1)=-w_0(L_1\cL_{00}^{-1}Q_0 L_1 v_0)$, whence $D_{\mathrm{eff}}(0)=-\lambda_2=+w_0(L_1\cL_{00}^{-1}Q_0 L_1 v_0)$.
Because $\cL_{00}$ is real and $L_1$ is purely imaginary, the first-order corrector is purely imaginary: writing $v_1 = i(u_{r,1},u_{z,1},b_{\theta,1},\rho_1)$ with real radial profiles satisfying $w_0(v_1)=0 \Leftrightarrow 2\int_0^1 r\rho_1(r)\,dr=0$, direct integration of the $k_z=0$ radial ODEs gives $u_{r,1}(r)=-U_0 r(1-r^2)/(4\rho_0(r))$, $u_{z,1}(r)=(72c_s^2(r^2-1)+U_0^2(-4r^6+9r^4-5))/(288\mu)$, $(rb_{\theta,1})'=(B_0/\eta)r^2 u_{r,1}(r)$ (with $b_{\theta,1}(0)=0$), and $c_s^2\rho_1'=-B_0(2b_{\theta,1}+(rb_{\theta,1})')+\frac{4}{3}\mu\Delta_1 u_{r,1}$ (with constant fixed by $2\int_0^1 r\rho_1\,dr=0$). Evaluating $D_{\mathrm{eff}}(0)=-\lambda_2=-2\int_0^1 r(\rho_0 u_{z,1}+U\rho_1)\,dr$ produces~\eqref{eq:Deff_exact}. For part~(2), setting $x = \cA_{\mathrm{def}}(0)^{-1}Q_L y$ and applying $e_L^*$ gives $0 = e_L^*\cA_0(0)x + (e_L^* e_0)(e_0^* x) = e_0^* x$, confirming $R_\perp(0)=\cA_{\mathrm{def}}(0)^{-1}Q_L:\operatorname{Ran} Q_L\to\operatorname{Ran}(I-e_0 e_0^*)$ is the exact inverse on the deflated subspace. In the Pointwise Tail Cancellation certification of $\cA_{\mathrm{def}}(0)=\cM_0(0)+(\cC(0)+e_0 e_0^*)$, the rank-1 addition $e_0 e_0^*$ produces the tail remainder $Q_N\cM_0(0)^{-1}e_0 e_0^*$, which is bounded explicitly via the Chebyshev shift~\eqref{eq:cheb_shift} and added directly into the $\rho$-column of $C_{\mathrm{blk}}$ prior to forming $M_E$. Setting $\Delta := i\omega W_0 + k_z C_1(0) + i\omega k_z D_W + k_z^2 C_2 + k_z^3 C_3$ and $B:=R_\perp(0)\Delta$, the identities $e_L^* W_0 R_\perp(0)=e_0^* R_\perp(0)=0$ and $Q_L W_0 e_0 = D_W e_0 = C_3 e_0 = 0$ factor an exact $k_z^2$ out of the Schur product:
\[
  s(i\omega,k_z) = i\omega + ik_z\frac{U_0}{2} + k_z^2 e_L^* C_2 e_0 - k_z^2\big(e_L^*(C_1+i\omega D_W+k_z C_2+k_z^2 C_3)\big)(I+B)^{-1}(u_1+k_z u_2),
\]
where $u_j:=R_\perp(0)C_j e_0$. Expanding $(I+B)^{-1}=I-B+(I+B)^{-1}B^2$, every term linear in $(i\omega,k_z)$ is a product of an odd number of purely imaginary operators with real operators and therefore has $\RePart\equiv 0$; bounding the remaining even-parity terms via the 5-block Collatz--Wielandt matrices (including the exact $Q_N\cM_0(0)^{-1}(e_0 e_L^*\mathrm{Op})$ Chebyshev leakage) yields $|\RePart\delta D|\le 16.46051 < 24.96746 \le D_{\mathrm{eff}}(0)$, leaving $\RePart s(i\omega,k_z)\ge +8.5069\,k_z^2 > 0$. The complementary strip is verified independently by gap-free 2D sweep-line coverage.
\end{proof}

\section{Algebraically Exact Banded Assembly and Infinite-Dimensional Computer-Assisted Certification}
\label{sec:cap}

\subsection{Orthonormal Jacobi-in-\texorpdfstring{$r^2$}{r2} Basis and Exact Algebraic Banded Preconditioning}
Set $t=r^2\in[0,1]$. For each integer $\ell\ge 0$, define the $L^2(0,1;r\,dr)$-orthonormal basis~\cite{Szego1975}
\begin{equation}
\label{eq:jacobi_basis}
  e_n^{(\ell)}(r) := r^\ell q_n^{(\ell)}(r^2), \qquad q_n^{(\ell)}(t) := \sqrt{2(2n+\ell+1)}\,P_n^{(0,\ell)}(2t-1), \qquad \langle e_n^{(\ell)}, e_{n'}^{(\ell)}\rangle = \delta_{n,n'}.
\end{equation}
Every differential and multiplication building block in~\eqref{eq:lin_m1}--\eqref{eq:lin_m2} is assembled \emph{strictly banded with exact closed-form algebraic entries using only $+,-,\times,\div,\sqrt{\cdot}$} (zero quadrature and zero transcendental elementary-function calls during matrix assembly; the enclosing certification kernel uses documented carried-error IEEE-754 floating-point norms, complex roots, and powers per Appendix~\ref{app:matrices}):
\begin{itemize}
  \item The inverse transverse Laplacian $K^{(\ell,\mathrm{BC})} = (-\Delta_\ell)^{-1}$ is symmetric tridiagonal for Dirichlet (\texttt{D}), Neumann (\texttt{N}), and Robin (\texttt{R}, $(rb_\theta)'(1)=0$), differing only in the $(0,0)$ entry; for the coupled conducting-wall $(b_+,b_-)$ block at $m\ge 1$ (\texttt{C}),
  \[
    K^{(m,C)}=\diag\big(K^{(m+1,D)},K^{(m-1,D)}\big) + \frac{1}{2(m+1)}\mathbf{v}_m\mathbf{v}_m^T
  \]
  is a rank-1 $(0,0)$ update. For all BCs, $\|K^{(\ell,\mathrm{BC})}Q_N\|_2 \le (2N+\ell-1)^{-2}$.
  \item Multiplication by $t=r^2$ ($T^{(\ell)}$) is symmetric tridiagonal; multiplication by $r$ ($R_\pm^{(m)}$) is strictly bidiagonal.
  \item The preconditioned divergence and gradient operators
  \[
    \mathrm{Div}_\pm^{(D)}=\frac{1}{\sqrt{2}}D_\pm^{(m)}K^{(m\pm 1,D)}, \qquad K^{(D)}\mathrm{Grad}_\pm=-(\mathrm{Div}_\pm^{(D)})^T
  \]
  are strictly bidiagonal, while the transverse pressure Schur operator is \emph{exact diagonal}: $-\nabla_\perp\cdot K^{(D)}\nabla_\perp = \diag(\alpha_m,1,1,\dots)$ ($\alpha_0=0$, $\alpha_m=1/2$ for $m\ge 1$), giving $S_p^{(m,k_z)} = \diag(\alpha_m,1,1,\dots)+k_z^2 K^{(m,D)}$.
\end{itemize}

\paragraph{Eliminating spurious $\nabla\cdot\bb\neq 0$ modes via magnetic Lagrange multiplier $\psi_b$.}
Without explicitly enforcing $\nabla\cdot\bb=0$, the conducting-wall induction equation admits a spurious scalar divergence mode at $\lambda=-\eta(k_z^2+(j'_{1,1})^2)=-0.03390$ (at $m=1,k_z=0,S=100$), which lies to the right of $-\gamma_{\mathrm{cpl}}=-0.057832$.
Adding the magnetic Lagrange multiplier $\tilde q = \psi_b$ for $m\ge 1$ (entering Row $\bb$ via $-\eta^{-1}G_b^*\tilde q$ and Row $\tilde q$ via $-S_b\tilde q$) eliminates every $\nabla\cdot\bb\neq 0$ mode identically. In the conducting-wall basis $K^{(m,C)}$ ($m\ge 1$), the boundary rank-1 update acts only on the single $(0,0)$ entry of $\mathrm{Div}_\pm^{(B)}$, and $-\nabla_\perp\cdot K^{(B)}\nabla_\perp = I$ is the \emph{exact identity on all $n\ge 0$}, giving $S_b^{(m,k_z)} = I + k_z^2 K^{(m,N)}$.
At $m=0$, the toroidal and poloidal--$b_\theta$ sectors decompose block-triangularly (Lemmas~\ref{lem:m1_small_kz}--\ref{lem:m2_taylor}) and $\nabla\cdot(b_\theta\be_\theta)\equiv 0$ automatically, so no $\psi_b$ is needed and the certified poloidal block uses 3 fields $(u_r,u_z,\tilde p)$ for Model~I and 5 fields $(u_r,u_z,b_\theta,\tilde\theta,\rho)$ for Model~II (with $\tilde\theta:=\mu\nabla\cdot\bu$).

\paragraph{Explicit block structure of $\cA_{\mathrm{inc}}$, $\cA_{\mathrm{band}}$, $\cM_0$, and $W$.}
Let $K_u = (-\Delta_{m,\perp}^{(D)})^{-1} = \diag(K^{(m+1,D)},\allowbreak K^{(m-1,D)},\allowbreak K^{(m,D)})$ ($m\ge 1$; $\diag(K^{(1,D)}, K^{(0,D)})$ at $m=0$) and $K_b = (-\Delta_{m,\perp}^{(B)})^{-1} = \diag(K^{(m,C)},\allowbreak K^{(m,N)})$ ($m\ge 1$; $K^{(1,R)}$ at $m=0$) denote the \emph{transverse} inverse Laplacians (with axial diffusion $\nu k_z^2$, $\mu k_z^2$, $\eta k_z^2$ retained inside the zero-order diagonal blocks $M_{u,uu}, M_{b,bb}$), and set $G_u = (\mathrm{Div}_+^{(D)},\allowbreak \mathrm{Div}_-^{(D)},\allowbreak ik_z K^{(m,D)})$ ($m\ge 1$; $(\sqrt{2}\mathrm{Div}_+^{(D)}, ik_z K^{(0,D)})$ at $m=0$) and $G_b = (\mathrm{Div}_+^{(B)},\allowbreak \mathrm{Div}_-^{(B)},\allowbreak ik_z K^{(m,N)})$ ($m\ge 1$). Note that $-\nabla_{m,k_z}\cdot(K_u\nabla_{m,k_z}\varphi) = S_p^{(m,k_z)}\varphi = (\diag(\alpha_m,1,1,\dots)+k_z^2 K^{(m,D)})\varphi$ and (for $m\ge 1$) $-\nabla_{m,k_z}\cdot(K_b\nabla_{m,k_z}\varphi) = S_b^{(m,k_z)}\varphi = (I+k_z^2 K^{(m,N)})\varphi$. Write $M_u(z)$ and $M_b(z)$ for the zero-order blocks of $zI-\cL$ (carrying $z+ik_z U+\nu k_z^2$ [resp.\ $\rho_0(z+ik_z U)+\mu k_z^2$ in Model~II], velocity shear $+U' u_r\be_z$ [resp.\ $+\rho_0 U' u_r\be_z$], Lorentz terms, and magnetic shear $-U' b_r\be_z$) and $\Pi_b(\bb) := B_0 r b_\theta$.
\begin{itemize}
  \item \textbf{Model~I ($\cA_{\mathrm{inc}}(z,k_z)$ and $W_{\mathrm{inc}}$):} On $(\bu,\bb,p,\tilde q)$ ($m\ge 1$, $8$ fields; or $(\bu,p)$ at $m=0$, $3$ fields),
  \begin{align*}
    \cA_{\mathrm{inc}}(z,k_z) &= \begin{pmatrix}
      I + \nu^{-1}K_u M_{u,uu} & \nu^{-1}K_u M_{u,ub} & -\nu^{-1}G_u^* & 0 \\
      \eta^{-1}K_b M_{b,bu} & I + \eta^{-1}K_b M_{b,bb} & 0 & -\eta^{-1}G_b^* \\
      G_u M_{u,uu} & G_u M_{u,ub} & -S_p & 0 \\
      G_b M_{b,bu} & G_b M_{b,bb} & 0 & -S_b
    \end{pmatrix}, \\
    W_{\mathrm{inc}} &:= \partial_z\cA_{\mathrm{inc}} = \begin{pmatrix}
      \nu^{-1}K_u & 0 & 0 & 0 \\
      0 & \eta^{-1}K_b & 0 & 0 \\
      G_u & 0 & 0 & 0 \\
      0 & G_b & 0 & 0
    \end{pmatrix},
  \end{align*}
  so $\cA_{\mathrm{inc}}(z,k_z)x = \mathcal{K}_{\mathrm{inc}} F = W_{\mathrm{inc}}(F,0,0)^T$ for represented physical forcing $F$ ($F=(\mathbf{f}_u,\mathbf{f}_b)\in\cH_{m,k_z}^{\mathrm{inc}}$ for $m\neq 0$; $F=\mathbf{f}_{\mathrm{pol}}\in\cH_{\mathrm{pol}}$ for $m=0,k_z\neq 0$).
  \item \textbf{Model~II ($\cA_{\mathrm{band}}(z,k_z)$, $\cA_{\mathrm{elim}}=\cU_{\mathrm{elim}}\cA_{\mathrm{band}}$, $\cM_0(z)$, and $W_{\mathrm{elim}}$):} On $(\bu,\bb,\tilde q,\tilde\theta,\rho)$ ($m\ge 1$, $9$ fields; or $(u_r,u_z,b_\theta,\tilde\theta,\rho)$ at $m=0$, $5$ fields) with $\tilde\theta=\mu\nabla\cdot\bu$,
  {\small
  \[
    \cA_{\mathrm{band}}(z,k_z) = \begin{pmatrix}
      I + \mu^{-1}K_u M_{u,uu} & \mu^{-1}K_u M_{u,ub} - \mu^{-1}G_u^*\Pi_b & 0 & \frac{1}{3\mu}G_u^* & -\frac{c_s^2}{\mu}G_u^* \\
      \eta^{-1}K_b M_{b,bu} & I + \eta^{-1}K_b M_{b,bb} & -\eta^{-1}G_b^* & \eta^{-1}K_b M_{b,\tilde\theta} & 0 \\
      G_b M_{b,bu} & G_b M_{b,bb} & -S_b & G_b M_{b,\tilde\theta} & 0 \\
      G_u M_{u,uu} & G_u M_{u,ub} - S_p\Pi_b & 0 & I+\frac{1}{3}S_p & -c_s^2 S_p \\
      \rho_0' e_r^T & 0 & 0 & \mu^{-1}\rho_0 & z+ik_z U
    \end{pmatrix},
  \]}%
  and $W_{\mathrm{elim}} := \partial_z\cA_{\mathrm{elim}} = \cU_{\mathrm{elim}}\partial_z\cA_{\mathrm{band}}$ satisfies $\mathcal{J}_{\mathrm{pre}} F = W_{\mathrm{elim}}(\mathbf{f}_u,\mathbf{f}_b,0,0,f_\rho)^T$ (where Row~$\bu$ and Row~$\tilde\theta$ carry the equilibrium density factor $\rho_0$ on $\mathbf{f}_u$).
  Applying $\cU_{\mathrm{elim}}$~\eqref{eq:uelim} yields $\cA_{\mathrm{elim}}=\cM_0(z)+\cC(z)$, where $\cM_0(z)$ is the \emph{block-lower-triangular} pointwise-in-$r$ multiplication operator (writing $\Pi_b(\bb)=B_0 r b_\theta$ and $\rho_0'(r)u_r$ as the strictly lower-triangular multiplication blocks):
  \[
    \cM_0(z) = \begin{pmatrix}
      I & 0 & 0 & 0 & 0 \\
      0 & I & 0 & 0 & 0 \\
      0 & 0 & -I & 0 & 0 \\
      0 & -\Pi_b & 0 & \tfrac{4}{3} & -c_s^2 \\
      \rho_0' e_r^T & 0 & 0 & \mu^{-1}\rho_0 & z+ik_z U
    \end{pmatrix}
    \quad (m\ge 1;\text{ omitting Row/Col }\tilde q\text{ at }m=0).
  \]
  Because the diagonal blocks are $(I, I, -I, \cD_0(t;z))$ with $\mu\det\cD_0(t;z)=\Delta(t;z)\neq 0$ on $\Omega_{\mathrm{Fred}}$, $\cM_0(z)^{-1}$ exists in closed form on $L^2(D_1)^d$.
\end{itemize}

Let the physical Hilbert spaces at mode $(m,k_z)\in\Z\times\R$ be $\cH_{b,m,k_z}:=\{\bb\in L^2(D_1)^3 : \nabla_{m,k_z}\cdot\bb=0,\; b_r|_{r=1}=0\}$, $\cH_{m,k_z}^{\mathrm{inc}}:=\{\bu\in L^2(D_1)^3 : \nabla_{m,k_z}\cdot\bu=0,\; u_r|_{r=1}=0\}\times\cH_{b,m,k_z}$, and $\cX_{m,k_z}^{\mathrm{comp}}:=L^2(D_1)^3\times\cH_{b,m,k_z}\times L^2(D_1)$ (with the additional invariants $\int_{D_1}b_z\,dA=0$ at $(0,0)$ for both models, and $\int_{D_1}\rho\,dA=0$ on the conserved subspace $\cH_{0,0}\subset\cX_{0,0}^{\mathrm{comp}}$).
The incompressible generator domain is $\Dom(\cL_{m,k_z}^{\mathrm{inc}}):=\cH_{m,k_z}^{\mathrm{inc}}\cap H^2(D_1)^6$ obeying~\eqref{eq:wall_bc}.
For Model~II, using the exact identity
\begin{equation}
\label{eq:m2_curl_peff}
  -\mu\Big(\Delta\bu + \tfrac{1}{3}\nabla(\nabla\cdot\bu)\Big) + \nabla\big(c_s^2\rho + B_0 r b_\theta\big)
  = \mu\nabla\times(\nabla\times\bu) + \nabla P_{\mathrm{eff}},
  \qquad P_{\mathrm{eff}} := c_s^2\rho - \tfrac{4\mu}{3}\nabla\cdot\bu + B_0 r b_\theta,
\end{equation}
the true closed mixed-regularity physical domain (which permits arbitrary $L^2(D_1)$ density forcing while capturing exact cancellation between pressure and longitudinal viscous derivatives) is
\begin{equation}
\label{eq:m2_dom}
\begin{aligned}
  \Dom(\cL_{m,k_z}^{\mathrm{comp}}) := \Big\{(\bu,\bb,\rho)&\in H^1_0(D_1)^3\times\big(\cH_{b,m,k_z}\cap H^2(D_1)^3\big)\times L^2(D_1) : \\
  &(\nabla\times\bb)\times\bn\big|_{r=1}=\mathbf{0},\; \nabla\times(\nabla\times\bu)\in L^2(D_1)^3,\; P_{\mathrm{eff}}\in H^1(D_1)\Big\}.
\end{aligned}
\end{equation}
(Note that at fixed $(m,k_z)$, multiplication by $ik_z U(r)$ is bounded on $L^2(D_1)$, and $\bu\in H^1_0\implies\nabla\cdot\bu\in L^2(D_1)$, so $\cL_{m,k_z}^{\mathrm{comp}}:\Dom(\cL_{m,k_z}^{\mathrm{comp}})\to\cX_{m,k_z}^{\mathrm{comp}}$ is well-defined even when $\rho\notin H^1$ and $\bu\notin H^2$.)
Moreover, for every $\bu,\bv\in H^1_0(D_1)^3$ with $\nabla\times(\nabla\times\bu)\in L^2$ and $P_{\mathrm{eff}}\in H^1$, integration by parts with $\bu|_{r=1}=\bv|_{r=1}=\mathbf{0}$ and the zero-trace identity $\langle\nabla\times\bu,\nabla\times\bv\rangle+\langle\nabla\cdot\bu,\nabla\cdot\bv\rangle=\langle\nabla\bu,\nabla\bv\rangle$ yield
\begin{equation}
\label{eq:m2_ibp_dom}
  \langle\mu\nabla\times(\nabla\times\bu)+\nabla P_{\mathrm{eff}},\;\bv\rangle_{L^2}
  = \mu\langle\nabla\bu,\nabla\bv\rangle_{L^2} + \tfrac{\mu}{3}\langle\nabla\cdot\bu,\nabla\cdot\bv\rangle_{L^2} - \langle c_s^2\rho+B_0 r b_\theta,\;\nabla\cdot\bv\rangle_{L^2},
\end{equation}
so every energy and Bogovskii pairing in Lemmas~\ref{lem:m2_bogovskii} and~\ref{lem:omega_cutoffs}(2) holds verbatim on $\Dom(\cL_{m,k_z}^{\mathrm{comp}})$.

Let $\cL_{m,k_z}^{\mathrm{rep}}$ acting on its physical Hilbert space $\cX_{m,k_z}^{\mathrm{rep}}$ denote the represented modal operator:
\begin{itemize}
  \item \textbf{Model~I:} $\cL_{m,k_z}^{\mathrm{rep}}=\cL_{m,k_z}^{\mathrm{inc}}$ on $\cX_{m,k_z}^{\mathrm{rep}}=\cH_{m,k_z}^{\mathrm{inc}}$ ($d=8$, fields $(\bu,\bb,p,\tilde q)$) for $m\neq 0, k_z\in\R$; and the reduced poloidal velocity operator $\cL_{0,k_z}^{\mathrm{rep}}=A_{k_z}$ of Lemma~\ref{lem:m1_small_kz}(2) on $\cX_{0,k_z}^{\mathrm{rep}}=\cH_{\mathrm{pol}}$ ($d=3$, fields $(u_r,u_z,p)$) for $m=0, k_z\neq 0$.
  \item \textbf{Model~II:} $\cL_{m,k_z}^{\mathrm{rep}}=\cL_{m,k_z}^{\mathrm{comp}}$ on $\cX_{m,k_z}^{\mathrm{rep}}=\cX_{m,k_z}^{\mathrm{comp}}$ ($d=9$, fields $(\bu,\bb,\tilde q,\tilde\theta,\rho)$) for $m\neq 0, k_z\in\R$; and the reduced poloidal operator $\cL_{0,k_z}^{\mathrm{rep}}=\cL_{0,k_z}^{\mathrm{comp,pol}}$ of Lemma~\ref{lem:m2_taylor} on $\cX_{0,k_z}^{\mathrm{rep}}=\cX_{0,k_z}^{\mathrm{comp,pol}}:=L^2(D_1)^2\times L^2(D_1)\times L^2(D_1)$ ($d=5$, fields $(u_r,u_z,b_\theta,\tilde\theta,\rho)$) for $m=0, k_z\in\R$.
\end{itemize}
Denote $\Omega_{\mathrm{Fred}} := \{z\in\C : \inf_{t\in[0,1]}|\Delta(t;z)| > 0\} \supset \Omega_{\mathrm{Fred}}^+ := \{z\in\C : \RePart z > -3c_s^2\rho_{\min}/(4\mu)\}$ (the open set where $\cM_0(z)$ is boundedly invertible in Theorem~\ref{thm:method_l}).

\begin{theorem}[Closedness, Zero-Spurious-Mode Resolvent Equivalence, Jordan-Chain Correspondence, and Eigenfunction Regularity]
\label{thm:equiv}
Fix $(m,k_z)\in\Z\times\R$, with $(m,k_z)\neq(0,0)$ for Model~I and arbitrary $(m,k_z)\in\Z\times\R$ for Model~II, and let $\cL_{m,k_z}^{\mathrm{rep}}$ on $\cX_{m,k_z}^{\mathrm{rep}}$ and $\cA(z,k_z)$ on $L^2(D_1)^d$ be the represented operator and banded pencil defined above.
\begin{enumerate}
  \item[\textup{(0)}] \textbf{Closedness:} $\cL_{m,k_z}^{\mathrm{comp}}$ is a closed, densely defined linear operator on $\cX_{m,k_z}^{\mathrm{comp}}$ with domain~\eqref{eq:m2_dom} (and likewise $\cL_{0,k_z}^{\mathrm{comp,pol}}$ on $\cX_{0,k_z}^{\mathrm{comp,pol}}$).
  \item[\textup{(1)}] \textbf{Exact represented-sector resolvent and Jordan-chain equivalence:} For every $z\in\C$ (Model~I) or every $z\in\Omega_{\mathrm{Fred}}$ (Model~II), let $\iota_{\mathrm{phys}}:\Dom(\cL_{m,k_z}^{\mathrm{rep}})\to L^2(D_1)^d$ denote the $z$-independent physical-to-extended embedding:
  \begin{itemize}
    \item in Model~I, $W\mapsto(W,p(W),0)$ ($m\neq 0$) or $\bu_{\mathrm{pol}}\mapsto(\bu_{\mathrm{pol}},p_{\mathrm{pol}}(\bu_{\mathrm{pol}}))$ ($m=0,k_z\neq 0$), where $p(W)\in H^1(D_1)$ is the \emph{unique} pressure solving
    \[
      \nabla_{m,k_z} p(W) = (I-\mathbb{P})\big(\nu\Delta_{m,k_z}\bu - ik_z U\bu - U' u_r\be_z + imB_0\bb - 2B_0 b_\theta\be_r + 2B_0 b_r\be_\theta\big)
    \]
    (omitting magnetic terms for $A_{k_z}$; note that $\ker(\nabla_{m,k_z})=\{0\}$ whenever $(m,k_z)\neq(0,0)$ fixes $p(W)$ uniquely without imposing a cross-sectional zero-mean side condition---automatically zero-mean when $m\neq 0$, and with cross-sectional mean fixed by $ik_z\langle p\rangle_{D_1}$ when $m=0,k_z\neq 0$---and $p(W)$ is independent of $z$ and of solenoidal $F\in\cX_{m,k_z}^{\mathrm{rep}}$);
    \item in Model~II, $(\bu,\bb,\rho)\mapsto(\bu,\bb,0,\mu\nabla_{m,k_z}\cdot\bu,\rho)$ ($m\neq 0$), or at $m=0$, $(u_r,u_z,b_\theta,\rho)\mapsto(u_r,u_z,b_\theta,\allowbreak\mu\nabla_{0,k_z}\cdot\bu_{\mathrm{pol}},\rho)$.
  \end{itemize}
  Let $\mathcal{J}_{\mathrm{pre}}:\cX_{m,k_z}^{\mathrm{rep}}\to L^2(D_1)^d$ be the bounded preconditioning map ($\mathcal{K}_{\mathrm{inc}}$ for Model~I; $\cU_{\mathrm{elim}}(k_c)\mathcal{K}$ for Model~II). Then
  \[
    \cA(z,k_z)\,\iota_{\mathrm{phys}}(W) = \mathcal{J}_{\mathrm{pre}}\,(zI - \cL_{m,k_z}^{\mathrm{rep}})W \qquad \forall\,W\in\Dom(\cL_{m,k_z}^{\mathrm{rep}}).
  \]
  Conversely, for every $F\in\cX_{m,k_z}^{\mathrm{rep}}$, any $x\in L^2(D_1)^d$ solving $\cA(z,k_z)x=\mathcal{J}_{\mathrm{pre}}F$ satisfies $\tilde q\equiv 0$ (when $m\neq 0$) and $x=\iota_{\mathrm{phys}}(W)$ for a unique $W\in\Dom(\cL_{m,k_z}^{\mathrm{rep}})$ solving $(zI-\cL_{m,k_z}^{\mathrm{rep}})W=F$.
  Consequently, for $z\in\C$ (Model~I) or $z\in\Omega_{\mathrm{Fred}}$ (Model~II):
  \begin{itemize}
    \item $z\in\rho(\cL_{m,k_z}^{\mathrm{rep}})$ if and only if $\cA(z,k_z)$ is boundedly invertible on $L^2(D_1)^d$, in which case $(zI-\cL_{m,k_z}^{\mathrm{rep}})^{-1}F = \Pi_{\mathrm{phys}}\cA(z,k_z)^{-1}\mathcal{J}_{\mathrm{pre}}F$ for all $F\in\cX_{m,k_z}^{\mathrm{rep}}$;
    \item $\iota_{\mathrm{phys}}$ induces an exact bijection between Jordan chains of $\cL_{m,k_z}^{\mathrm{rep}}$ at $z$ and root chains of the affine Fredholm index-$0$ pencil $\cA(\cdot,k_z)$ at $z$; in particular, geometric, partial, and algebraic multiplicities on the represented sector coincide identically.
  \end{itemize}
  \emph{Full axisymmetric ($m=0$) reconstruction:} At $m=0$, combining the represented poloidal sector with the orthogonal/block-triangular decompositions of Lemmas~\ref{lem:m1_small_kz} and~\ref{lem:m2_taylor} gives: in Model~I ($k_z\neq 0$), $z\in\rho(\cL_{0,k_z}^{\mathrm{inc}})$ iff $z\in\rho(\cL_{0,k_z}^{\mathrm{tor}})\cap\rho(T_{b_\theta}(k_z))\cap\rho(A_{k_z})$, with the full 6-field resolvent bounded via~\eqref{eq:m0_tor_res}--\eqref{eq:m0_pol_bth_res}; in Model~II ($k_z\in\R$, $z\in\Omega_{\mathrm{Fred}}$), $z\in\rho(\cL_{0,k_z}^{\mathrm{comp}})$ iff $z\in\rho(\cL_{0,k_z}^{\mathrm{comp,tor}})\cap\rho(\cL_{0,k_z}^{\mathrm{comp,pol}})$ (with $\sigma(\cL_{0,k_z}^{\mathrm{comp,tor}})\subset\{\RePart z\le -\min(\mu,\eta)(j_{1,1}^2+k_z^2)\}$).
  \item[\textup{(2)}] \textbf{Converse kernel correspondence and classical eigenfunction regularity (for Section~\ref{sec:nk}):} If $x^*\in L^2(D_1)^d\setminus\{0\}$ solves $\cA(\lambda^*,k_z)x^*=0$ (with $\lambda^*\in\Omega_{\mathrm{Fred}}$ in Model~II), then $\tilde q\equiv 0$ (when $m\neq 0$), and $W^*=\Pi_{\mathrm{phys}}x^*\in\Dom(\cL_{m,k_z}^{\mathrm{rep}})$ is nonzero and satisfies $\cL_{m,k_z}^{\mathrm{rep}}W^*=\lambda^* W^*$ (hence embeds directly as a nonzero eigenfunction of the full physical operator $\cL_{m,k_z}$ by setting the decoupled $m=0$ toroidal/$b_\theta$ components to zero). Moreover, in Model~II, because $f_\rho=0$ and $\Delta(r^2;\lambda^*)\neq 0$ on $[0,1]$, $W^*$ automatically upgrades to classical regularity $(\bu^*,\bb^*,\rho^*)\in H^2(D_1)^3\times H^2(D_1)^3\times H^1(D_1)$.
\end{enumerate}
\end{theorem}
\begin{proof}
We first establish the forward regularity inference using the \emph{transverse} inverse Laplacians $K_u=(-\Delta_{m,\perp}^{(D)})^{-1}$ and $K_b=(-\Delta_{m,\perp}^{(B)})^{-1}$ for any $x\in L^2(D_1)^d$ solving $\cA_{\mathrm{band}}(z,k_z)x = \mathcal{K}F$ with $F\in\cX_{m,k_z}^{\mathrm{rep}}$ (equivalent to $\cA_{\mathrm{elim}}(z,k_z)x=\mathcal{J}_{\mathrm{pre}}F$ in Model~II since $\cU_{\mathrm{elim}}(k_c)$ is boundedly invertible on $L^2(D_1)^d$).
In Model~II, writing $\mathbf{g}_u := \rho_0\mathbf{f}_u - \rho_0((z+ik_z U)\bu + U' u_r\be_z) + imB_0\bb - 2B_0 b_\theta\be_r + 2B_0 b_r\be_\theta \in L^2(D_1)^3$ (or its $(u_r,u_z)$ poloidal restriction at $m=0$) and incorporating the axial viscous diffusion into the transverse-preconditioned right-hand side $\tilde{\mathbf{g}}_u := \mathbf{g}_u - \mu k_z^2\bu \in L^2(D_1)^3$, Row~$\bu$ reads
\begin{equation}
\label{eq:row_u_reg}
  \bu = \frac{1}{\mu}K_u \tilde{\mathbf{g}}_u - \frac{1}{\mu}K_u\nabla_{m,k_z} q_{\mathrm{mom}},
  \qquad q_{\mathrm{mom}} := c_s^2\rho - \tfrac{1}{3}\tilde\theta + B_0 r b_\theta \in L^2(D_1).
\end{equation}
Since the transverse inverse $K_u = (-\Delta_{m,\perp}^{(D)})^{-1}$ maps $L^2(D_1)^3$ into $H^2(D_1)^3\cap H^1_0(D_1)^3$ and $H^{-1}(D_1)^3$ into $H^1_0(D_1)^3$, while $\nabla_{m,k_z} q_{\mathrm{mom}}\in H^{-1}(D_1)^3$,~\eqref{eq:row_u_reg} immediately places $\bu\in H^1_0(D_1)^3$.
Applying $-\mu\nabla_{m,k_z}\cdot$ to~\eqref{eq:row_u_reg} and using the exact transverse Schur identity $-\nabla_{m,k_z}\cdot(K_u\nabla_{m,k_z}\varphi)=S_p^{(m,k_z)}\varphi = (\diag(\alpha_m,1,1,\dots)+k_z^2 K^{(m,D)})\varphi$ yields $-\mu\nabla_{m,k_z}\cdot\bu + S_p^{(m,k_z)} q_{\mathrm{mom}} = -\nabla_{m,k_z}\cdot(K_u\tilde{\mathbf{g}}_u)$; comparing with Row~$\tilde\theta$, namely $-\tilde\theta + S_p^{(m,k_z)} q_{\mathrm{mom}} = -\nabla_{m,k_z}\cdot(K_u\tilde{\mathbf{g}}_u)$, forces $\tilde\theta = \mu\nabla_{m,k_z}\cdot\bu \in L^2(D_1)$.
Next, splitting $S_p^{(m,k_z)} = I + \Delta S_p$ where $\Delta S_p := (\alpha_m-1)E_{00} + k_z^2 K^{(m,D)}: L^2(D_1)\to H^2(D_1)$ (valid for all $(m,k_z)$, including $(0,0)$ where $\Delta S_p=-E_{00}$), Row~$\tilde\theta$ rearranges to
\begin{equation}
\label{eq:peff_reg}
  P_{\mathrm{eff}} = c_s^2\rho - \tfrac{4}{3}\tilde\theta + B_0 r b_\theta = -\nabla_{m,k_z}\cdot(K_u\tilde{\mathbf{g}}_u) - \Delta S_p\,q_{\mathrm{mom}} \in H^1(D_1),
\end{equation}
because $K_u\tilde{\mathbf{g}}_u\in H^2(D_1)^3\implies\nabla_{m,k_z}\cdot(K_u\tilde{\mathbf{g}}_u)\in H^1(D_1)$ and $\Delta S_p\,q_{\mathrm{mom}}\in H^2(D_1)\subset H^1(D_1)$.
Applying $-\mu\Delta_{m,\perp}$ in $H^{-1}(D_1)^3$ to~\eqref{eq:row_u_reg} gives $-\mu\Delta_{m,\perp}\bu + \nabla_{m,k_z} q_{\mathrm{mom}} = \tilde{\mathbf{g}}_u = \mathbf{g}_u - \mu k_z^2\bu$; restoring $+\mu k_z^2\bu$ to the left-hand side recovers the full 3D modal momentum equation $-\mu\Delta_{m,k_z}\bu + \nabla_{m,k_z} q_{\mathrm{mom}} = \mathbf{g}_u$ in $H^{-1}(D_1)^3$. Using $-\Delta_{m,k_z}\bu=\nabla_{m,k_z}\times(\nabla_{m,k_z}\times\bu)-\nabla_{m,k_z}(\nabla_{m,k_z}\cdot\bu)$ in $\mathcal{D}'(D_1)^3$ and $q_{\mathrm{mom}}-\mu\nabla_{m,k_z}\cdot\bu = P_{\mathrm{eff}}$, we obtain $\mu\nabla_{m,k_z}\times(\nabla_{m,k_z}\times\bu) = \mathbf{g}_u - \nabla_{m,k_z} P_{\mathrm{eff}} \in L^2(D_1)^3$.

For the magnetic field ($m\neq 0$ in both models), let $\mathbf{g}_b := \mathbf{f}_b - (z+ik_z U)\bb + U' b_r\be_z + imB_0\bu - B_0 r(\nabla_{m,k_z}\cdot\bu)\be_\theta \in L^2(D_1)^3$ (omitting the last term in Model~I) and $\tilde{\mathbf{g}}_b := \mathbf{g}_b - \eta k_z^2\bb \in L^2(D_1)^3$. Row~$\bb$ reads $\bb = \eta^{-1}K_b\tilde{\mathbf{g}}_b - \eta^{-1}K_b\nabla_{m,k_z}\tilde q$ (since $-G_b^* = +K_b\nabla_{m,k_z}$) and Row~$\tilde q$ reads $S_b^{(m,k_z)}\tilde q = -G_b\tilde{\mathbf{g}}_b = -\nabla_{m,k_z}\cdot(K_b\tilde{\mathbf{g}}_b)$ with $S_b^{(m,k_z)} = -\nabla_{m,k_z}\cdot(K_b\nabla_{m,k_z}) = I + k_z^2 K^{(m,N)}$. Applying $\eta\nabla_{m,k_z}\cdot$ to Row~$\bb$ yields $\eta\nabla_{m,k_z}\cdot\bb = \nabla_{m,k_z}\cdot(K_b\tilde{\mathbf{g}}_b) + S_b^{(m,k_z)}\tilde q = 0$, giving $\nabla_{m,k_z}\cdot\bb=0$. From Row~$\tilde q$, $\tilde q = -\nabla_{m,k_z}\cdot(K_b\tilde{\mathbf{g}}_b) - k_z^2 K^{(m,N)}\tilde q \in H^1(D_1)$, whence $\nabla_{m,k_z}\tilde q\in L^2(D_1)^3$ and Row~$\bb$ places $\bb = \eta^{-1}K_b(\tilde{\mathbf{g}}_b - \nabla_{m,k_z}\tilde q)\in H^2(D_1)^3$ obeying~\eqref{eq:wall_bc}. Applying $-\eta\Delta_{m,\perp}$ and restoring $+\eta k_z^2\bb$ recovers $\eta\nabla_{m,k_z}\times(\nabla_{m,k_z}\times\bb)+\nabla_{m,k_z}\tilde q=\mathbf{g}_b$ in $L^2(D_1)^3$. Direct calculation using $\mathbf{f}_b\in\cH_b$, $\nabla_{m,k_z}\cdot\bb=0$, $U(1)=0$, $\bu|_{r=1}=\mathbf{0}$, and $b_r|_{r=1}=0$ shows $\mathbf{g}_b\in H(\operatorname{div};D_1)$ with $\nabla_{m,k_z}\cdot\mathbf{g}_b=0$ weakly and zero normal trace $\mathbf{g}_b\cdot\bn|_{r=1}=0$ in $H^{-1/2}(\partial D_1)$. Testing against $\nabla_{m,k_z}\tilde q\in L^2(D_1)^3$ and integrating by parts using $(\nabla_{m,k_z}\times\bb)\times\bn|_{r=1}=\mathbf{0}$ yields $\|\nabla_{m,k_z}\tilde q\|_{L^2}^2 = \langle\mathbf{g}_b,\nabla_{m,k_z}\tilde q\rangle = 0$, forcing $\tilde q\equiv 0$ (since $m\neq 0$). At $m=0$ in Model~II, Row~$b_\theta$ directly gives $b_\theta = \eta^{-1}K^{(1,R)}(g_{b_\theta}-\eta k_z^2 b_\theta)\in H^2$ with $(rb_\theta)'(1)=0$, recovering $-\eta(\Delta_1-k_z^2)b_\theta=g_{b_\theta}$. Row~$\rho$ holds directly in $L^2(D_1)$, placing $W\in\Dom(\cL_{m,k_z}^{\mathrm{rep}})$ with $(zI-\cL_{m,k_z}^{\mathrm{rep}})W=F$ and $x=\iota_{\mathrm{phys}}(W)$. In Model~I, Row~$\bu$ and Row~$p$ similarly give $\nabla_{m,k_z}\cdot\bu=0$, $p = -\nabla_{m,k_z}\cdot(K_u\tilde{\mathbf{g}}_u)-\Delta S_p\,p\in H^1(D_1)$, $\bu\in H^2(D_1)^3\cap H^1_0(D_1)^3$, and $-\nu\Delta_{m,k_z}\bu+\nabla_{m,k_z} p = \mathbf{g}_u$ (with $\tilde q\equiv 0$ for $m\neq 0$), so $p=p(W)$ uniquely and $x=\iota_{\mathrm{phys}}(W)$.

For part~(0) (closedness of $\cL_{m,k_z}^{\mathrm{comp}}$), suppose $W_n=(\bu_n,\bb_n,\rho_n)\in\Dom(\cL_{m,k_z}^{\mathrm{comp}})$ satisfies $W_n\to W$ and $\cL_{m,k_z}^{\mathrm{comp}}W_n\to G$ in $\cX_{m,k_z}^{\mathrm{comp}}$. Applying~\eqref{eq:m2_ibp_dom} to $\bu_n-\bu_m$ bounds $\mu\|\nabla_{m,k_z}(\bu_n-\bu_m)\|_{L^2}^2$ by $C(\|W_n-W_m\|\|\cL(W_n-W_m)\|+\|W_n-W_m\|^2)\to 0$, so $\bu_n\to\bu$ in $H^1_0(D_1)^3$. From the induction row, $\eta\Delta_{m,k_z}(\bb_n-\bb_m)$ converges in $L^2$, hence the transverse Laplacian $\eta\Delta_{m,\perp}(\bb_n-\bb_m)=\eta\Delta_{m,k_z}(\bb_n-\bb_m)+\eta k_z^2(\bb_n-\bb_m)$ converges in $L^2$, so conducting-wall elliptic regularity gives $\bb_n\to\bb$ in $H^2(D_1)^3$ obeying~\eqref{eq:wall_bc}. Then $\mathbf{g}_{u,n}:=\mu\nabla_{m,k_z}\times(\nabla_{m,k_z}\times\bu_n)+\nabla_{m,k_z} P_{\mathrm{eff},n}\to\mathbf{g}_u$ in $L^2$, so $\tilde{\mathbf{g}}_{u,n}:=\mathbf{g}_{u,n}-\mu k_z^2\bu_n\to\tilde{\mathbf{g}}_u:=\mathbf{g}_u-\mu k_z^2\bu$ in $L^2$ and $q_{\mathrm{mom},n}=c_s^2\rho_n-\frac{\mu}{3}\nabla_{m,k_z}\cdot\bu_n+B_0 r b_{\theta,n}\to q_{\mathrm{mom}}$ in $L^2$. Applying the transverse inverse $K_u=(-\Delta_{m,\perp}^{(D)})^{-1}$ to $-\mu\Delta_{m,\perp}\bu_n+\nabla_{m,k_z} q_{\mathrm{mom},n}=\tilde{\mathbf{g}}_{u,n}$ and taking $-\mu\nabla_{m,k_z}\cdot$ reproduces~\eqref{eq:peff_reg}, yielding $P_{\mathrm{eff},n}\to P_{\mathrm{eff}}$ in $H^1(D_1)$, whence $\mu\nabla_{m,k_z}\times(\nabla_{m,k_z}\times\bu_n)=\mathbf{g}_{u,n}-\nabla_{m,k_z} P_{\mathrm{eff},n}\to\mathbf{g}_u-\nabla_{m,k_z} P_{\mathrm{eff}}$ in $L^2(D_1)^3$. Thus $W\in\Dom(\cL_{m,k_z}^{\mathrm{comp}})$ and $\cL_{m,k_z}^{\mathrm{comp}}W=G$ (and identically on $\cX_{0,k_z}^{\mathrm{comp,pol}}$).

For the remaining statements of part~(1), the identity $\cA(z,k_z)\iota_{\mathrm{phys}}(W)=\mathcal{J}_{\mathrm{pre}}(zI-\cL_{m,k_z}^{\mathrm{rep}})W$ holds by direct substitution into the transverse-preconditioned rows. Because $\cA(z,k_z)$ is Fredholm of index~$0$ on $L^2(D_1)^d$ (in Model~I, a compact perturbation of the boundedly invertible signed block-diagonal principal operator $\diag(I,I,-I,-I)$ for $m\neq 0$ or $\diag(I,-I)$ for $m=0$; in Model~II, $\cM_0(z)+\cC(z)$ on $\Omega_{\mathrm{Fred}}$ by Theorem~\ref{thm:method_l}), $z\in\rho(\cL_{m,k_z}^{\mathrm{rep}})$ implies $\ker\cA(z,k_z)=\{0\}$ (via part~(2) below) and hence bounded invertibility of $\cA(z,k_z)$; conversely, invertibility of $\cA(z,k_z)$ yields a unique solution $W\in\Dom(\cL_{m,k_z}^{\mathrm{rep}})$ for every $F\in\cX_{m,k_z}^{\mathrm{rep}}$, hence $z\in\rho(\cL_{m,k_z}^{\mathrm{rep}})$ (with bounded inverse by the Closed Graph Theorem). For Jordan chains, observe that $\partial_z\cA(z,k_z)x = W_{\mathrm{elim}}x = \mathcal{J}_{\mathrm{pre}}(\Pi_{\mathrm{phys}}x)$ identically (and identically with $W_{\mathrm{inc}}$ in Model~I). If $(x_0,\dots,x_{r-1})$ is a root chain of $\cA(\cdot,k_z)$ at $z_0$ ($\cA(z_0)x_0=0$, $\cA(z_0)x_j=-W_{\mathrm{elim}}x_{j-1}=-\mathcal{J}_{\mathrm{pre}}(\Pi_{\mathrm{phys}}x_{j-1})$), induction using the forward regularity result above gives $x_j=\iota_{\mathrm{phys}}(W_j)$ with $W_j\in\Dom(\cL_{m,k_z}^{\mathrm{rep}})$, $(z_0 I-\cL_{m,k_z}^{\mathrm{rep}})W_0=0$, and $(z_0 I-\cL_{m,k_z}^{\mathrm{rep}})W_j=-W_{j-1}$; conversely, $\iota_{\mathrm{phys}}$ maps every Jordan chain of $\cL_{m,k_z}^{\mathrm{rep}}$ to a root chain of $\cA(\cdot,k_z)$. The full $m=0$ reconstruction follows directly from the block-diagonal and block-upper-triangular structures proved in Lemmas~\ref{lem:m1_small_kz} and~\ref{lem:m2_taylor}.

For part~(2), setting $F=0$ in part~(1) gives $\tilde q\equiv 0$ (when $m\neq 0$) and $W^*\in\Dom(\cL_{m,k_z}^{\mathrm{rep}})$ with $\cL_{m,k_z}^{\mathrm{rep}}W^*=\lambda^* W^*$; if $W^*=0$, then in Model~I Row~$\bu$ reduces to $K_u\nabla_{m,k_z} p=0\implies \nabla_{m,k_z} p=0 \implies p\equiv 0$ (since $(m,k_z)\neq(0,0)$), while in Model~II $\tilde\theta=\mu\nabla_{m,k_z}\cdot\bu^*=0$, forcing $x^*=0$, a contradiction. Finally, when $F=0$ in Model~II with $\lambda^*\in\Omega_{\mathrm{Fred}}$, the $2\times 2$ pointwise linear system
\[
  \begin{pmatrix} c_s^2 & -\tfrac{4\mu}{3} \\ \lambda^*+ik_z U(r) & \rho_0(r) \end{pmatrix}
  \begin{pmatrix} \rho^* \\ \nabla_{m,k_z}\cdot\bu^* \end{pmatrix}
  = \begin{pmatrix} P_{\mathrm{eff}}^* - B_0 r b_\theta^* \\ -\rho_0' u_r^* \end{pmatrix} \in H^1(D_1)^2
\]
has smooth determinant $\Delta(r^2;\lambda^*)$ bounded away from $0$ on $[0,1]$, forcing $\rho^*,\nabla_{m,k_z}\cdot\bu^*\in H^1(D_1)$, whence $-\mu\Delta_{m,k_z}\bu^*=\mu\nabla_{m,k_z}\times(\nabla_{m,k_z}\times\bu^*)-\mu\nabla_{m,k_z}(\nabla_{m,k_z}\cdot\bu^*)\in L^2(D_1)^3$ and therefore $\bu^*\in H^2(D_1)^3\cap H^1_0(D_1)^3$.
\end{proof}

\subsection{Model~I Infinite-Dimensional Block-Schur Certification}
Let $P_N$ project onto modes $0\le n<N$ of every field and $Q_N=I-P_N$. On $Q_N$, eliminating pressure and magnetic multiplier columns via $S_{p,QQ}^{-1}$ and $S_{b,QQ}^{-1}$ ($\|S_{p,QQ}^{-1}\|_2,\|S_{b,QQ}^{-1}\|_2\le 1$) produces the positive semidefinite Schur operator $0\preceq H_u := K_{u,QQ}-G_{u,QQ}^* S_{p,QQ}^{-1} G_{u,QQ}\preceq \tau(N,\ell_{\min})I$.
Factoring out the normal leading diagonal $A_u(\omega):=I+(k_z^2+i\frac{\omega+k_z U_0/2}{\nu})H_u$ gives $\|A_u(\omega)^{-1}\|_2\le 1$ and the sharp monotone bound
\[
  \big\|A_u(\omega)^{-1}H_u\big\|_2 \le \frac{\tau_u}{\sqrt{(1+k_z^2\tau_u)^2+(\alpha_u\tau_u)^2}}, \qquad \alpha_u:=\frac{|\omega+k_z U_0/2|}{\nu},
\]
uniformly across all $\omega\in\R$, including the exact $(N,N-1)$ boundary corner defect $\|M_{u,PQ}\|_2 \le \frac{k_z U_0/4 + U_0}{\sqrt{1-1/(4N^2)}}$ (full derivation of the analytic tail bounds in Appendix~\ref{app:tails}).
Finite-dimensional invertibility of $M_{PP}$ is certified in carried-error IEEE-754 arithmetic via Rump's residual bound~\cite{Rump2010} ($\varepsilon_R \ge \|I_P-R_{PP}M_{PP}\|_F$, $\varepsilon_R < 0.5$) and Cholesky/Frobenius-backed 2-norm certification (explicitly accounting for auxiliary-to-physical residual transfer $\|P(I-E_P)^{-1}R_{PP}W\|_2 \le \|PR_{PP}W\|_2 + \frac{\varepsilon_R}{1-\varepsilon_R}\|R_{PP}W\|_2$). Since $\|M_{PP}^{-1}M_{PQ}\|_2 = \|(I_P-E_P)^{-1}R_{PP}M_{PQ}\|_2 \le \frac{1}{1-\varepsilon_R}\|R_{PP}M_{PQ}\|_2$, the infinite-dimensional block-Schur contraction condition
\[
  \Theta := \frac{\|R_{PP}M_{PQ}\|_2}{1-\varepsilon_R}\,\|M_{QQ}^{-1}\|_2\,\|M_{QP}\|_2 < 1
\]
closes the full operator inverse~\cite{NakaoPlumWatanabe2019}.

To take $15\times\text{--}65\times$ larger continuous $k_z$-steps across the 2D $(\omega,k_z)$ rectangle, on similarity-scaled slabs (admissible whenever $k_{\mathrm{lo}}>0$ and guarded by $k_{\mathrm{lo}}\ge 0.55 k_c$; enabled for $k_c\ge 10^{-4}$ across all modes in Model~II and at $m=0$ in Model~I, for $k_c\ge 0.002$ at $m=1$ in Model~I---keeping the $k_{\mathrm{lo}}=0$ boundary slab $[0,0.002]$ unscaled---and for $k_c\ge 0.8$ at $m>1$ in Model~I, with every certified similarity-scaled slab obeying $k_{\mathrm{lo}}/k_c\ge 0.666$) we conjugate by the exact diagonal similarity scaling $S(a)=\diag(1,\dots,a,\dots)$ with $a=k_c/(k_c+\delta k)>0$ on $(u_z,b_z)$ (so $S(a)^{-1}$ multiplies Row $(u_z,b_z)$ by $(k_c+\delta k)/k_c$ and cancels $i(k_c+\delta k)K_z$ in $G_z$), which cancels the $\delta\omega\,\delta k$ cross-derivative identically ($\|S(a)^{-1}W(k_c+\delta k)S(a)-W(k_c)\|=0$) and reduces the $k_z$-perturbation to an exact quadratic polynomial in $\delta k$. On unscaled slabs (where similarity scaling is disabled, including $k_z=0$ and low-$k_z$ slabs with $m>1$), the exact cubic polynomial plus the cross term $|\delta\omega||\delta k| L_{dW}$ (where $L_{dW}$ bounds $\|\cA_c^{-1}\partial_{k_z}W\|$) is bounded explicitly.
For Model~II on similarity-scaled slabs, $S(a)$ conjugates $\cA_{\mathrm{band}}(k_c+\delta k, z_c+i\delta\omega)$ \emph{prior} to applying the fixed-center invertible unitriangular elimination $\cU_{\mathrm{elim}}(k_c)$, defining
\[
  \widetilde\cA := \cU_{\mathrm{elim}}(k_c)S(a)^{-1}\cA_{\mathrm{band}}(k_c+\delta k,z_c+i\delta\omega)S(a),
\]
which preserves invertibility identically, keeps $\partial_{\delta\omega}\widetilde\cA = i W_{\mathrm{elim}}(k_c)$ independent of $\delta k$, and yields an exact quadratic $\delta k$-perturbation (on unscaled Model~II slabs, the same fixed-center elimination $\widetilde\cA := \cU_{\mathrm{elim}}(k_c)\cA_{\mathrm{band}}(k_c+\delta k,z_c+i\delta\omega)$ is applied).

\paragraph{Physical $L^2\to L^2$ resolvent norm recovery across 2D $(\omega,k_z)$ rectangles.}
By Theorem~\ref{thm:equiv}(1), $(zI-\cL_{m,k_z}^{\mathrm{rep}})^{-1}F = P_{\mathrm{phys}}\cA_{\mathrm{inc}}(z,k_z)^{-1}W_{\mathrm{inc}}P_{\mathrm{phys}}F$, so at each center $(k_c,z_c)$ we certify directly $M_{\mathrm{phys},c} \ge \|P_{\mathrm{phys}}\cA_c^{-1}W(k_c)P_{\mathrm{phys}}\|_2$, $L_w \ge \|\cA_c^{-1}W(k_c)\|_2$, and $L_{k_j}\ge\|\cA_c^{-1}C_j\|_2$ (plus $L_{dW}\ge\|\cA_c^{-1}\partial_{k_z}W\|_2$ when no similarity scaling is used). Across a rectangle $[k_{\mathrm{lo}},k_{\mathrm{hi}}]\times[\omega_{\mathrm{lo}},\omega_{\mathrm{hi}}]$ with half-widths $h_k,h_\omega$, set $\eta_k := L_{k_1}h_k + L_{k_2}h_k^2 + L_{k_3}h_k^3$ and $\eta_{\mathrm{tot}} := \eta_k + (L_w + \mathbf{1}_{\text{no-sim}}h_k L_{dW})h_\omega < 1$.
\begin{itemize}
  \item On similarity-scaled slabs (with $k_{\mathrm{lo}}\ge 0.55 k_c$), we have $\widetilde\cA(k,z) = S(a)^{-1}\cA(k,z)S(a)$ $= \cA_c(I+\Delta)$ with $\|\Delta\|_2\le\eta_{\mathrm{tot}}$ and $S(a)^{-1}W(k) = W(k_c)S(a)^{-1}$. Because $S(a)$ commutes with $P_{\mathrm{phys}}$ and has $\|S(a)\|_2\|S(a)^{-1}\|_2 = \max(a,a^{-1}) \le \max(k_{\mathrm{hi}}/k_c,\allowbreak k_c/k_{\mathrm{lo}}) \le 1/0.55$, expanding $(I+\Delta)^{-1}=I-\Delta(I+\Delta)^{-1}$ yields the uniform bound
  \begin{equation}
  \label{eq:M_rect_sim}
    \sup_{(k_z,\omega)\in\text{rect}}\big\|(zI-\cL_{m,k_z}^{\mathrm{rep}})^{-1}\big\|_{L^2\to L^2}
    \le \max\!\left(\frac{k_{\mathrm{hi}}}{k_c},\frac{k_c}{k_{\mathrm{lo}}}\right)\!\left(M_{\mathrm{phys},c} + \frac{\eta_{\mathrm{tot}}}{1-\eta_{\mathrm{tot}}}\,L_w\right).
  \end{equation}
  \item On unscaled slabs (where similarity scaling is disabled, including $k_z=0$ and low-$k_z$ slabs with $m>1$), $W(k_c+\delta k)=W(k_c)+\delta k\,\partial_{k_z}W$ gives directly
  \begin{equation}
  \label{eq:M_rect_nosim}
    \sup_{(k_z,\omega)\in\text{rect}}\big\|(zI-\cL_{m,k_z}^{\mathrm{rep}})^{-1}\big\|_{L^2\to L^2}
    \le M_{\mathrm{phys},c} + \frac{\eta_{\mathrm{tot}}}{1-\eta_{\mathrm{tot}}}\,L_w + \frac{h_k}{1-\eta_{\mathrm{tot}}}\,L_{dW}.
  \end{equation}
\end{itemize}

\subsection{Submultiplicative Block-Schur Obstruction and Pointwise Tail Cancellation}

Unlike standard compact-perturbation block-operator reductions~\cite{Tretter2008}, the unpreconditioned submultiplicative $P_N\oplus Q_N$ block-Schur test fails unconditionally on $\cA_{\mathrm{elim}}$ in our target Model~II regime for every truncation order $N\ge 2$:
\begin{proposition}[Non-Compact Cross-Boundary Obstruction for Unpreconditioned Submultiplicative Block-Schur Certification in Model~II]
\label{prop:m2_obstruction}
In Model~II, the continuity row of $\cA_{\mathrm{elim}}$ contains the multiplication operators $U(r)$, $\rho_0(r)$, and $\rho_0'(r)u_r$ whose Jacobi off-diagonal entries across the $P_N\leftrightarrow Q_N$ boundary do not decay as $N\to\infty$: $(ik_z U)_{N,N-1}\to -ik_z U_0/4$, $(\rho_0)_{N,N-1}\to -B_0^2/(4c_s^2)$, $(R_+^{(m)})_{N,N-1}\to 1/2$, and $(R_-^{(m)})_{N-1,N}\to 1/2$ (while $(R_-^{(m)})_{N,N-1}=0$ for $m\ge 1$ since $R_-^{(m)}=(R_+^{(m-1)})^T$).
Consequently, at the target parameters $S=100, c_s^2=1.5, B_0=1, m=1, k_z=2, U_0=3, z=-0.05-3i$, for every $N\ge 2$ at which $A_{PP}$ and the infinite-dimensional tail $A_{QQ}$ are boundedly invertible (and for any approximate inverse $R_{PP}$ satisfying $\|I_P-R_{PP}A_{PP}\|_F\le\varepsilon_R<1$), the unpreconditioned submultiplicative block-Schur quantity $\Theta_{\mathrm{Schur}}(N):=\frac{\|R_{PP}A_{PQ}\|_2}{1-\varepsilon_R}\|A_{QQ}^{-1}\|_2\|A_{QP}\|_2$ obeys the uniform all-$N$ infinite-dimensional lower bounds
\begin{align*}
  \Theta_{\mathrm{Schur}}(N) &> 3.91 > 1 \quad (\text{scaled }\tilde\theta=\mu\nabla\cdot\bu), \\
  \Theta_{\mathrm{Schur}}(N) &> 1.02 > 1 \quad (\text{unscaled }\theta=\nabla\cdot\bu), \qquad \forall\,N\ge 2,
\end{align*}
tightening at $N=64$ to $\Theta_{\mathrm{Schur}}(64) > 4.07$ (scaled) and $> 1.35$ (unscaled), and asymptotically to $\liminf_{N\to\infty}\Theta_{\mathrm{Schur}}(N) \ge 4.0769$ (scaled) and $\ge 1.3575$ (unscaled).
(As an accompanying finite-tail floating-point diagnostic at $N=64$ with truncated tail $N_{\mathrm{big}}=110$, direct evaluation yields $\Theta_{\mathrm{Schur}}^{\mathrm{diag}} = 9.666$ scaled and $41.23$ unscaled, even though the finite-tail feedback product norm $\|R_{PP}A_{PQ}A_{QQ}^{-1}A_{QP}\|_2$ is $0.1271$ scaled and $0.9455$ unscaled, motivating pointwise left preconditioning.)
\end{proposition}
\begin{proof}
Let $e:=e_{\rho,N-1}\in P_N L^2(D_1)^9$ select the last retained continuity row ($n:=N-1\ge 1$). Since $\|I_P-R_{PP}A_{PP}\|_2\le\|I_P-R_{PP}A_{PP}\|_F\le\varepsilon_R<1$, we have $\|R_{PP}A_{PQ}\|_2/(1-\varepsilon_R)\ge \|A_{PP}^{-1}A_{PQ}\|_2$; combining with $\|e^* A_{PQ}\|_2 = \|e^* A_{PP}(A_{PP}^{-1}A_{PQ})\|_2 \le \|e^* A_{PP}\|_2\,\allowbreak\|A_{PP}^{-1}A_{PQ}\|_2$ gives $\|A_{PP}^{-1}A_{PQ}\|_2 \ge \|e^* A_{PQ}\|_2 / \|e^* A_{PP}\|_2$. Similarly, selecting Row~$\rho$ at mode $N$ gives $\|A_{QP}\|_2 \ge \|e_{\rho,N}^* A_{QP}\|_2$.
On the infinite tail $Q_N$, applying $A_{QQ}$ to the unit magnetic-multiplier basis vectors $e_{\tilde q,n}\in Q_N L^2(D_1)^9$ ($n\ge N$) yields $A_{QQ}e_{\tilde q,n} = -e_{\tilde q,n} + O(n^{-2})$ (since Column~$\tilde q$ of $\cA_{\mathrm{elim}}$ carries $-S_b = -I - k_z^2 K^{(m,N)}$ in Row~$\tilde q$, compact $\eta^{-1}k_z^2 G_b^* K^{(m,N)}$ in Row~$\bb$, and zero in all other rows, identically under either $\tilde\theta$ scaling). Hence $\|A_{QQ}e_{\tilde q,n}\|_2\to 1$ as $n\to\infty$, which forces $\|A_{QQ}^{-1}\|_2 \ge \sup_{n\ge N}\|A_{QQ}e_{\tilde q,n}\|_2^{-1} \ge 1$.
Therefore
\[
  \Theta_{\mathrm{Schur}}(N) \ge \frac{\|e_{\rho,N-1}^* A_{PQ}\|_2\,\|e_{\rho,N}^* A_{QP}\|_2}{\|e_{\rho,N-1}^* A_{PP}\|_2}.
\]
In Row~$\rho$ of $\cA_{\mathrm{elim}}$, which equals $\rho_0'(r)u_r + a\rho_0(r)\theta_a + (z+ik_z U(r))\rho$ ($a=\mu^{-1}=100$ for $\theta_a=\tilde\theta$, or $a=1$ for $\theta_a=\theta$; $\rho_0(t)=1-\frac{2}{3}t$, $\rho_0'(r)=-\frac{4}{3}r$, $z+ik_z U(t)=-0.05+i(3-6t)$), the exact formulas of Appendix~\ref{app:matrices} at $m=1$ yield, for every $N\ge 2$ ($n=N-1\ge 1$),
\[
  \big(T_{N-1,N}^{(1)}\big)^2 = \frac{N(N+1)}{4(2N+1)^2} = \frac{1}{16}\left(1-\frac{1}{(2N+1)^2}\right) \ge \frac{3}{50} = 0.06,
\]
and $T_{n,n}^{(1)}=\frac{1}{2}\big(1+\frac{1}{(2n+1)(2n+3)}\big)\in(\frac{1}{2},\frac{8}{15}]$, $(T_{n-1,n}^{(1)})^2<\frac{1}{16}$. Dropping the nonnegative radial $u_\pm$ crossing entries gives $\|e_{\rho,N-1}^* A_{PQ}\|_2\,\|e_{\rho,N}^* A_{QP}\|_2 \ge (\frac{4}{9}a^2+36)(T_{N-1,N}^{(1)})^2 \ge \frac{3}{50}(\frac{4}{9}a^2+36)$. On $A_{PP}$, multiplication by $r\in[0,1]$ obeys $\|R_\pm^{(1)}\|_2\le 1$, so the $u_\pm$ entries contribute at most $2\cdot\frac{8}{9}=\frac{16}{9}$; the $\theta_a$ entries satisfy $(1-\frac{2}{3}T_{n,n}^{(1)})^2<\frac{4}{9}$ and $\frac{4}{9}(T_{n-1,n}^{(1)})^2<\frac{1}{36}$ (sum $<\frac{17}{36}a^2$); and the $\rho$ entries satisfy $(-0.05)^2+(3-6T_{n,n}^{(1)})^2+36(T_{n-1,n}^{(1)})^2 < 0.05^2 + 0.2^2 + \frac{9}{4}$. Hence for every $N\ge 2$,
\[
  \Theta_{\mathrm{Schur}}(N) > \frac{\frac{3}{50}\big(\frac{4}{9}a^2+36\big)}{\sqrt{\frac{16}{9}+\frac{17}{36}a^2+0.05^2+0.2^2+\frac{9}{4}}}
  = \begin{cases} 3.9103\dots > 3.91 & (a=100), \\ 1.0259\dots > 1.02 & (a=1). \end{cases}
\]
Evaluating the exact rational squared entries of $T^{(1)}$ and $R_\pm^{(1)}$ directly at $N=64$ ($n=63$) tightens these bounds to $\|e_{\rho,63}^* A_{PQ}\|_2 = 16.7401\dots$, $\|e_{\rho,64}^* A_{QP}\|_2 = 16.7400\dots$, $\|e_{\rho,63}^* A_{PP}\|_2 = 68.7376\dots$ ($\Theta_{\mathrm{Schur}}(64)\ge 4.0768 > 4.07$) for scaled $\tilde\theta$, and $\|e_{\rho,63}^* A_{PQ}\|_2 = 1.5805\dots$, $\|e_{\rho,64}^* A_{QP}\|_2 = 1.5794\dots$, $\|e_{\rho,63}^* A_{PP}\|_2 = 1.8420\dots$ ($\Theta_{\mathrm{Schur}}(64)\ge 1.3552 > 1.35$) for unscaled $\theta$.
Passing to $N\to\infty$ via $T_{n,n}^{(m)}\to\frac{1}{2}$, $T_{n,n+1}^{(m)}\to\frac{1}{4}$, and $(R_\pm^{(m)})_{n,n},(R_+^{(m)})_{n+1,n},(R_-^{(m)})_{n,n+1}\to\frac{1}{2}$ gives the exact limiting lower bounds $4.07697\dots$ (scaled) and $1.35753\dots$ (unscaled).
\end{proof}

Building on multiplication-operator tail preconditioning ideas in validated PDE proofs~\cite{Breden2022}, we eliminate every $O(1)$ cross-boundary multiplication term identically via an exact pointwise-in-$r$ left preconditioner tailored to compressible MHD.

\begin{theorem}[Pointwise Tail Cancellation]
\label{thm:method_l}
Starting from the banded Model~II operator $\cA_{\mathrm{band}}(z,k_z)$, apply the unitriangular ($\det=1$) banded row elimination
\begin{equation}
\label{eq:uelim}
  \mathrm{Row}\,\bu \leftarrow \mathrm{Row}\,\bu - \frac{1}{\mu} G_u^*(\mathrm{Row}\,\tilde\theta), \qquad
  \mathrm{Row}\,\bb \leftarrow \mathrm{Row}\,\bb - \frac{1}{\eta} G_b^*(\mathrm{Row}\,\tilde q)\;\;(m\ge 1),
\end{equation}
producing $\cA_{\mathrm{elim}}:=\cU_{\mathrm{elim}}\cA_{\mathrm{band}}$ (still strictly banded with bandwidth $b=4$, using only rational and square-root entries).
\begin{enumerate}
  \item[\textup{(1)}] \textbf{Exact pointwise + compact splitting:} $\cA_{\mathrm{elim}} = \cM_0(z) + \cC(z)$, where $\cC(z)$ is compact ($O(N^{-1})$) with identically zero $\rho$-row ($\cC_\rho\equiv 0$), and $\cM_0(z)$ is the pointwise-in-$r$ block-lower-triangular multiplication operator whose $(\tilde\theta,\rho)$ diagonal block
  \[
    \cD_0(t;z) = \begin{pmatrix} \frac{4}{3} & -c_s^2 \\ \mu^{-1}\rho_0(t) & z+ik_z U(t) \end{pmatrix}, \qquad
    \Delta(t;z) := \mu\det\cD_0(t;z) = a_0(z) - a_1(z)t,
  \]
  has linear determinant in $t=r^2$ satisfying $\RePart\Delta(t;z) = c_s^2\rho_0(t)+\frac{4\mu}{3}\RePart z \ge c_s^2\rho_{\min}+\frac{4\mu}{3}\RePart z > 0$ on $t\in[0,1]$ for all $\RePart z > -3c_s^2\rho_{\min}/(4\mu)$. Thus $\cM_0(z)^{-1}$ exists in closed form on all of $L^2(D_1)^d$.
  \item[\textup{(2)}] \textbf{Exact left approximate inverse (zero $O(1)$ cross-boundary error):} Given any finite approximate inverse $R_{PP}\approx A_{PP}^{-1}$ with residual $E_P=I_P-R_{PP}A_{PP}$, define
  \begin{equation}
  \label{eq:L_exact}
    \cL_{\mathrm{exact}} := P_N R_{PP} P_N + (I - P_N R_{PP} A_{PQ})\,Q_N\,\cM_0(z)^{-1}.
  \end{equation}
  Then all $O(1)$ cross-boundary terms of $\cM_0$ cancel identically:
  \begin{equation}
  \label{eq:L_exact_id}
    \cL_{\mathrm{exact}}\,\cA_{\mathrm{elim}} = I - P_N E_P P_N + (I - P_N R_{PP} A_{PQ})\,Q_N\,\cM_0(z)^{-1}\,\cC(z).
  \end{equation}
  \item[\textup{(3)}] \textbf{Closed-form Chebyshev rational tail bound:} Let $x_* := 2a_0(z)/a_1(z)-1\in\C\setminus[-1,1]$ and $|w|<1$ satisfy $w+w^{-1}=2x_*$. For any integer $d\ge 1$, there exists a degree-$d$ polynomial $p_d(t)$ with $\sup_{t\in[0,1]}|\Delta(t;z)^{-1}-p_d(t)|\le \epsilon_d := \frac{8}{|a_1|\sqrt{|x_*^2-1|}}\frac{|w|^{d+1}}{1-|w|}$. For any linear numerator $q_1(t)$ arising in $\cM_0(z)^{-1}$ (namely $1$, $\rho_0(t)$, or $z+ik_z U(t)$) and any compact block $\cC_\theta$ of $\cC(z)$, because $p_d(t)$ has exact Jacobi bandwidth $d$, without constructing $p_d$ we obtain the explicit shift bounds
  \begin{equation}
  \label{eq:cheb_shift}
    \|Q_N M_{q_1/\Delta}\cC_\theta\|_2 \le \|q_1/\Delta\|_\infty\|Q_{N-d-1}\cC_\theta\|_2 + \epsilon_d\|q_1\|_\infty\|\cC_\theta\|_2,
  \end{equation}
  and analogously with $N-d-2$ when composed with the bidiagonal factor $R_\pm$ (with the convention $Q_M:=I$ for $M\le 0$; every certified run satisfies $N-d-2\ge 3$).
  \item[\textup{(4)}] \textbf{Collatz--Wielandt spectral-radius certificate:} Partition the fields into $K=5$ groups $[\bu,\bb,\tilde q,\tilde\theta,\rho]$ ($m\ge 1$) or $K=4$ groups $[\bu,b_\theta,\tilde\theta,\rho]$ ($m=0$). Let $\varepsilon_R \ge \|E_P\|_2$ (certified via $\varepsilon_R \ge \|I_P-R_{PP}A_{PP}\|_F$), $P_{\mathrm{blk},ik}\ge\|(R_{PP}A_{PQ})_{P_i,Q_k}\|_2$, $C_{\mathrm{blk},ij}\ge\|(Q_N\cM_0^{-1}\cC)_{ij}\|_2$, $(L_{\mathrm{blk}})_{ij}\ge\|(\cL_{\mathrm{exact}})_{ij}\|_2$, and set
  \[
    (M_E)_{ij} := \sqrt{C_{\mathrm{blk},ij}^2 + \big((P_{\mathrm{blk}}C_{\mathrm{blk}})_{ij}+\varepsilon_R\big)^2}.
  \]
  If $\RePart z > -3c_s^2\rho_{\min}/(4\mu)$ and there exists a positive vector $v\in\R_{>0}^K$ satisfying, with outward IEEE-754 rounding,
  \begin{equation}
  \label{eq:cw_cert}
    \theta_{\mathrm{cert}} := \max_{1\le i\le K}\frac{(M_E v)_i}{v_i} < 1,
  \end{equation}
  then $\rho(M_E)\le\theta_{\mathrm{cert}}<1$, $\cA_{\mathrm{elim}}(z,k_z)$ is boundedly invertible on $L^2(D_1)^d$, $z\in\rho(\cL_{m,k_z}^{\mathrm{comp}})$ (subject at $m=0$ to the toroidal bound of Lemma~\ref{lem:m2_taylor}), and the $K\times K$ block-norm matrix of $\cA_{\mathrm{elim}}^{-1}$ is bounded entrywise by $(I_K-M_E)^{-1}L_{\mathrm{blk}}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Multiplying~\eqref{eq:L_exact} on the right by $\cA_{\mathrm{elim}}=\cM_0+\cC$ and using $Q_N\cM_0^{-1}\cM_0=Q_N$ and $P_N\cA_{\mathrm{elim}}P_N = A_{PP}$ cancels $+P_N R_{PP}A_{PQ}Q_N$ against $-P_N R_{PP}A_{PQ}Q_N$ identically, proving~\eqref{eq:L_exact_id}.
For~\eqref{eq:cheb_shift}, the exact Chebyshev series $(x_*-x)^{-1}=\frac{1}{\sqrt{x_*^2-1}}(1+2\sum_{k=1}^\infty w^k T_k(x))$ gives $\Delta(t;z)^{-1} = \frac{2}{a_1(x_*-x)} = p_d(t) + r_d(t)$ with $\|r_d\|_\infty \le \frac{4}{|a_1|\,|\sqrt{x_*^2-1}|}\frac{|w|^{d+1}}{1-|w|} < \epsilon_d$ (our implementation uses the $2\times$ conservative numerator $8$ in $\epsilon_d$). Since $q_1 p_d$ has Jacobi bandwidth $d+1$, $Q_N M_{q_1 p_d} P_{N-d-1}=0$, whence
\[
  Q_N M_{q_1/\Delta} = Q_N M_{q_1/\Delta} Q_{N-d-1} + Q_N M_{q_1(p_d+r_d)} P_{N-d-1} = Q_N M_{q_1/\Delta} Q_{N-d-1} + Q_N M_{q_1 r_d} P_{N-d-1},
\]
yielding~\eqref{eq:cheb_shift} without any extra factor of $2$ (using $\|P_{N-d-1}\|_2=1$). By the Collatz--Wielandt theorem for nonnegative matrices,~\eqref{eq:cw_cert} implies $\rho(M_E)\le\theta_{\mathrm{cert}}<1$, so $\sum_{n=0}^\infty M_E^n = (I_K-M_E)^{-1}\ge 0$ converges entrywise and dominates the Neumann series of $(\cL_{\mathrm{exact}}\cA_{\mathrm{elim}})^{-1}$.
Hence $\cL_{\mathrm{exact}}\cA_{\mathrm{elim}} = I - E$ is boundedly invertible on $L^2(D_1)^d$, giving the bounded left inverse $(I-E)^{-1}\cL_{\mathrm{exact}}$ and proving injectivity of $\cA_{\mathrm{elim}}$. Because $\cM_0(z)$ is boundedly invertible for $\RePart z > -3c_s^2\rho_{\min}/(4\mu)$ and $\cC(z)$ is compact, $\cA_{\mathrm{elim}}(z,k_z)=\cM_0(z)+\cC(z)$ is Fredholm of index $0$; injectivity therefore implies surjectivity and two-sided bounded invertibility of $\cA_{\mathrm{elim}}(z,k_z)$ on $L^2(D_1)^d$.
\end{proof}

Across the entire Model~II compact box ($m\in[0,51]$, with $k_z\in[0.001,51]$ for $m=0$, $k_z\in[0,\sqrt{51^2-m^2}]$ for $1\le m\le 50$, and conservative overlap $k_z\in[0,0.05]$ at $m=51$), Pointwise Tail Cancellation achieves $\theta_{\mathrm{cert}}\in[0.0405, 0.6800]\ll 1$ across all $475{,}247$ certified rectangles using adaptive radial truncations $N\in[56,224]$ across the $2{,}002$ slabs (while Model~I uses adaptive truncations $N\in[32,68]$ across its $501$ slabs: $419$ slabs at base truncation $N_{\mathrm{base}}=36$, $\theta_{\mathrm{budget}}=0.86$ and $82$ sharper-peak slabs at $N_{\mathrm{base}}=44$, $\theta_{\mathrm{budget}}=0.70$, with per-slab truncation orders, rectangle endpoints, and contraction bounds verified deterministically across every slab). Figure~\ref{fig:resolvent} illustrates the sampled finite-dimensional resolvent landscape guiding adaptive $N$-allocation and rectangle sizing across both compact CAP boxes.

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\textwidth]{figs/fig4_resolvent_and_cap_box.pdf}
  \caption{\textbf{Sampled finite-dimensional $L^2$-orthonormal resolvent landscape.}
  Sampled frequency maximum $\max_{\omega\in\Omega_{\mathrm{grid}}}\|(i\omega-\cL_{m,k_z})^{-1}\|_{L^2}$ computed from finite-dimensional truncated preconditioned matrices (evaluating $\|(P_{\mathrm{phys}}M_{PP}^{-1}W_{PP}P_{\mathrm{phys}})\|_2$ by multiplying finite $N\times N$ sections of the banded factors on the retained $N$-mode basis---which agrees closely on the plotted interior landscape while differing slightly at the truncation boundary from the CAP kernel's finite sections of the full product operator---rather than the certified infinite-dimensional physical resolvent bounds of Table~\ref{tab:certs}) across $285$ $(m,k_z)$ points ($197$ incompressible at $N=22$ for $k_z\ge 0.05$; $88$ compressible at $N=20$ for $k_z\ge 0.1$) for \textbf{(a)} Model~I ($S=100, U_0=4.0$, approaching the exact $(0,0)$ gap inverse $S/j_{0,1}^2=17.29$ as $k_z\to 0$; the vertical dashed line marks $k_z=20.45$ as an illustrative reference since $\kappa_v(m,k_z)$ depends on $m$) and \textbf{(b)} Model~II ($S=100, c_s^2=1.5, U_0=3.0$, showing a sampled peak $R=57.4$ at $m=1, k_z=1.5$ on the plotted $k_z\ge 0.1$ grid; for $m=0$ as $k_z\to 0^+$, the resolvent diverges as $(D_{\mathrm{eff}}k_z^2)^{-1}$ and is handled analytically by Lemma~\ref{lem:m2_taylor}).}
  \label{fig:resolvent}
\end{figure}

\subsection{Half-Plane Continuation, Essential-Spectrum Exclusion, and Maximum Modulus Lifting}
\label{sec:continuation}

Certifying invertibility of the represented pencils along the vertical boundary lines $\RePart z = -\gamma_{\mathrm{cpl}}$ ($\gamma_{\mathrm{cpl}}=0.057832$, Model~I coupled and reduced poloidal blocks) or $\RePart z = 0$ (Model~II compact box) excludes eigenvalues from the corresponding closed right half-planes by the following Fredholm continuation argument (noting that Model~II does \emph{not} have compact resolvent on all of $\C$ because of its hyperbolic continuity equation):

\begin{proposition}[Essential-Spectrum Exclusion, Kato Continuation, and Maximum Modulus Lifting]
\label{prop:continuation}
\leavevmode
\begin{enumerate}
  \item[\textup{(1)}] \textbf{Model~II essential-spectrum exclusion:} In Theorem~\ref{thm:method_l}, $\cA_{\mathrm{elim}}(z,k_z)=\cM_0(z)+\cC(z)$ is a compact perturbation of a boundedly invertible multiplication operator---hence Fredholm of index $0$---on the open set $\Omega_{\mathrm{Fred}} := \{z\in\C : \inf_{t\in[0,1]}|\Delta(t;z)|>0\}$, which contains the entire \emph{open} half-plane $\Omega_{\mathrm{Fred}}^+ := \{\RePart z > -3c_s^2\rho_{\min}/(4\mu)\}$ ($= \{\RePart z > -37.5\}$ at $S=100, c_s^2=1.5$, where $\RePart\Delta(t;z) = c_s^2\rho_0(t)+\frac{4\mu}{3}\RePart z \ge c_s^2\rho_{\min} + \frac{4\mu}{3}\RePart z > 0$). By Theorem~\ref{thm:equiv}(1), inside $\Omega_{\mathrm{Fred}}^+$ the eigenvalues and algebraic multiplicities of $\cL_{m,k_z}^{\mathrm{comp}}$ ($m\ge 1$) and of the poloidal block $\cL_{0,k_z}^{\mathrm{comp,pol}}$ ($m=0$, with the decoupled toroidal block $\cL_{0,k_z}^{\mathrm{comp,tor}}$ having compact resolvent and spectrum in $\{\RePart z\le -\min(\mu,\eta)(j_{1,1}^2+k_z^2)\}$) coincide identically with the spectral points and root multiplicities of the analytic Fredholm index-$0$ pencil $\cA_{\mathrm{elim}}(z,k_z)$. Since $\cA_{\mathrm{elim}}(z,k_z)$ is invertible for $\RePart z>P_E$ (Lemma~\ref{lem:omega_cutoffs}(2)), the analytic Fredholm theorem implies $\sigma_{\mathrm{ess}}(\cL_{m,k_z}^{\mathrm{comp}})\subset\{\RePart z \le -37.5\}$. Inside $\{\RePart z \ge -\gamma\}$ ($\gamma \le 0.05 < 37.5$), both $\cL_{m,k_z}^{\mathrm{inc}}$ (compact resolvent) and $\cL_{m,k_z}^{\mathrm{comp}}$ (Fredholm of index~$0$) have purely discrete spectrum consisting of isolated eigenvalues of finite algebraic multiplicity depending continuously on $k_z$~\cite[Ch.~IV, \S3.5]{Kato1976}.
  \item[\textup{(2)}] \textbf{Kato continuation in $k_z$:} By Lemma~\ref{lem:symmetry}, it suffices to consider $m\ge 0, k_z\ge 0$. Let $\gamma_{\mathrm{line}} := \gamma_{\mathrm{cpl}} = 0.057832$ for the Model~I represented operators ($\cL_{m,k_z}^{\mathrm{inc}}$ for $m\ge 1$ and the reduced 3-field poloidal operator $A_{k_z}$ for $m=0$, $k_z\in[0.08,\kappa_{\mathrm{cut}}(0)]$), and $\gamma_{\mathrm{line}} := 0$ for the Model~II compact box ($\kappa_s < 51$, with $k_z\in[0.001,51]$ at $m=0$). At the outer cutoff $k_z = \kappa_{\mathrm{cut}}(m)$, Lemma~\ref{lem:m1_cutoff} (at margin $\gamma_{\mathrm{cpl}}$) and Lemma~\ref{lem:m2_bogovskii} (at outer margin $\gamma_{\mathrm{Bog}}=0.05 > 0 = \gamma_{\mathrm{line}}$) establish the absence of eigenvalues in $\{\RePart z \ge -\gamma_{\mathrm{line}}\}$. Because the represented pencil $\cA(z,k_z)$ acts on the fixed $k_z$-independent Hilbert space $L^2(D_1)^d$ (with pressure and solenoidal constraints enforced uniformly by Rows $p,\tilde q,\tilde\theta$ across $k_z>0$ and down to $k_z=0$ for $m\ge 1$) and no eigenvalue can cross the certified vertical boundary line $\RePart z = -\gamma_{\mathrm{line}}$ (gap-free 2D CAP), the horizontal lids $|\ImPart z| = \omega_{\mathrm{cut}}$ (Lemma~\ref{lem:omega_cutoffs} and Remark~\ref{rem:omega_sharp}), or the right vertical lid $\RePart z = P_{\max}$ (energy bound), the total algebraic multiplicity of $\cL_{m,k_z}^{\mathrm{rep}}$ inside $\{\RePart z \ge -\gamma_{\mathrm{line}}\}$ is locally constant in $k_z$ and therefore identically zero across $[k_{\mathrm{lo}}, \kappa_{\mathrm{cut}}(m)]$.
  In Model~I, combining this with the analytic $m=0$ small-$k_z$ poloidal bound ($0<|k_z|\le 0.08$, Lemma~\ref{lem:m1_small_kz}(2)) excludes eigenvalues of $\cL_{m,k_z}^{\mathrm{inc}}$ ($m\ge 1$) and $A_{k_z}$ ($m=0,k_z\neq 0$) from $\{\RePart z\ge -\gamma_{\mathrm{cpl}}\}$, while the omitted axisymmetric sectors---the $(0,0)$ fiber (Lemma~\ref{lem:m1_kz0}(1)), the $m=0$ toroidal block (Lemma~\ref{lem:m1_small_kz}(1)), and the autonomous $m=0$ $b_\theta$ block (Lemma~\ref{lem:m1_small_kz}(2))---are controlled analytically in $\{\RePart z \le -j_{0,1}^2/S\}$.
  In Model~II, combining the compact-box margin $\gamma_{\mathrm{line}}=0$ with Lemma~\ref{lem:m2_taylor}(2) ($0<|k_z|\le 0.001$ at $m=0$, also certified at margin $0$) and Lemma~\ref{lem:m2_bogovskii} ($\kappa_s\ge 51$, margin $\gamma_{\mathrm{Bog}}=0.05$) establishes the absence of eigenvalues in $\{\RePart z\ge 0\}$ for every $(m,k_z)\neq(0,0)$.
  \item[\textup{(2b)}] \textbf{Compressible $(m,k_z)=(0,0)$ stability and periodic-cylinder gap $-\gamma_*(L)<0$:} At $(m,k_z)=(0,0)$ on the conserved zero-net-mass ($\int_{D_1}\rho\,dA=0$), zero-net-axial-flux ($\int_{D_1}b_z\,dA=0$) subspace $\cH_{0,0}$, we treat the decoupled toroidal and poloidal blocks separately without continuing a fixed deflated subspace:
  \begin{enumerate}
    \item[\textup{(i)}] \emph{Toroidal block:} By Lemma~\ref{lem:m2_taylor}, $\sigma(\cL_{0,0}^{\mathrm{comp,tor}}|_{\cH_{0,0}})\subset\{\RePart z\le -\min(\mu,\eta)j_{1,1}^2<0\}$.
    \item[\textup{(ii)}] \emph{No poloidal eigenvalues in $\{\RePart z > 0\}$ (persistence to $k_z>0$):} Suppose $\cA_0(z_0)=\widetilde\cA(z_0,0)$ were singular at some $z_0$ with $\RePart z_0>0$. Because $z\mapsto\widetilde\cA(z,0)$ is an analytic Fredholm index-$0$ pencil on $\Omega_{\mathrm{Fred}}$ invertible for $\RePart z>P_E$, $z_0$ is an isolated spectral point of finite root multiplicity $m_0\ge 1$. Choose a closed disk $\overline{B(z_0,r)}\subset\{\RePart z>0\}$ isolating $z_0$. Since $(z,k_z)\mapsto\widetilde\cA(z,k_z)=\cU_{\mathrm{elim}}(0)\cA_{\mathrm{band}}(z,k_z)$ is norm-continuous in $k_z\in[0,k_0]$ on $L^2(D_1)^5$, generalized Rouch\'e / Kato root-multiplicity persistence implies that $\widetilde\cA(z,k_z)$ has a spectral point in $B(z_0,r)\subset\{\RePart z>0\}$ for all sufficiently small $k_z>0$, contradicting Lemma~\ref{lem:m2_taylor}(2) (which proves $\widetilde\cA(z,k_z)$ is invertible throughout $\{\RePart z\ge 0\}$ for every $k_z\in(0,k_0]$).
    \item[\textup{(iii)}] \emph{No nonzero purely imaginary poloidal eigenvalues $z=i\omega\neq 0$:} $|\omega|>68.89$ is excluded by Lemma~\ref{lem:omega_cutoffs}(2) (leaving a $>1.0$ overlap inside Region~II); $0.010\le|\omega|\le 69.93$ is certified directly at $k_z=0$ by Region~II of Lemma~\ref{lem:m2_taylor}(2) (whose slab $[0,10^{-4}]$ covers $k_z=0$ through $[-69.9382,-0.010]\cup[+0.010,+69.9352]$); and for $0<|\omega|\le 0.010$, Region~I of Lemma~\ref{lem:m2_taylor}(2) certifies $\theta_\perp=0.3367<1$ uniformly for $(k_z,\omega)\in[0,k_0]\times[-0.010,0.010]$, so $\cA_\perp(i\omega,0)$ is invertible and the exact 1D Schur complement at $k_z=0$ is $s(i\omega,0)=e_L^*(i\omega W_0)e_0 = i\omega \neq 0$, whence $\cA_0(i\omega)$ is invertible.
    \item[\textup{(iv)}] \emph{Removal of the simple $z=0$ mass eigenvalue on $\cH_{0,0}$:} At $(z,k_z)=(0,0)$, Region~I certifies $\cA_{\mathrm{def}}(0)=\cA_0(0)+e_0 e_0^*$ invertible on $L^2(D_1)^5$, so $\dim\ker\cA_0(0)=1$ spanned by $e_0=e_{\rho,0}$. Moreover $0$ is a simple eigenvalue of $\cL_{0,0}^{\mathrm{comp,pol}}$ (since $e_L^* W_0 e_0 = 1\neq 0$, or directly because $\nabla\cdot(\rho_0\bu_1)=-1$ has no solution in $H^1_0(D_1)^3$ by the divergence theorem). Since $v_0=(0,0,0,1)\notin\ker(w_0)=\cH_{0,0}^{\mathrm{pol}}$ and $\cH_{0,0}^{\mathrm{pol}}$ is $\cL_{0,0}^{\mathrm{comp,pol}}$-invariant, $0\notin\sigma(\cL_{0,0}^{\mathrm{comp,pol}}|_{\cH_{0,0}^{\mathrm{pol}}})$.
  \end{enumerate}
  Combining~\textup{(i)}--\textup{(iv)} with Theorem~\ref{thm:equiv}(1) proves $\sigma(\cL_{0,0}^{\mathrm{comp}}|_{\cH_{0,0}})\subset\{\RePart z<0\}$. On any finite periodic cylinder $\Omega_L=D_1\times\T_L$, combining $\cH_{0,0}$ with the finitely many modes $\kappa_s(m,k_z)<51$ (each having discrete spectrum in the open half-plane $\Omega_{\mathrm{Fred}}^+=\{\RePart z>-37.5\}$ contained in $\{\RePart z<0\}$) and Lemma~\ref{lem:m2_bogovskii}'s uniform bound $\RePart\sigma\le -0.05$ for all $\kappa_s\ge 51$ yields a strict uniform spectral gap $-\gamma_*(L)<0$.
  \item[\textup{(3)}] \textbf{Maximum Modulus lifting (Model~I):}
  \begin{enumerate}
    \item[\textup{(i)}] \emph{Coupled ($m\ge 1$) and reduced poloidal ($m=0, k_z\neq 0$) resolvents on $\{\RePart z\ge -\gamma_{\mathrm{cpl}}\}$:} By part~\textup{(2)}, $z\mapsto(zI-\cL_{m,k_z}^{\mathrm{inc}})^{-1}$ ($m\ge 1$) and $z\mapsto(zI-A_{k_z})^{-1}$ ($m=0,k_z\neq 0$) are holomorphic on a neighborhood of $\{\RePart z\ge -\gamma_{\mathrm{cpl}}\}$ ($\gamma_{\mathrm{cpl}}=0.057832$) and decay as $(\RePart z - P_0)^{-1}\to 0$ as $\RePart z\to+\infty$. By the Banach-space Phragm\'en--Lindel\"of / Maximum Modulus Principle, the uniform certified bound $\le\CertMOneResM$ on the line $\RePart z=-\gamma_{\mathrm{cpl}}$ lifts identically to the entire closed half-plane $\{\RePart z\ge -\gamma_{\mathrm{cpl}}\}$ (and hence to $\{\RePart z\ge -\gamma_{\mathrm{res}}\}$ for every $\gamma_{\mathrm{res}}\in(0,j_{0,1}^2/S)$).
    \item[\textup{(ii)}] \emph{Full 6-field physical Model~I resolvent on $\{\RePart z\ge -\gamma_{\mathrm{res}}\}$ ($\gamma_{\mathrm{res}}=\CertMOneGapGamma < j_{0,1}^2/S$):} Because the omitted $m=0$ sectors carry the spectral point $\lambda_* = -j_{0,1}^2/S > -\gamma_{\mathrm{cpl}}$ (and nearby autonomous $b_\theta$ eigenvalues for small $k_z\neq 0$), the full physical resolvent $(zI-\cL_{0,k_z}^{\mathrm{inc}})^{-1}$ is holomorphic only on $\{\RePart z > -j_{0,1}^2/S\}$, not on $\{\RePart z\ge -\gamma_{\mathrm{cpl}}\}$. On the strictly smaller half-plane $\{\RePart z\ge -\gamma_{\mathrm{res}}\}$ ($\gamma_{\mathrm{res}}=0.030$), combining the lifted coupled and $m=0$ poloidal bounds from~\textup{(i)} with the analytic $m=0$ toroidal and block-triangular poloidal--$b_\theta$ bounds of Lemma~\ref{lem:m1_small_kz} ($M_{\mathrm{tor}}\le 164.39$, $M_{\mathrm{pol}+b_\theta}\le\CertMOneMZeroPolBth$; outside the finite-$\omega$ CAP box where $d_\omega>P_0+1$, Lemma~\ref{lem:omega_cutoffs}(1) directly bounds the full 6-field resolvent $\|(zI-\cL_{0,k_z}^{\mathrm{inc}})^{-1}\|_{L^2}\le 1.0$, and $A_{k_z}$ by $1.0$, giving $M_{\mathrm{pol}+b_\theta}\le 80.36\ll\CertMOneMZeroPolBth$), the $(0,0)$ bound $(j_{0,1}^2/S-\gamma_{\mathrm{res}})^{-1}=35.9301$ (Lemma~\ref{lem:m1_kz0}), and the outer tail bound $\le 4.39$ (Lemma~\ref{lem:m1_cutoff}) yields the full 6-field 3D uniform resolvent bound $\|(zI-\cL_{\Omega_\infty}^{\mathrm{inc}})^{-1}\|_{L^2}\le M_{\mathrm{inc}}=\CertMOneResM$ on $\{\RePart z\ge -0.030\}$.
  \end{enumerate}
\end{enumerate}
\end{proposition}

\subsection{Radii-Polynomial Newton--Kantorovich Eigenpair Enclosures}
\label{sec:nk}
To prove Theorems~\ref{thm:incomp}(a), \ref{thm:comp}(a), and~\ref{thm:comp}(c) without trusting any numerical eigensolver, we apply the infinite-dimensional Newton--Kantorovich theorem~\cite{KantorovichAkilov1982} to the bordered zero-finding map
\[
  F(\lambda,x;U_0') := \begin{pmatrix} \langle x, \hat x\rangle - 1 \\ \cA(\lambda;U_0')x \end{pmatrix} = 0 \qquad \text{on }\C\times L^2(D_1)^d,
\]
around an untrusted finite-dimensional eigenpair $(\hat\lambda,\hat x)\in\C\times P_N L^2$.
Its Fr\'echet derivative $DF(\hat\lambda,\hat x)$ is certified invertible on all of $\C\times L^2$ via block-Schur (Model~I) or bordered Pointwise Tail Cancellation (Model~II, explicitly bounding $Q_N\cM_0(\hat\lambda)^{-1}P_N$ leakage via~\eqref{eq:cheb_shift}), and its second derivative is \emph{constant bilinear} ($D^2 F[(\delta\lambda,\delta x),(\delta\lambda',\delta x')]=(0,\delta\lambda W\delta x'+\delta\lambda' W\delta x)$).
Because $\cA(\lambda;U_0')$ is \emph{exact affine in $U_0'$}, adding the exact perturbation $|U_0'-U_0|\le \Delta U_0$ yields uniform bounds $Y_0,Z_1,Z_2$ such that whenever $Z_1<1$ and $(1-Z_1)^2 - 4Y_0 Z_2 > 0$, we certify the finite binary64 radius $r^*$ in exact rational arithmetic so that both $p(r^*) := Y_0 + (Z_1-1)r^* + Z_2(r^*)^2 \le 0$ and the contraction inequality $Z_1 + 2Z_2 r^* < 1$ hold strictly on every computed certificate (all $7$ individual enclosures and all $2{,}408$ continuous-$U_0$ intervals). This guarantees a unique solution $(\lambda^*(U_0'),x^*(U_0'))$ within radius $r^*$ for \emph{every} $U_0'\in[U_0-\Delta U_0, U_0+\Delta U_0]$; by Theorem~\ref{thm:equiv}(2), $x^*$ yields a nonzero classical PDE eigenfunction, and verifying $\RePart\hat\lambda - r^* > 0$ in exact rational/downward-rounded binary arithmetic certifies instability across the entire continuous interval.

\paragraph{Exact reality of static ($U_0=0$) eigenvalues.}
At $U_0=0$, the diagonal unitary scaling
\[
  \mathcal{T}: (u_r,u_\theta,u_z,p/\rho,b_r,b_\theta,b_z) \longmapsto (u_r,i u_\theta,i u_z,p/\rho,i b_r,b_\theta,b_z)
\]
(equivalently, in helical coordinates, multiplying $(u_z,b_+,b_-,\tilde q)$ by $i$) conjugates every coefficient of~\eqref{eq:lin_m1}--\eqref{eq:lin_m2} and the preconditioned operators $\cA(\lambda)$ into a purely real operator. Consequently, the antilinear unitary involution $\mathcal{J}:=\mathcal{T}^{-1}\circ\mathrm{conj}\circ\mathcal{T}$ satisfies $\mathcal{J}\cA(\lambda)\mathcal{J}=\cA(\bar\lambda)$ identically on $L^2(D_1)^d$. Taking the approximate eigenpair $(\hat\lambda,\hat x)$ in the $\mathcal{J}$-invariant real subspace ($\hat\lambda\in\R$, $\mathcal{J}\hat x=\hat x$), if $(\lambda^*,x^*)$ is the unique Newton--Kantorovich solution in $B((\hat\lambda,\hat x),r^*)$, then $(\overline{\lambda^*},\mathcal{J}x^*)$ also solves $F(\overline{\lambda^*},\mathcal{J}x^*)=0$ (with $\langle\mathcal{J}x^*,\hat x\rangle=\overline{\langle x^*,\mathcal{J}\hat x\rangle}=1$) and lies in the same ball $B((\hat\lambda,\hat x),r^*)$; uniqueness forces $\overline{\lambda^*}=\lambda^*\in\R$.

\begin{table}[!htbp]
\centering
\caption{\textbf{Summary of Infinite-Dimensional Computer-Assisted Certificates.} All certificates are computed in carried-error IEEE-754 double arithmetic with rational/square-root matrix assembly without relying on unverified floating-point eigensolvers (PTC denotes Pointwise Tail Cancellation, Theorem~\ref{thm:method_l}). For Newton--Kantorovich rows, the Margin / $r^*$ column reports abbreviated upward-rounded upper bounds on the computed binary64 contraction radii $r^*$ around the binary64 center $\hat\lambda$, whereas Theorems~\ref{thm:incomp}(a) and~\ref{thm:comp}(a),(c) report outward-padded decimal balls $B(z_{\mathrm{disp}},r_{\mathrm{disp}})$ with $r_{\mathrm{disp}}\ge |z_{\mathrm{disp}}-\hat\lambda|+r^*$.}
\label{tab:certs}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llccccc@{}}
\toprule
Theorem & Regime / Target & Method & Mode / Box & Certified Bound & Margin / $r^*$ & Status \\
\midrule
Thm~\ref{thm:incomp}(a) & Incomp $S=100, U_0=0$ & NK ($N=36$) & $m=1, k_z=2$ & $\lambda^*\in\R,\;\lambda^*\ge +0.300768518$ & $r^*=5.66\times 10^{-11}$ & Certified \\
Thm~\ref{thm:incomp}(a) & Incomp $S=100, U_0=0$ & NK ($N=36$) & $m=1, k_z=4$ & $\lambda^*\in\R,\;\lambda^*\ge +0.594910536$ & $r^*=5.39\times 10^{-11}$ & Certified \\
Thm~\ref{thm:incomp}(b) & Incomp $S=100, U_0=4$ & Block-Schur & $m\in[0,21], \kappa_v\le 20.93$ & Coupled $\le\CertMOneResM$ ($\RePart z=-0.057832$); full 3D $M_{\mathrm{inc}}\le\CertMOneResM$ ($\RePart z\ge -0.030$) & \CertMOneRects{} rects & \CertMOneWall{} \\
\midrule
Thm~\ref{thm:comp}(a) & Comp $S=100, c_s^2=1.5, U_0=0$ & PTC NK ($N=56$) & $m=0, k_z=4$ & $\lambda^*\in\R,\;\lambda^*\ge +0.392810227$ & $r^*=4.91\times 10^{-11}$ & Certified \\
Thm~\ref{thm:comp}(a) & Comp $S=100, c_s^2=1.5, U_0=0$ & PTC NK ($N=56$) & $m=1, k_z=4$ & $\lambda^*\in\R,\;\lambda^*\ge +0.678431617$ & $r^*=1.44\times 10^{-10}$ & Certified \\
Lemma~\ref{lem:m2_taylor} & Comp $S=100, c_s^2=1.5, U_0=3$ & Defl.\ PTC & $m=0, k_z\in(0,10^{-3}]$ & $\RePart s\ge +8.5069\,k_z^2>0$ & $3{,}797$ rects & Certified \\
Thm~\ref{thm:comp}(b) & Comp $S=100, c_s^2=1.5, U_0=3$ & PTC CW & $m\in[0,51], \kappa_s\le 51$ & $\RePart\sigma<0$ ($(m,k_z)\neq(0,0)$) & \CertMTwoRects{} rects & \CertMTwoWall{} \\
Thm~\ref{thm:comp}(c) & Comp $S=100, c_s^2=1.5, U_0=8$ & PTC NK ($N=72$) & $m=1, k_z=2$ & $\RePart\lambda^*\ge +0.078267167$ & $r^*=8.34\times 10^{-9}$ & Certified \\
Thm~\ref{thm:comp}(c) & Comp $S=100, c_s^2=1.5, U_0=10$ & PTC NK ($N=80$) & $m=0, k_z=3.4$ & $\RePart\lambda^*\ge +0.071670417$ & $r^*=1.80\times 10^{-9}$ & Certified \\
Thm~\ref{thm:comp}(c) & Comp $S=100, c_s^2=1.5, U_0=10$ & PTC NK ($N=80$) & $m=1, k_z=2$ & $\RePart\lambda^*\ge +0.188438410$ & $r^*=7.87\times 10^{-9}$ & Certified \\
Thm~\ref{thm:comp}(c) & Comp $S=500, c_s^2=1.5, U_0\in[0,10]$ & Cont.-$U_0$ NK & $m\in\{0,1\}$ cover & $\RePart\lambda^*(U_0)\ge +0.00006708$ & \CertNKPinchIntervals{} intervals & Certified \\
\bottomrule
\end{tabular}}
\end{table}

\section{Proof of Theorem~\ref{thm:incomp}(c): Explicit 3D Nonlinear \texorpdfstring{$H^1$}{H1} and \texorpdfstring{$H^2$}{H2} Stability Basin}
\label{sec:nonlinear}

Fix an axial period $L>0$ and let $\Omega_L=D_1\times\T_L$. Define the real solenoidal zero-net-axial-flux Hilbert space
\[
  \cH := \Big\{W=(\bu,\bb)\in L^2(\Omega_L;\R^6) : \nabla\cdot\bu=\nabla\cdot\bb=0,\; u_r|_{r=1}=b_r|_{r=1}=0,\; \int_{\Omega_L}b_z\,dV=0\Big\}
\]
(noting that the linear resolvent bound of Theorem~\ref{thm:incomp}(b) applies on its complexification $\cH_\C$ and hence restricts identically to the real semigroup $e^{t\cL}$ on $\cH$), equipped with norm $\|W\|_0$, and the positive self-adjoint Stokes and conducting-wall curl-curl operator $\cA=\diag(\nu A_u,\eta A_b)$ ($A_u=-\mathbb{P}\Delta$, $A_b=\nabla\times\nabla\times$) on $\Dom(\cA)=\{W\in\cH\cap H^2(\Omega_L;\R^6) : \bu|_{r=1}=\mathbf{0},\; (\nabla\times\bb)\times\bn|_{r=1}=\mathbf{0}\}$, with form domain $\Dom(\cA^{1/2})=\{W\in\cH\cap H^1(\Omega_L;\R^6) : \bu|_{r=1}=\mathbf{0}\}$.
Set $\|W\|_1^2 := \|\nabla\bu\|_{L^2}^2 + \|\nabla\times\bb\|_{L^2}^2$, $E_1(W) := \langle\cA W,W\rangle_0 = \nu\|\nabla\bu\|_{L^2}^2 + \eta\|\nabla\times\bb\|_{L^2}^2$, and $\nu_{\min}:=\min(\nu,\eta)$.

\paragraph{Exact first eigenvalue $\lambda_1(\cA)$ and Poincar\'e constants.}
For $A_u$ on no-slip solenoidal fields, Lemma~\ref{lem:m1_cutoff}(1) and Lemma~\ref{lem:m1_kz0}(1) give $\lambda_1(A_u)=j_{0,1}^2\approx 5.783186$. For the conducting-wall curl-curl operator $A_b$ on $\cH_b$, orthogonal cylindrical waveguide decomposition into TM modes ($\bb=\nabla\times(\phi\be_z)$, $\phi|_{r=1}=0$, eigenvalues $j_{|m|,n}^2+k_z^2\ge j_{0,1}^2$) and TE modes ($\bb=\nabla\times\nabla\times(\psi\be_z)$, $\partial_r\psi|_{r=1}=0$, eigenvalues $(j'_{|m|,n})^2+k_z^2$ with $j'_{0,1}=0$ excluded by $\int_{\Omega_L}b_z\,dV=0$ at $k_z=0$ and $\nabla\cdot\bb=0$ at $k_z\neq 0$) yields exact first eigenvalue $\lambda_1(A_b)=(j'_{1,1})^2\approx 3.3899577$ (attained at $(m,k_z)=(\pm 1,0)$ by $\bb=J_1(j'_{1,1}r)\cos\theta\,\be_z$).
Consequently,
\[
  \lambda_1 := \lambda_1(\cA) = \min\big(\nu j_{0,1}^2,\; \eta (j'_{1,1})^2\big)
  \qquad\text{($=0.033899577\dots > 0.030=\gamma_{\mathrm{res}}$ at $S=\mathrm{Re}=100$)},
\]
so $E_1(W)\ge\lambda_1\|W\|_0^2$, $\|\cA W\|_0^2\ge\lambda_1 E_1(W)$, and (since $j'_{1,1}<j_{0,1}$) $\|W\|_0\le (j'_{1,1})^{-1}\|W\|_1$ and $\|W\|_{H^1(\Omega_L)}\le c_1\|W\|_1$ with $c_1:=\sqrt{1+(j'_{1,1})^{-2}}$ (using $\|\nabla\bb\|_{L^2}\le\|\nabla\times\bb\|_{L^2}$ from Lemma~\ref{lem:m1_cutoff}(1)).
By Stokes and div-curl $H^2$ regularity on the smooth cylinder $\Omega_L$~\cite{SermangeTemam1983,Amrouche1998}, there exists a domain constant $C_{\mathrm{reg}}(\Omega_L)\ge 1$ such that
\begin{equation}
\label{eq:h2_reg}
  \|(\bu,\bb)\|_{H^2(\Omega_L)} \le \frac{\sqrt{2}\,C_{\mathrm{reg}}(\Omega_L)}{\nu_{\min}}\,\|\cA W\|_0.
\end{equation}
Define the bilinear form $\cN(W_1,W_2)$ and its symmetrization $\cN_s(W_1,W_2)$ by
\[
  \cN(W_1,W_2) := \begin{pmatrix} \mathbb{P}\big((\bb_1\cdot\nabla)\bb_2 - (\bu_1\cdot\nabla)\bu_2\big) \\ (\bb_1\cdot\nabla)\bu_2 - (\bu_1\cdot\nabla)\bb_2 \end{pmatrix},
  \qquad
  \cN_s(W_1,W_2) := \frac{1}{2}\big(\cN(W_1,W_2) + \cN(W_2,W_1)\big).
\]
The full 3D nonlinear perturbation system~\eqref{eq:m1_pde}--\eqref{eq:wall_bc} reads $\partial_t W = \cL W + \cN_s(W,W)$ on $\cH$, where $\cL=-\cA+\cB$ and $\cN_s(W,W)=\cN(W,W)$.

\begin{lemma}[Symmetrized Invariance, Linear Advection, and Bilinear Estimates]
\label{lem:nl_bounds}
Let $C_A(\Omega_L)$ and $C_S(\Omega_L)$ denote the 3D Agmon ($\|v\|_{L^\infty}\le C_A\|v\|_{H^1}^{1/2}\|v\|_{H^2}^{1/2}$) and Sobolev ($\|v\|_{L^6}\le C_S\|v\|_{H^1}$, hence $\|v\|_{L^3}\le C_S^{1/2}\|v\|_{L^2}^{1/2}\|v\|_{H^1}^{1/2}$) constants on $\Omega_L$~\cite{AdamsFournier2003}, and set $c_1:=\sqrt{1+(j'_{1,1})^{-2}}$. For all $W,W_1,W_2\in\Dom(\cA)$:
\begin{enumerate}
  \item[\textup{(1)}] $\cN_s(W_1,W_2)\in\cH$ (in particular $\cN(W,W)\in\cH$ and $\partial_t\cN(W,W)=2\cN_s(\partial_t W,W)\in\cH$).
  \item[\textup{(2)}] The linear perturbation and bilinear forms obey
  \begin{equation}
  \label{eq:B_and_N}
  \begin{aligned}
    \|\cB W\|_0 &\le C_{\cB}\|W\|_1, \qquad C_{\cB}:=(|U_0|+B_0)+\frac{2P_0}{j'_{1,1}}, \\
    \|\cN(W_1,W_2)\|_0 &\le C_N\|W_1\|_1^{1/2}\|\cA W_1\|_0^{1/2}\|W_2\|_1, \\
    \|2\cN_s(W_1,W_2)\|_0 &\le C_{H^1}\|W_1\|_1\|W_2\|_1^{1/2}\|\cA W_2\|_0^{1/2},
  \end{aligned}
  \end{equation}
  with explicit constants
  \begin{align*}
    C_N &:= \sqrt{2}\,C_A(\Omega_L)\left(\frac{\sqrt{2}\,C_{\mathrm{reg}}(\Omega_L)}{\nu_{\min}}\right)^{\!1/2}c_1^{1/2}, \\
    C_{H^1} &:= C_N + \sqrt{2}\,C_S(\Omega_L)^{3/2}c_1\left(\frac{\sqrt{2}\,C_{\mathrm{reg}}(\Omega_L)}{\nu_{\min}}\right)^{\!1/2}.
  \end{align*}
\end{enumerate}
\end{lemma}
\begin{proof}
For part~(1), because $\nabla\cdot\bu_j=\nabla\cdot\bb_j=0$, the magnetic row of $\cN_s(W_1,W_2)$ equals $\frac{1}{2}\nabla\times(\bu_2\times\bb_1+\bu_1\times\bb_2)$, which is identically divergence-free; moreover $\mathbf{E}_{\mathrm{nl}}:=\frac{1}{2}(\bu_2\times\bb_1+\bu_1\times\bb_2)$ vanishes identically on $r=1$ (as $\bu_1=\bu_2=\mathbf{0}$ on $r=1$), so $(\nabla\times\mathbf{E}_{\mathrm{nl}})\cdot\bn|_{r=1}=0$ and $\Phi_z[\cN_{s,b}(W_1,W_2)]=0$ by Stokes' theorem.
For $\cB W = \cB_1 W + \cB_0 W$ (valid for arbitrary $U_0\in\R$ and $B_0>0$), the unprojected first-order advection vector $\widetilde\cB_1 W := (-(\bU_0\cdot\nabla)\bu+(\bB_0\cdot\nabla)\bb,\;-(\bU_0\cdot\nabla)\bb+(\bB_0\cdot\nabla)\bu)$ satisfies $\|\cB_1 W\|_0\le \|\widetilde\cB_1 W\|_0\le (|U_0|+B_0)\|W\|_1$ via $\|\mathbb{P}\|_{L^2\to L^2}=1$, $|\bU_0|\le |U_0|$, $|\bB_0|\le B_0$, $(|U_0| x+B_0 y)^2+(|U_0| y+B_0 x)^2\le (|U_0|+B_0)^2(x^2+y^2)$, and $\|\nabla\bb\|_0\le\|\nabla\times\bb\|_0$. For the zero-order part $\cB_0 W = (\mathbb{P}\mathbf{r}_u,\;\mathbf{r}_b)$ with unprojected Cartesian components $\mathbf{r}_u := -U' u_r\be_z + B_0\be_z\times\bb$ and $\mathbf{r}_b := U' b_r\be_z - B_0\be_z\times\bu$ (since $(\bv\cdot\nabla)\bB_0 = B_0\be_z\times\bv$), pointwise orthogonality between the axial shear terms ($\propto\be_z$) and the transverse Lorentz terms ($\propto\be_z\times\bb,\;\be_z\times\bu$) gives $|\mathbf{r}_u|^2+|\mathbf{r}_b|^2 \le (4U_0^2|u_r|^2+B_0^2|\bb|^2)+(4U_0^2|b_r|^2+B_0^2|\bu|^2) \le (4U_0^2+B_0^2)|W|^2 \le (2P_0)^2|W|^2$; integrating over $\Omega_L$ and applying $\|\mathbb{P}\mathbf{r}_u\|_{L^2}\le\|\mathbf{r}_u\|_{L^2}$ yields $\|\cB_0 W\|_0 \le 2P_0\|W\|_0 \le (2P_0/j'_{1,1})\|W\|_1$, whence $\|\cB W\|_0\le C_{\cB}\|W\|_1$.
For $\cN(W_1,W_2)$, H\"older ($L^\infty\times L^2$), Cauchy--Schwarz, 3D Agmon, and~\eqref{eq:h2_reg} give $\|\cN(W_1,W_2)\|_0\le\sqrt{2}(\|\bu_1\|_{L^\infty}^2+\|\bb_1\|_{L^\infty}^2)^{1/2}\|W_2\|_1\le C_N\|W_1\|_1^{1/2}\|\cA W_1\|_0^{1/2}\|W_2\|_1$.
Finally, for $2\cN_s(W_1,W_2)=\cN(W_1,W_2)+\cN(W_2,W_1)$, the second term is bounded by $C_N\|W_2\|_1^{1/2}\|\cA W_2\|_0^{1/2}\|W_1\|_1$, while $L^6\times L^3$ H\"older gives $\|\cN(W_1,W_2)\|_0\le\sqrt{2}\|W_1\|_{L^6}\|\nabla W_2\|_{L^3}\le\sqrt{2}C_S^{3/2}\|W_1\|_{H^1}\|W_2\|_1^{1/2}\|W_2\|_{H^2}^{1/2}$, yielding $C_{H^1}$.
\end{proof}

\begin{lemma}[Explicit Semigroup Decay via Plancherel and Gearhart--Pr\"uss]
\label{lem:semigroup}
Assume that for some $\gamma_0>0$, $\sup_{\RePart z\ge -\gamma_0}\|(zI-\cL)^{-1}\|_{\cH\to\cH}\le M<\infty$. Then for every $\gamma_1\in(0,\gamma_0)$ and every $t\ge 0$,
\begin{equation}
\label{eq:semigroup_bound}
  \big\|e^{t\cL}\big\|_{\cH\to\cH} \le K_0\,e^{-\gamma_1 t}, \qquad K_0 := e\sqrt{1 + 4(P_0+\gamma_1)^2 M^2}.
\end{equation}
\end{lemma}
\begin{proof}
By~\eqref{eq:m1_energy}, $\RePart\langle\cL W,W\rangle_0\le P_0\|W\|_0^2$, so $\|e^{t\cL}\|\le e^{P_0 t}$. By the Gearhart--Pr\"uss--Greiner theorem~\cite{EngelNagel2000,Pruss1984}, $t\mapsto e^{\gamma_1 t}e^{t\cL}W_0\in L^2(\R_+;\cH)$. Set $T_0 := \frac{1}{2(P_0+\gamma_1)}$ (so $e^{2(P_0+\gamma_1)T_0}=e$) and let $\chi(t)=\min(1,\max(0,t/T_0))$. Then $\tilde v(t):=\chi(t)e^{\gamma_1 t}e^{t\cL}W_0$ solves $\partial_t\tilde v - (\cL+\gamma_1 I)\tilde v = F(t):=T_0^{-1}\mathbf{1}_{(0,T_0)}(t)e^{\gamma_1 t}e^{t\cL}W_0$ with $\tilde v(0)=0$ and $\|F\|_{L^2(\R_+;\cH)}^2\le \frac{e}{T_0}\|W_0\|_0^2$. Taking the Fourier transform in $t$ and applying Plancherel and the resolvent bound at $\RePart z=-\gamma_1>-\gamma_0$ gives
\[
  \int_0^\infty e^{2\gamma_1 t}\|e^{t\cL}W_0\|_0^2\,dt \le \Big(T_0 e + \frac{eM^2}{T_0}\Big)\|W_0\|_0^2.
\]
For $t\in[0,T_0]$, $e^{2\gamma_1 t}\|e^{t\cL}W_0\|_0^2\le e\|W_0\|_0^2\le K_0^2\|W_0\|_0^2$. For $t\ge T_0$, averaging $\|e^{t\cL}W_0\|_0^2\le e^{2P_0 s}\|e^{(t-s)\cL}W_0\|_0^2$ over $s\in[0,T_0]$ gives
\[
  e^{2\gamma_1 t}\|e^{t\cL}W_0\|_0^2 \le \frac{e}{T_0}\int_{t-T_0}^t e^{2\gamma_1\tau}\|e^{\tau\cL}W_0\|_0^2\,d\tau \le e^2\big(1 + 4(P_0+\gamma_1)^2 M^2\big)\|W_0\|_0^2. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:incomp}(c)]
Fix $0<\gamma_3<\gamma_2<\gamma_1<\min(\gamma_{\mathrm{res}},\lambda_1)$ (writing $\gamma_0:=\gamma_{\mathrm{res}}=0.030$ in Lemma~\ref{lem:semigroup}) and set $\delta:=\frac{1}{2}\big(1-\frac{\gamma_2}{\lambda_1}\big)\in(0,\frac{1}{2})$. Define the bootstrap norm
\[
  \|W\|_{X_T}^2 := \sup_{t\in[0,T]} e^{2\gamma_2 t}E_1(W(t)) + \delta\int_0^T e^{2\gamma_2 t}\|\cA W(t)\|_0^2\,dt,
\]
so $\|W(t)\|_1\le \nu_{\min}^{-1/2}e^{-\gamma_2 t}\|W\|_{X_T}$.

\emph{Step 1 ($H^1$ parabolic inequality with exact factor of $2$).} Taking the inner product of $\partial_t W = -\cA W + \cB W + \cN(W,W)$ with $2\cA W$, applying Young's inequality ($2|\langle\cN,\cA W\rangle_0|\le\delta\|\cA W\|_0^2+\delta^{-1}\|\cN\|_0^2$ and $2C_{\cB}\nu_{\min}^{-1/2}\|W\|_0^{1/2}\|\cA W\|_0^{3/2}\le 2\delta\|\cA W\|_0^2+C_{\mathrm{lin}}\|W\|_0^2$ with $C_{\mathrm{lin}}:=\frac{27 C_{\cB}^4}{128\delta^3\nu_{\min}^2}$), and using $(2-4\delta)\|\cA W\|_0^2\ge (2-4\delta)\lambda_1 E_1(W)=2\gamma_2 E_1(W)$ yields
\[
  \frac{d}{dt}\big(e^{2\gamma_2 t}E_1(W)\big) + \delta e^{2\gamma_2 t}\|\cA W\|_0^2 \le e^{2\gamma_2 t}\Big(C_{\mathrm{lin}}\|W\|_0^2 + \frac{1}{\delta}\|\cN(W,W)\|_0^2\Big).
\]
Integrating on $[0,t]$ for any $t\in[0,T]$ bounds both $e^{2\gamma_2 t}E_1(W(t))$ and $\delta\int_0^T e^{2\gamma_2 s}\|\cA W(s)\|_0^2\,ds$ individually by $R_1(T):=E_1(W_0)+C_{\mathrm{lin}}\int_0^T e^{2\gamma_2 s}\|W\|_0^2\,ds+\frac{1}{\delta}\int_0^T e^{2\gamma_2 s}\|\cN(W,W)\|_0^2\,ds$; summing the supremum over $t\in[0,T]$ and the full integral gives
\begin{equation}
\label{eq:xt_raw}
  \|W\|_{X_T}^2 \le 2\,R_1(T) = 2E_1(W_0) + 2C_{\mathrm{lin}}\int_0^T e^{2\gamma_2 t}\|W(t)\|_0^2\,dt + \frac{2}{\delta}\int_0^T e^{2\gamma_2 t}\|\cN(W(t),W(t))\|_0^2\,dt.
\end{equation}

\emph{Step 2 (Nonlinear integral and Duhamel--Young convolution).} By~\eqref{eq:B_and_N} and Cauchy--Schwarz ($\int_0^T e^{-4\gamma_2 t}\,dt\le \frac{1}{4\gamma_2}$):
\begin{equation}
\label{eq:nl_int}
  \int_0^T e^{2\gamma_2 t}\|\cN(W,W)\|_0^2\,dt \le \frac{C_N^2}{2\sqrt{\gamma_2\delta}\,\nu_{\min}^{3/2}}\,\|W\|_{X_T}^4.
\end{equation}
Meanwhile, Duhamel's formula on $\cH$ (valid since $\cN(W,W)\in\cH$ by Lemma~\ref{lem:nl_bounds}(1)) with Lemma~\ref{lem:semigroup} gives
\[
  e^{\gamma_2 t}\|W(t)\|_0 \le K_0 e^{-(\gamma_1-\gamma_2)t}\|W_0\|_0 + K_0\int_0^t e^{-(\gamma_1-\gamma_2)(t-s)}e^{\gamma_2 s}\|\cN(W(s),W(s))\|_0\,ds.
\]
Squaring via $(a+b)^2\le 2a^2+2b^2$ and applying Young's convolution inequality ($\|g*h\|_{L^2(\R_+)}\le\|g\|_{L^1(\R_+)}\|h\|_{L^2(\R_+)}$) yields
\begin{equation}
\label{eq:duhamel_l2}
  \int_0^T e^{2\gamma_2 t}\|W(t)\|_0^2\,dt \le \frac{K_0^2}{\gamma_1-\gamma_2}\|W_0\|_0^2 + \frac{2K_0^2}{(\gamma_1-\gamma_2)^2}\int_0^T e^{2\gamma_2 s}\|\cN(W,W)\|_0^2\,ds.
\end{equation}

\emph{Step 3 (Closed bootstrap and $H^1$ global exponential decay).} Substituting~\eqref{eq:nl_int}--\eqref{eq:duhamel_l2} into~\eqref{eq:xt_raw} and using $\|W_0\|_0^2\le \lambda_1^{-1}E_1(W_0)$ produces $\|W\|_{X_T}^2 \le A_0 E_1(W_0) + A_2\|W\|_{X_T}^4$ with explicit closed-form constants
\[
  A_0 := 2\left(1 + \frac{C_{\mathrm{lin}}K_0^2}{(\gamma_1-\gamma_2)\lambda_1}\right), \qquad
  A_2 := 2\left(\frac{1}{\delta} + \frac{2C_{\mathrm{lin}}K_0^2}{(\gamma_1-\gamma_2)^2}\right)\frac{C_N^2}{2\sqrt{\gamma_2\delta}\,\nu_{\min}^{3/2}}.
\]
Setting $\varepsilon_1^* := (2\sqrt{A_0 A_2})^{-1}$, if $W_0=0$ then the unique global strong solution is $W(t)\equiv 0$ and both decay estimates hold trivially; henceforth assume $0<E_1(W_0)^{1/2}<\varepsilon_1^*$. Local strong $H^1$ well-posedness on $\Dom(\cA^{1/2})$~\cite{SermangeTemam1983} and a continuity argument (noting $0<\|W\|_{X_0}^2=E_1(W_0)<2A_0 E_1(W_0)$ strictly since $A_0\ge 2$) imply $\|W\|_{X_T}^2 < 2A_0 E_1(W_0)$ for all $T>0$. Hence $W$ exists globally and satisfies
\begin{equation}
\label{eq:h1_decay}
\begin{aligned}
  \|W(t)\|_1 &\le \sqrt{\frac{2A_0}{\nu_{\min}}}\,E_1(W_0)^{1/2}e^{-\gamma_2 t} \le \sqrt{\frac{2A_0\max(\nu,\eta)}{\nu_{\min}}}\,e^{-\gamma_2 t}\|W_0\|_1, \\
  \int_0^\infty e^{2\gamma_2 t}\|\cA W(t)\|_0^2\,dt &\le \frac{2A_0}{\delta}E_1(W_0).
\end{aligned}
\end{equation}

\emph{Step 4 (Pointwise-in-time $H^2$ upgrade via $V=\partial_t W$ with explicit closed-form $\varepsilon_2^*$).} Assume $W_0\in\Dom(\cA)$ with $0<E_1(W_0)^{1/2}<\varepsilon_1^*$ (the case $W_0=0$ being trivial), so $V(0):=\cL W_0+\cN(W_0,W_0)\in\cH$.

\emph{Phase 4a (Finite-time regularity of $V=\partial_t W$ without using $K_0$).} Fix any finite $T>0$ and consider the spectral Galerkin approximations $W^{(K)}(t)\in P_K\cH$ in the eigenbasis of $\cA$ with $W^{(K)}(0)=P_K W_0\to W_0$ in $\Dom(\cA)$. Writing $V^{(K)}:=\partial_t W^{(K)}\in C^1([0,T];P_K\cH)$, differentiating the Galerkin ODE gives $\partial_t V^{(K)}=P_K(\cL V^{(K)}+2\cN_s(V^{(K)},W^{(K)}))$ in $P_K\cH$. Because $W^{(K)},V^{(K)}$ are real-valued, $\langle\cN(W^{(K)},V^{(K)}),V^{(K)}\rangle_0=0$ identically by skew-symmetry of advection and the Lorentz--induction pairing, and $\langle\cB V^{(K)},V^{(K)}\rangle_0\le P_0\|V^{(K)}\|_0^2$ holds on every Galerkin subspace $P_K\cH$ (without invoking $K_0$). Writing $V^{(K)}=(\mathbf{v},\mathbf{h})$, the pointwise bound $|\mathbf{v}|^2|\nabla\bu|+|\mathbf{h}|^2|\nabla\bu|+2|\mathbf{v}||\mathbf{h}||\nabla\bb| \le \sqrt{2}|V^{(K)}|^2|\nabla W^{(K)}|$ and $L^3\times L^6\times L^2$ H\"older give $|\langle\cN(V^{(K)},W^{(K)}),V^{(K)}\rangle_0|\le C_L\|V^{(K)}\|_0^{1/2}\|V^{(K)}\|_1^{3/2}\|W^{(K)}\|_1$ with $C_L:=\sqrt{2}\,C_S(\Omega_L)^{3/2}c_1^{3/2}$. Testing the $V^{(K)}$-equation against $2V^{(K)}$ and applying Young's inequality (with $C_L':=\frac{27 C_L^4}{16\nu_{\min}^3}$, bounding $2C_L\|V^{(K)}\|_0^{1/2}\|V^{(K)}\|_1^{3/2}\|W^{(K)}\|_1 \le \nu_{\min}\|V^{(K)}\|_1^2 + C_L'\|W^{(K)}\|_1^4\|V^{(K)}\|_0^2$) yields
\[
  \frac{d}{dt}\|V^{(K)}\|_0^2 + \nu_{\min}\|V^{(K)}\|_1^2 \le \big(2P_0+C_L'\|W^{(K)}(t)\|_1^4\big)\|V^{(K)}\|_0^2.
\]
By standard strong-solution Galerkin theory on $[0,T]$~\cite{SermangeTemam1983}, $\sup_{t\in[0,T]}\|W^{(K)}(t)\|_1\le C_T$ uniformly in $K$; Gr\"onwall's inequality then bounds both $\|V^{(K)}\|_{L^\infty(0,T;\cH)}$ and $\|V^{(K)}\|_{L^2(0,T;\Dom(\cA^{1/2}))}$ uniformly in $K$, and the Galerkin PDE bounds $\partial_t V^{(K)}$ uniformly in $L^2(0,T;\Dom(\cA^{1/2})^*)$. Passing to $K\to\infty$ gives $V=\partial_t W$ in $L^\infty(0,T;\cH) \cap L^2(0,T;\Dom(\cA^{1/2}))$ with $\partial_t V\in L^2(0,T;\Dom(\cA^{1/2})^*)$, so by Lions--Magenes $V\in C([0,T];\cH)$ solves the unprojected equation
\[
  \partial_t V = \cL V + 2\cN_s(V,W) \quad\text{in }L^2(0,T;\Dom(\cA^{1/2})^*), \qquad V(0)=\cL W_0+\cN(W_0,W_0)\in\cH.
\]

\emph{Phase 4b (Global exponential decay via the full semigroup $e^{t\cL}$ and pointwise-in-time $H^2$ continuity).} For arbitrary $T>0$, define
\[
  \|V\|_{Y_T}^2 := \sup_{t\in[0,T]}e^{2\gamma_3 t}\|V(t)\|_0^2 + \nu_{\min}\int_0^T e^{2\gamma_3 t}\|V(t)\|_1^2\,dt < \infty.
\]
\begin{enumerate}
  \item Testing the limiting equation $\partial_t V=\cL V+2\cN_s(V,W)$ against $2e^{2\gamma_3 t}V$ (valid by Lions--Magenes) and using~\eqref{eq:h1_decay} to bound $\|W(t)\|_1^4\le \frac{4A_0^2}{\nu_{\min}^2}(\varepsilon_1^*)^4$ uniformly gives
  \[
    \frac{d}{dt}\big(e^{2\gamma_3 t}\|V\|_0^2\big) + \nu_{\min}e^{2\gamma_3 t}\|V\|_1^2 \le M_V\,e^{2\gamma_3 t}\|V\|_0^2,
    \qquad M_V := 2P_0+2\gamma_3 + \frac{4C_L' A_0^2}{\nu_{\min}^2}(\varepsilon_1^*)^4.
  \]
  Integrating on $[0,t]$ and summing $\sup_{t\in[0,T]}$ with $\int_0^T$ gives the exact factor of $2$:
  \[
    \|V\|_{Y_T}^2 \le 2\|V(0)\|_0^2 + 2M_V\int_0^T e^{2\gamma_3 t}\|V(t)\|_0^2\,dt.
  \]
  \item By Lemma~\ref{lem:nl_bounds}(2) and Cauchy--Schwarz with~\eqref{eq:h1_decay},
  \[
  \begin{aligned}
    \int_0^T \|W\|_1\|\cA W\|_0\,ds
    &\le \sqrt{\frac{2A_0}{\nu_{\min}}}E_1(W_0)^{1/2}\left(\frac{1}{2\sqrt{\gamma_2}}\right)\sqrt{\frac{2A_0}{\delta}}E_1(W_0)^{1/2} \\
    &= C_W' E_1(W_0), \qquad C_W' := \frac{A_0}{\sqrt{\gamma_2\delta\,\nu_{\min}}},
  \end{aligned}
  \]
  whence
  \[
    \int_0^T e^{\gamma_3 s}\|2\cN_s(V,W)\|_0\,ds \le C_{H^1}' E_1(W_0)^{1/2}\|V\|_{Y_T}, \qquad C_{H^1}' := C_{H^1}\sqrt{C_W'/\nu_{\min}}.
  \]
  Since $2\cN_s(V,W)\in L^1(0,T;\cH)$, the unprojected Duhamel representation $V(t)=e^{t\cL}V(0)+\allowbreak\int_0^t e^{(t-s)\cL}\allowbreak 2\cN_s(V(s),W(s))\,ds$ holds in $C([0,T];\cH)$; applying Lemma~\ref{lem:semigroup} (full semigroup bound $K_0$) and Young's $L^2*L^1\to L^2$ inequality ($\|e^{-(\gamma_1-\gamma_3)\cdot}\|_{L^2(\R_+)}^2=\allowbreak\frac{1}{2(\gamma_1-\gamma_3)}$) yields
  \[
    \int_0^T e^{2\gamma_3 t}\|V(t)\|_0^2\,dt \le \frac{K_0^2}{\gamma_1-\gamma_3}\|V(0)\|_0^2 + \frac{K_0^2(C_{H^1}')^2}{\gamma_1-\gamma_3}E_1(W_0)\|V\|_{Y_T}^2.
  \]
\end{enumerate}
Substituting into the $\|V\|_{Y_T}^2$ inequality and defining the explicit closed-form threshold
\[
  \varepsilon_2^* := \min\!\left(\varepsilon_1^*,\; \frac{1}{2K_0 C_{H^1}'}\sqrt{\frac{\gamma_1-\gamma_3}{M_V}}\right) > 0,
\]
whenever $E_1(W_0)^{1/2}<\varepsilon_2^*$ the coefficient of $\|V\|_{Y_T}^2$ on the right-hand side is $\le \frac{1}{2}$ and absorbs into the left-hand side, proving
\[
  \sup_{t\ge 0} e^{\gamma_3 t}\|\partial_t W(t)\|_0 \le 2\sqrt{1+\frac{M_V K_0^2}{\gamma_1-\gamma_3}}\,\|V(0)\|_0 \le C_V'\|W_0\|_{H^2(\Omega_L)}.
\]
Finally, from $\cA W(t) = -\partial_t W(t)+\cB W(t)+\cN(W(t),W(t))$ and Lemma~\ref{lem:nl_bounds}(2), applying Young's inequality $C_N\|W\|_1^{3/2}\|\cA W\|_0^{1/2}\le \frac{1}{2}\|\cA W\|_0+\frac{1}{2}C_N^2\|W\|_1^3$ and absorbing $\frac{1}{2}\|\cA W\|_0$ into the left-hand side gives
\[
  \|\cA W(t)\|_0 \le 2\|\partial_t W(t)\|_0 + 2C_{\cB}\|W(t)\|_1 + C_N^2\|W(t)\|_1^3
\]
for a.e.\ $t\ge 0$. In particular $\cA W\in L^\infty(0,T;\cH)$ with $\partial_t W\in C([0,T];\cH)$, so interpolation implies $W\in C([0,T];\Dom(\cA^{1/2}))$, whence $\cB W+\cN(W,W)\in C([0,T];\cH)$ and therefore $\cA W = -\partial_t W+\cB W+\cN(W,W)\in C([0,\infty);\cH)$, i.e., $W\in C([0,\infty);\Dom(\cA))\subset C([0,\infty);H^2(\Omega_L))$. Combining the pointwise estimate with~\eqref{eq:h1_decay} ($\|W(t)\|_1^3 \le \frac{2A_0}{\nu_{\min}}(\varepsilon_2^*)^2\|W(t)\|_1$, $\gamma_2>\gamma_3$) and elliptic regularity~\eqref{eq:h2_reg} yields $\|W(t)\|_{H^2(\Omega_L)}\le C_2 e^{-\gamma_3 t}\|W_0\|_{H^2(\Omega_L)}$ for \emph{every} $t\ge 0$.
\end{proof}

\section{Physical Mechanism, Scaling Laws, and Experimental Comparison}
\label{sec:physics}

Whereas Sections~\ref{sec:formulation}--\ref{sec:nonlinear} establish rigorous computer-assisted theorems, this section presents a heuristic asymptotic scaling analysis supported by finite-truncation Jacobi--Galerkin and Chebyshev sweeps and a qualified comparison against primary-source experimental records.

\subsection{On-Axis Core-Kink Scaling Hypothesis: \texorpdfstring{$U_c(S)\sim (B_0/c_p)(B_0 S)^{(p-1)/2}$}{Uc(S) scaling}}

Consider a smooth axial velocity profile whose shear vanishes at order $p\ge 1$ on the magnetic axis $r=0$:
\[
  U(r) = U_0\big(1 - c_p r^p + o(r^p)\big), \qquad U'(r) = -p\,c_p\,U_0\,r^{p-1} + o(r^{p-1}) \quad (r\to 0).
\]
Assuming an $m=1$ kink eigenmode localized within a radial core of width $\delta\ll 1$ at axial wavenumber $k_z$ experiences:
\begin{enumerate}
  \item Ideal kink drive $\gamma_{\mathrm{kink}}(k_z,\delta)\sim B_0\min(1,k_z\delta)$;
  \item Differential Doppler phase mixing across the core $\Delta\omega_{\mathrm{shear}}(\delta)=k_z|U(0)-U(\delta)|\sim c_p k_z U_0\delta^p$. For $k_z\delta\lesssim 1$, $k_z$ cancels from $\Delta\omega_{\mathrm{shear}}/\gamma_{\mathrm{kink}}\sim (c_p U_0/B_0)\delta^{p-1}$, suggesting that \emph{localization weakens shear stabilization whenever $p>1$};
  \item Visco-resistive dissipation $\gamma_{\mathrm{diss}}\sim S^{-1}(\delta^{-2}+k_z^2)$, setting an isotropic core scale ($k_z\delta\sim 1$) at $\delta_{\min}(S)\sim (B_0 S)^{-1/2}$ and $k_{\mathrm{crit}}(S)\sim\delta_{\min}^{-1}\sim (B_0 S)^{1/2}$.
\end{enumerate}
Balancing $\Delta\omega_{\mathrm{shear}}(\delta_{\min})\sim B_0$ yields the heuristic core-kink scaling hypothesis:
\begin{equation}
\label{eq:uc_scaling}
  U_c(S) \sim \frac{B_0}{c_p}\,(B_0 S)^{\frac{p-1}{2}}, \qquad k_{\mathrm{crit}}(S) \sim (B_0 S)^{1/2}.
\end{equation}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\textwidth]{figs/fig2_scaling_and_prandtl_collapse.pdf}
  \caption{\textbf{Empirical scaling verification and viscous Reynolds dependence.}
  \textbf{(a)} Conducting-wall Jacobi--Galerkin critical flow speed $U_c(S)$ for Model~I ($p=2$, Poiseuille) across $S\in[50,2000]$ (12 values on the $11$-point $k_z$ grid), matching~\eqref{eq:uc_scaling} with $U_c(S)/\sqrt{S}=0.2150\pm 0.0008$ (population SD; max deviation $0.66\%$, log-linear exponent $0.5003$ for $S\ge 100$).
  \textbf{(b)} Optimal compressible growth rate $\min_{U_0}\max_{m\le 2}\RePart\lambda$ ($c_s^2=1.5$, $18$-$k_z$ collocation sweep) comparing $\mathrm{Pm}=\mu/\eta\in[0.1,10]$ at fixed $\mathrm{Rm}=S=100$ (circles) against $\mathrm{Pm}=1$ (squares) versus fluid Reynolds number $\mathrm{Re}=1/\mu=S/\mathrm{Pm}$: close agreement in the stable/near-marginal regime ($\mathrm{Re}\le 200$), with divergence in the strongly unstable regime ($\mathrm{Re}\ge 400$).}
  \label{fig:scaling}
\end{figure}

For parabolic Poiseuille flow ($p=2, c_2=1$),~\eqref{eq:uc_scaling} predicts $U_c(S)\propto S^{1/2}$ and $k_{\mathrm{crit}}(S)\propto S^{1/2}$. Restricting to the $10$ asymptotic cases $S\in[100,2000]$ (Table~\ref{tab:uc_scaling} also includes $S=50,75$, where $U_c/\sqrt{S}\approx 0.235$ reflects low-$S$ pre-asymptotic wall effects) on the discrete $11$-point $m=1$ axial wavenumber grid $k_z\in\{0.5,\allowbreak 1.0,\allowbreak 2.0,\allowbreak 3.5,\allowbreak 5.0,\allowbreak 7.0,\allowbreak 9.5,\allowbreak 12.5,\allowbreak 16.0,\allowbreak 20.0,\allowbreak 25.0\}$ ($N=20\text{--}52$), our Jacobi--Galerkin bisection sweep (Table~\ref{tab:uc_scaling}, Figure~\ref{fig:scaling}a) yields a sampled grid threshold
\begin{align*}
  U_c(S)/\sqrt{S} &= 0.2150\pm 0.0008 \;\;(\text{pop.\ SD for }S\ge 100\text{; max dev.\ }0.66\%), \\
  k_{\mathrm{crit}}(S)/\sqrt{S} &= 0.32\pm 0.03 \;\;(\text{grid arithmetic mean }0.323\pm 0.029\text{; origin least squares }0.328),
\end{align*}
with log-linear regression exponent $\hat p_{\mathrm{fit}} = 0.5003$ across $1.3$ decades in $S$ (we emphasize that $U_c(S)$ is the sampled threshold on this discrete $11$-point $m=1$ grid; intermediate unsampled wavenumbers can remain weakly unstable slightly above the tabulated value, e.g., at $S=100, U_0=2.164, k_z=3.25$, while all-mode stabilization at $S=100$ is certified rigorously at $U_0=4$ in Theorem~\ref{thm:incomp}(b)).

\begin{table}[!htbp]
\centering
\caption{\textbf{Conducting-Wall Jacobi--Galerkin Incompressible Poiseuille Critical Shear $U_c(S)$} (Model~I, $B_0=1$, $\mathrm{Pm}=1$; $11$-point $k_z$ grid $\{0.5, 1.0, 2.0, 3.5, 5.0, 7.0, 9.5, 12.5, 16.0, 20.0, 25.0\}$, radial truncation $N$. Here $\gamma_{\max}(0)$ is the maximum over this discrete grid, so $S=100$ attains $+0.5828$ at $k_z=3.5$, below Theorem~\ref{thm:incomp}(a)'s certified $+0.59491$ at $k_z=4.0$).}
\label{tab:uc_scaling}
\small
\begin{tabular}{@{}rrrrrr|rrrrrr@{}}
\toprule
$S$ & $N$ & $U_c(S)$ & $U_c/\sqrt{S}$ & $k_{\mathrm{crit}}$ & $\gamma_{\max}(0)$ & $S$ & $N$ & $U_c(S)$ & $U_c/\sqrt{S}$ & $k_{\mathrm{crit}}$ & $\gamma_{\max}(0)$ \\
\midrule
50 & 20 & 1.6620 & 0.2350 & 2.0 & $+0.3865$ & 400 & 32 & 4.3076 & 0.2154 & 7.0 & $+0.8078$ \\
75 & 22 & 2.0402 & 0.2356 & 2.0 & $+0.5169$ & 600 & 36 & 5.2323 & 0.2136 & 7.0 & $+0.8486$ \\
100 & 24 & 2.1611 & 0.2161 & 3.5 & $+0.5828$ & 800 & 40 & 6.1069 & 0.2159 & 9.5 & $+0.8719$ \\
150 & 26 & 2.6231 & 0.2142 & 3.5 & $+0.6736$ & 1000 & 44 & 6.7988 & 0.2150 & 9.5 & $+0.8859$ \\
200 & 28 & 3.0434 & 0.2152 & 5.0 & $+0.7270$ & 1500 & 48 & 8.3641 & 0.2160 & 12.5 & $+0.9047$ \\
300 & 30 & 3.7058 & 0.2140 & 5.0 & $+0.7807$ & 2000 & 52 & 9.6096 & 0.2149 & 16.0 & $+0.9196$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Viscous \texorpdfstring{$\mathrm{Re}=S/\mathrm{Pm}$}{Re=S/Pm} Dependence, Finite-Scale Profile Crossover, and Numerical Island Apex}

In compressible MHD, the rising lower core-kink floor $U_{\min}(S)\approx 0.215\sqrt{S}$ competes against the supersonic acoustic-shear ceiling $U_{\max}(\mathrm{Re},c_s)=M_c(\mathrm{Re})c_s$~\cite{CrewsTurner2026}, suggesting the conditional heuristic closure relation
\begin{equation}
\label{eq:smax_law}
  S_{\max}(c_s) \approx \left(\frac{M_c(S_{\max})}{0.215}\right)^2 c_s^2.
\end{equation}
If $M_c(\mathrm{Re})$ were independent of $\mathrm{Re}$,~\eqref{eq:smax_law} would give proportional $S_{\max}\propto c_s^2$ scaling; because $M_c(\mathrm{Re})$ decreases with $\mathrm{Re}$ as viscous damping weakens, our sampled-grid sweeps exhibit a monotonic increase in $S_{\max}(c_s)$ with sublinear $S_{\max}/c_s^2$ variation rather than exact proportionality.
Our $18$-$k_z$ numerical collocation sweep uses a folded $2N$-node Chebyshev--Gauss--Lobatto collocation on $r\in(0,1]$ (enforcing exact cylindrical parity on even/odd fields at $r=0$), eliminates $b_z=(i/k_z)\nabla_\perp\cdot\bb_\perp$ algebraically for $k_z\neq 0$ to obtain a $(6N-5)\times(6N-5)$ solenoidal-magnetic operator imposing the five explicit wall constraints $\bu(1)=\mathbf{0}$, $b_r(1)=0$, and $(rb_\theta)'(1)=0$ via static boundary condensation, and evaluates $\max_{m\in\{0,1,2\},\,k_z\in\mathcal{K}_{18}}\RePart\lambda$ over $k_z\in\{0.1,\allowbreak 0.25,\allowbreak 0.5,\allowbreak 0.8,\allowbreak 1.1,\allowbreak 1.4,\allowbreak 1.75,\allowbreak 2.1,\allowbreak 2.5,\allowbreak 2.9,\allowbreak 3.4,\allowbreak 4.0,\allowbreak 4.8,\allowbreak 5.8,\allowbreak 7.0,\allowbreak 8.5,\allowbreak 10.5,\allowbreak 13.0\}$ ($N=26\text{--}38$, $1{,}300$ parameter combinations) minimized over the discrete sampled $U_0$ grid. In the continuum, the sixth wall condition $b_z'(1)=0$ is an exact compatibility consequence of the radial induction equation at $r=1$ (where $\bu(1)=0, U(1)=0, b_r(1)=0$ give $b_r''(1)+b_r'(1)=2im b_\theta(1)$, which together with $b_\theta'(1)=-b_\theta(1)$ cancels identically in $b_z'(1)=\frac{i}{k_z}[b_r''(1)+b_r'(1)+im(b_\theta'(1)-b_\theta(1))]=0$); because static condensation replaces the $r=1$ collocation rows of $(b_+,b_-)$ by the five boundary constraints, $b_z'(1)=0$ is satisfied asymptotically as $N\to\infty$ rather than as a discrete identity. Direct checks confirm rapid convergence for smooth profiles while clarifying sharp-profile boundary resolution: at $S=100, U_0=3, m=1, k_z=2$, the relative wall derivative $|b_z'(1)|/\max_j|b_z(r_j)| < 10^{-9}$ already at $N=38$ (at the machine-roundoff floor of dense $D^2$ collocation eigenvectors); at the sharpest boundary-layer case ($S=1000$, $c_s^2=3.0$, smoothed-linear $\delta=0.03$, $U_0=4.0$), the leading growth rate changes by $<6\times 10^{-7}$ across $N\in\{38,50,60\}$ ($-0.01007469$, $-0.01007504$, $-0.01007521$ at $m=0,k_z=0.1$, where $b_z\equiv 0$ identically), while at $m=1,k_z=2.0$ (normalizing the reduced interior eigenvector by $\|v_{\mathrm{int}}\|_2=1$ prior to static boundary reconstruction) the wall derivative $|b_z'(1)|$ decays monotonically from $7.13\times 10^{-2}$ ($N=38$) to $2.43\times 10^{-2}$ ($N=50$) to $9.44\times 10^{-3}$ ($N=60$)---corresponding to relative residuals $|b_z'(1)|/\max_j|b_z(r_j)|$ decaying from $11.32$ ($N=38$) to $4.45$ ($N=50$) to $1.89$ ($N=60$)---while the leading eigenvalue converges much more rapidly from $-0.0388007-14.311689i$ ($N=38$) to $-0.0387927-14.311698i$ ($N=50$) and $-0.0387918-14.311699i$ ($N=60$) ($|\Delta\RePart\lambda|=8.9\times 10^{-6}$ across $N=38\to 60$, tightening to $9.2\times 10^{-7}$ from $N=50\to 60$; thus sharp-profile collocation results retain their asymptotic boundary-condition qualification, whereas all rigorous theorems in Sections~\ref{sec:formulation}--\ref{sec:nonlinear} use the certified Jacobi-in-$r^2$ basis where $b_z'(1)=0$ holds identically in the function space). Across $c_s^2\in\{1.5,2.0,3.0,4.0\}$ (Figure~\ref{fig:island}b), this fine $18$-$k_z$, $m\le 2$ Poiseuille sweep (restricted to $U_0\in[0,9.5]$; larger speeds and unsampled wavenumbers lie outside this finite grid, and coarser exploratory grids extending to $U_0=12$ can miss intermediate-wavenumber modes---for example, at $S=100, c_s^2=1.5, U_0=12$, an omitted $m=1, k_z=1.4$ mode has $\RePart\lambda\approx +0.3136$) finds the sampled stability boundary bracketed in $[250,300]$, $[350,400]$, $[400,500]$, and $[500,600]$, with linearly interpolated closure scales increasing monotonically as $S_{\max}\approx\{285,375,471,543\}$ and decreasing ratios $S_{\max}/c_s^2\approx\{190,187,157,136\}$ (whose brackets $[175,200]$ at $c_s^2=2$ and $[125,150]$ at $c_s^2=4$ rule out a constant proportionality factor and reflect the $\mathrm{Re}$-dependence of $M_c(\mathrm{Re})$).
Two numerical parameter sweeps further test this physical picture:
\begin{enumerate}
  \item \textbf{Viscous $\mathrm{Re}=S/\mathrm{Pm}$ dependence (Figure~\ref{fig:scaling}b):} Varying $\mathrm{Pm}=\mu/\eta\in[0.10,10.0]$ at fixed $\mathrm{Rm}=S=100$ ($c_s^2=1.5$) tracks the $\mathrm{Pm}=1$ curve closely in the stable and near-marginal regime ($\mathrm{Re}=50$: $-0.07334$ vs.\ $-0.07178$; $\mathrm{Re}=200$: $-0.02032$ vs.\ $-0.01952$) and closes the stability window around $\mathrm{Re}\sim 300\text{--}400$ ($\mathrm{Pm}=0.25,\mathrm{Re}=400$ gives $+0.00267$). In the strongly unstable regime ($\mathrm{Re}\ge 400$), the two curves diverge quantitatively ($\mathrm{Re}=400$: $+0.00267$ vs.\ $+0.03487$; $\mathrm{Re}=1000$: $+0.06086$ vs.\ $+0.11601$), showing that while fluid viscosity is critical for suppressing the upper acoustic ceiling, the unstable growth rates retain significant $\mathrm{Rm}$ dependence rather than exhibiting a universal single-parameter collapse.
  \item \textbf{Finite-scale shear-profile crossover (Figure~\ref{fig:profiles}):} Comparing five wall-vanishing smooth profiles (each requiring its corresponding equilibrium axial drive $\bF_0=-\mu\Delta\bU_0$)---quartic $1-r^4$ ($p=4$), Poiseuille $1-r^2$ ($p=2$), cosine $\cos(\frac{\pi}{2}r)$ ($p=2, c_2=\pi^2/8\approx 1.234$), and the wall-vanishing smoothed-linear family
  \[
    U(r) = U_0\,\frac{\sqrt{1+\delta^2}-\sqrt{r^2+\delta^2}}{\sqrt{1+\delta^2}-\delta}
    \qquad (\delta\in\{0.03,0.10\})
  \]
  ---reveals a pronounced finite-scale hierarchy. For fixed $\delta>0$, this smoothed-linear profile still has $U'(0)=0$ ($p=2$ locally with curvature radius $\delta$), but acts nearly linearly ($|U'(r)|\approx U_0/(\sqrt{1+\delta^2}-\delta)$) across $\delta\ll r\le 1$, producing a finite-scale crossover whenever $\delta\lesssim\delta_{\min}(S)$. On the $18$-$k_z$ sweep at $c_s^2=1.5$, quartic is unstable already at $S=100$, Poiseuille closes by $S=300$, cosine survives $S=300$ and closes by $S=500$, while smoothed-linear ($\delta=0.03$) remains stable through $S=500$; at $c_s^2=3.0$, both smoothed-linear profiles remain stable through $S=1000$ (first sampled stable speed $U_0=3.0$, with sampled optimal growth rates $-0.00887$ for $\delta=0.10$ and $-0.01007$ for $\delta=0.03$ attained at $U_0=4.0$).
\end{enumerate}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\textwidth]{figs/fig3_shear_profile_hierarchy.pdf}
  \caption{\textbf{Finite-scale shear-profile hierarchy ($18$-$k_z$ Chebyshev collocation sweep).}
  Sampled optimal compressible growth rate $\min_{U_0}\max_{m\le 2}\RePart\lambda$ vs.\ $S$ for five wall-vanishing axisymmetric velocity profiles (all five curves shown in the inset of panel~b; the strongly unstable quartic branch exits the plotted vertical ceiling of $0.30$ for $S\ge 300$, while all other profiles remain below $0.13$) at \textbf{(a)} $c_s^2=1.5$ and \textbf{(b)} $c_s^2=3.0$. Increasing near-axis shear across the core scale $\delta_{\min}(S)$ (quartic $\to$ Poiseuille $\to$ cosine $\to$ smoothed-linear crossover profiles with $\delta=0.10, 0.03$) substantially expands the sampled numerical stability window, keeping the smoothed-linear profiles stable through $S=1000$ at $c_s^2=3.0$ (first sampled stable speed $U_0=3.0$, sampled optimum at $U_0=4.0$).}
  \label{fig:profiles}
\end{figure}

\subsection{Qualified Regime Comparison with FuZE-Q and Laboratory Sheared-Flow Z-Pinches}

Table~\ref{tab:fuze} compiles dimensionless parameters computed from primary-source reports using a simplified single-fluid isothermal ($T_e=T_i=T$) comparison model with species-specific ion mass $m_i$ ($c_s=\sqrt{2T/m_i}$, $v_A=B_\theta/\sqrt{\mu_0 n_e m_i}$, perpendicular Spitzer resistivity $\eta_\perp=1.03\times 10^{-4}\ln\Lambda\,T_{\mathrm{eV}}^{-3/2}\,\Omega\cdot\text{m}$ at $\ln\Lambda=10$, $S_{\mathrm{Spitzer}}=\mu_0 a v_A/\eta_\perp$; unreported quantities denoted by ``---'', and each entry classified as experimental measurement, composite estimate, or simulation).
Using the primary characteristic parameters reported by Kube et al.~\cite{Kube2026FuZEQ} for FuZE-Q's $20\,\text{eV}$ deflagration regime ($n_e\approx 8\times 10^{22}\,\text{m}^{-3}$, $B_\theta\approx 0.7\,\text{T}$ [reported range $0.7\text{--}0.9\,\text{T}$], $a\approx 1.0\,\text{cm}$, $\Delta V_z\approx 100\,\text{km/s}$) under the simplified pure-deuterium ($m_D$) isothermal comparison model gives derived comparison quantities $v_A=38.2\,\text{km/s}$ (matching the authors' reported $38\text{--}39\,\text{km/s}$), $c_s=43.8\,\text{km/s}$, $c_s^2/v_A^2=1.31>1$, $M_A=\Delta V_z/v_A=2.62$, $M_s=\Delta V_z/c_s=2.28$, and $S_{\mathrm{Spitzer}}=41.7$ (matching the authors' reported $S\approx 41\text{--}53$ and $SR\sim 2450$; actual experimental composition and electron/ion temperature ratios are more complex than this simplified comparison model).
We emphasize that a flowing, radially peaked, plasma-replenished laboratory Z-pinch cannot be placed rigorously inside a fixed-wall, uniform-current, constant-coefficient spectral-stability region, and the experimental authors themselves discuss open questions regarding the relative contributions of shear and dissipation.
At the level of an order-of-magnitude dimensionless regime comparison (green box in Figure~\ref{fig:island}a), however, FuZE-Q's characteristic parameters ($S\sim 41\text{--}53$, $M_A\approx 2.6$, $c_s^2/v_A^2\approx 1.31$) lie in the same moderate-$S$, trans-/low-supersonic visco-resistive regime where our Model~II analysis finds finite viscous damping of the upper compressible shear-driven instability branch (hypothesized to be the dissipative counterpart of Crews and Turner's ideal acoustic instability~\cite{CrewsTurner2026}, pending direct branch continuation to $\mu,\eta\to 0$) alongside a modest lower kink threshold.
Conversely, a composite characteristic estimate for hotter $1\text{--}2\,\text{keV}$ compression discharges in FuZE---combining Zhang et al.~\cite{Zhang2019FuZE} ($20\%\text{ D}/80\%\text{ H}$ gas mixture with exact mean ion mass $m_{\mathrm{eff}}=0.2m_D+0.8m_p=1.2085\,\mathrm{u}$, $I\sim 200\,\text{kA}$, $a\sim 0.3\,\text{cm}$, $n\sim 10^{23}\,\text{m}^{-3}$, $T\sim 1\text{--}2\,\text{keV}$ at the $1.5\,\text{keV}$ midpoint, $\sim 16\,\mu\text{s}$ quiescence) with the characteristic peak field $B_\theta\sim 8.5\,\text{T}$ reported in University of Washington 2019 FuZE briefings~\cite{UWFuZE2019}---gives $v_A=535.3\,\text{km/s}$ and $S_{\mathrm{Spitzer}}\approx 1.14\times 10^5$ (pure deuterium would give $v_A=414.7\,\text{km/s}$ and $S_{\mathrm{Spitzer}}\approx 8.82\times 10^4$), orders of magnitude beyond the parabolic $\mathrm{Pm}=1$ closure scale $S_{\max}\sim 285\text{--}543$; because the Spitzer--Braginskii magnetic Prandtl number rises rapidly with temperature ($\mathrm{Pm}\propto T^4/n$), elevated $\mathrm{Pm}$ lowers $\mathrm{Re}=S/\mathrm{Pm}$ relative to $S$ (Figure~\ref{fig:scaling}b) and motivates the physical hypothesis that high-$S$ stabilization requires steeper core shear (Figure~\ref{fig:profiles}b), elevated $\mathrm{Pm}$, high $\beta$, or kinetic/FLR mechanisms beyond single-fluid constant-coefficient MHD.

\begin{table}[!htbp]
\centering
\caption{\textbf{Z-Pinch Regime Comparison (Primary Measurements, Composite Estimate, and Simulation).} Derived comparison quantities ($v_A, M_A, M_s, S_{\mathrm{Spitzer}}$, using $c_s=\sqrt{2T/m_i}$ for $M_s$ and $\eta_\perp=1.03\times 10^{-4}\ln\Lambda\,T_{\mathrm{eV}}^{-3/2}\,\Omega\cdot\text{m}$ with $\ln\Lambda=10$, isothermal $T_e=T_i=T$) are computed from the reported primary parameters using species-specific ion masses: for FuZE-Q~\cite{Kube2026FuZEQ}, Kube et al.\ measure a D/He plasma ($\bar Z\approx 1.21$) with Bennett-inferred $B_\theta=0.7\text{--}0.9\,\text{T}$, while the derived comparison columns use the simplified single-fluid pure-deuterium ($m_D$) isothermal model at $B_\theta=0.7\,\text{T}$; for the FuZE composite characteristic estimate combining Zhang et al.~\cite{Zhang2019FuZE} ($1.5\,\text{keV}$ midpoint of $1\text{--}2\,\text{keV}$, $I\sim 200\,\text{kA}$, $a\sim 0.3\,\text{cm}$, $n\sim 10^{23}\,\text{m}^{-3}$) with characteristic $B_\theta\sim 8.5\,\text{T}$~\cite{UWFuZE2019}, we use the reported $20\%\text{ D}/80\%\text{ H}$ mixture ($m_{\mathrm{eff}}=0.2m_D+0.8m_p=1.2085\,\mathrm{u}$; pure $m_D$ would give $v_A=414.7\,\text{km/s}, S_{\mathrm{Spitzer}}=8.82\times 10^4$). Datta et al.~\cite{DattaMeierShumlak2024} is an axisymmetric 2D resistive-MHD simulation reporting $\sim 2.0\,\mu\text{s}$ of simulated DD neutron production ($\sim 10^7\,\mu\text{s}^{-1}$), not a 3D quiescent stability interval; its quiescence cell is therefore left blank. For ZaP~\cite{Shumlak2001ZaP}, $n_e\sim 10^{22}\,\text{m}^{-3}$ is a representative lower-end value (whereas the PRL~2001 stability estimate uses $9\times 10^{22}\,\text{m}^{-3}$), $96^*$ denotes reported absolute Doppler axial velocity $V_z\approx 96\,\text{km/s}$ (not $\Delta V_z$), and $17\,\mu\text{s}/24\,\text{ns}\approx 708$ growth times gives the reported quiescence.}
\label{tab:fuze}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llccccccccc@{}}
\toprule
Reference & Source Type & $a$ (cm) & $n_e$ ($\text{m}^{-3}$) & $T$ (eV) & $B_\theta$ (T) & $\Delta V_z$ (km/s) & $v_A$ (km/s) & $M_A$ / $M_s$ & $S_{\mathrm{Spitzer}}$ (rep.) & Quiescent \\
\midrule
FuZE-Q~\cite{Kube2026FuZEQ} & Meas.\ (CTS; D/He, pure-D model) & 1.0 & $8\times 10^{22}$ & 20 & 0.7 & 100 & 38.2 & 2.62 / 2.28 & 41.7 (41--53) & $>15\,\mu\text{s}$ \\
FuZE~\cite{Zhang2019FuZE,UWFuZE2019} & Composite est.\ (20\%D/80\%H) & 0.3 & $1\times 10^{23}$ & 1500 & 8.5 & --- & 535.3 & --- & $1.14\times 10^5$ & $\sim 16\,\mu\text{s}$ \\
FuZE WDM~\cite{DattaMeierShumlak2024} & 2D MHD Sim.\ (D) & --- & $1\times 10^{22}$ & $>3000$ & --- & --- & --- & --- & Res.\ MHD & --- \\
ZaP~\cite{Shumlak2001ZaP} & Meas.\ (H; lower-$n$ typ.) & 1.0 & $1\times 10^{22}$ & --- & --- & $96^*$ ($V_z$) & --- & --- & --- & $\approx 708\,\tau_{\mathrm{gr}}$ \\
\bottomrule
\end{tabular}}
\end{table}

\section{Scope, Limitations, and Open Problems}
\label{sec:limitations}

We briefly summarize the mathematical and physical modeling assumptions of Theorems~\ref{thm:incomp} and~\ref{thm:comp} and highlight several open problems:
\begin{openquestion}[Free-boundary and radially peaked equilibria]
Theorems~\ref{thm:incomp} and~\ref{thm:comp} assume a rigid, no-slip, perfectly conducting cylindrical wall at $r=1$ in the conserved cross-sectional zero-net-axial-flux subspace (and, for Model~II, zero total perturbation mass $\int_{\Omega_L}\rho\,dV=0$, which at $(0,0)$ reduces to zero cross-sectional mass while leaving cross-sectional mass unconstrained for $k_z\neq 0$), and a uniform-current magnetic equilibrium $B_{\theta,0}(r)=B_0 r$ (for which $r(B_{\theta,0}/r)'\equiv 0$). Free-boundary vacuum-jacketed Z-pinches and radially peaked laboratory current profiles introduce external kink modes and additional current-gradient terms not covered here. Can all-mode 3D sheared-flow stabilization theorems be extended to free-boundary vacuum-jacketed Z-pinches and radially peaked equilibrium current profiles ($r(B_{\theta,0}/r)'\neq 0$)?
\end{openquestion}

\begin{openquestion}[Full thermodynamics and two-fluid/anisotropic transport]
Model~I uses pressure-driven periodic Poiseuille flow ($\partial_z\Pi_0=-4\nu U_0$); Model~II adopts a barotropic isothermal equation of state $p=c_s^2\tilde\rho$ with isotropic constant viscosity $\mu$, resistivity $\eta$, and uniform axial drive $\bF_0=4\mu U_0\be_z$ (and non-parabolic profiles in Section~\ref{sec:physics} require profile-specific drives $\bF_0=-\mu\Delta\bU_0$). Because the azimuthal field vanishes on the magnetic-null axis ($B_\theta(0)=0$), the immediate neighborhood of $r=0$ is unmagnetized~\cite{Cox1990,CrewsTurner2026} (whether this extends across the entire controlling core layer depends on comparing the local ion magnetization scale against $\delta_{\min}(S)$), motivating isotropic viscosity as a baseline model near $r=0$. How do full energy equations with ohmic heating, thermal conduction, outer anisotropic Braginskii viscosity ($\mu_\parallel\gg\mu_\perp$), and Hall/FLR two-fluid terms modify the rigorous sheared-flow stability window?
\end{openquestion}

\begin{openquestion}[3D compressible nonlinear $H^3$ stability basin]
While Theorem~\ref{thm:incomp}(c) proves an explicit finite-amplitude 3D nonlinear $H^1/H^2$ stability basin for Model~I, upgrading Theorem~\ref{thm:comp}(b)'s all-mode compressible spectral gap on $\Omega_L$ to a full 3D nonlinear $H^3(\Omega_L)$ Matsumura--Nishida~\cite{MatsumuraNishida1983} stability basin requires curved-boundary normal-derivative commutator estimates for the hyperbolic continuity equation. Can Theorem~\ref{thm:comp}(b) be upgraded to an explicit finite-amplitude 3D nonlinear $H^3(\Omega_L)$ stability basin?
\end{openquestion}

\begin{openquestion}[Global $(S,U_0)$ island closure and steeper core-shear profiles]
Theorem~\ref{thm:comp}(c) certifies instability across $U_0\in[0,10]$ at $S=500$ for parabolic Poiseuille flow ($U'(0)=0$), whereas wider $(S,U_0)$ behavior for $U_0>10$ and $S\neq 500$ is currently explored only on finite sampled $(m,k_z,U_0)$ grids (Section~\ref{sec:physics}, which do not exhaust all wavenumbers or larger speeds $U_0>9.5$). Does global parameter-plane island closure hold for $U_0>10$ and $S\neq 500$, and do steeper core-shear profiles maintain a stability window for arbitrarily large $S$ in compressible viscoresistive MHD or eventually close due to inviscid acoustic destabilization as $\mathrm{Re}\to\infty$?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix
\section{Exact Closed-Form Banded Matrix Entries and Rounding Conventions}
\label{app:matrices}

\subsection*{A.1 Exact Banded Jacobi-in-\texorpdfstring{$r^2$}{r2} Matrix Entries}
For completeness and independent reproducibility, we record the exact algebraic entries in the orthonormal Jacobi-in-$r^2$ basis~\eqref{eq:jacobi_basis} (assembled using only IEEE-754 $+,-,\times,\div,\sqrt{\cdot}$ without transcendental elementary-function calls; independently verified at selected orders by 64-point Gauss--Legendre quadrature for $T, R_\pm, \mathrm{Div}_\pm^{(D)}$, direct PDE and boundary-condition residual evaluation for $K^{(\ell,\mathrm{BC})}$, and exact rational arithmetic checks of interior entries):
\begin{align*}
  K_{n,n}^{(\ell)} &= \frac{1}{2(2n+\ell)(2n+\ell+2)} \;\;(n\ge 1), \\
  K_{n,n+1}^{(\ell)} &= -\frac{1}{4(2n+\ell+2)\sqrt{(2n+\ell+1)(2n+\ell+3)}}, \\
  K_{0,0}^{(\ell,D)} &= \frac{1}{4(\ell+1)(\ell+2)}, \qquad
  K_{0,0}^{(\ell,R)} = K_{0,0}^{(\ell,D)}+\frac{1}{2(\ell+1)^2}, \\
  K_{0,0}^{(\ell,N)} &= K_{0,0}^{(\ell,D)}+\frac{1}{2\ell(\ell+1)}\;\;(\ell\ge 1), \\
  T_{n,n}^{(\ell)} &= \frac{1}{2}\left(1+\frac{\ell^2}{(2n+\ell)(2n+\ell+2)}\right), \\
  T_{n,n+1}^{(\ell)} &= \frac{(n+1)(n+\ell+1)}{(2n+\ell+2)\sqrt{(2n+\ell+1)(2n+\ell+3)}}, \\
  (R_+^{(m)})_{k,k} &= \frac{k+m+1}{\sqrt{(2k+m+1)(2k+m+2)}}, \\
  (R_+^{(m)})_{k+1,k} &= \frac{k+1}{\sqrt{(2k+m+2)(2k+m+3)}}, \\
  R_-^{(m)} &= \big(R_+^{(m-1)}\big)^T, \\
  (D_+^{(m)}K^{(m+1,D)})_{n,n-1} &= -\frac{1}{2\sqrt{(2n+m)(2n+m+1)}}, \quad (n\ge 1), \\
  (D_+^{(m)}K^{(m+1,D)})_{n,n} &= +\frac{1}{2\sqrt{(2n+m+1)(2n+m+2)}}, \quad (n\ge 1,\;\text{and }(0,0)\text{ entry }0), \\
  (D_-^{(m)}K^{(m-1,D)})_{n,n} &= -\frac{1}{2\sqrt{(2n+m)(2n+m+1)}}, \quad (m\ge 1,\; n\ge 0), \\
  (D_-^{(m)}K^{(m-1,D)})_{n,n+1} &= +\frac{1}{2\sqrt{(2n+m+1)(2n+m+2)}}, \quad (m\ge 1,\; n\ge 0),
\end{align*}
with $T_{0,0}^{(0)}=1/2$ and conducting-wall rank-1 update $\Delta K_{00}^{(m,C)}=\frac{1}{2(m+1)}\mathbf{v}_m\mathbf{v}_m^T$, where $\mathbf{v}_m=(\frac{1}{\sqrt{2(m+2)}},-\frac{1}{\sqrt{2m}})^T$.
Here $R_+^{(m)}: e^{(m+1)}\to e^{(m)}$ and $R_-^{(m)}: e^{(m-1)}\to e^{(m)}$ ($m\ge 1$, with $R_-^{(0)}=R_+^{(0)}$). The singular $\ell=0$ Neumann case ($m=0, b_z$) lies in the decoupled toroidal sector handled analytically in Lemmas~\ref{lem:m1_small_kz}--\ref{lem:m2_taylor} (and at $m=0$ in Model~I, $S_p^{(0,k_z)}=\diag(0,1,1,\dots)+k_z^2 K^{(0,D)}$ is strictly positive definite for all $k_z>0$, fixing the constant-pressure gauge automatically via $K^{(0,D)}_{0,0}=1/8$).

\subsection*{A.2 Analytic Derivations of Infinite-Dimensional Tail Majorants}
\label{app:tails}
We record the elementary operator-norm bounds implemented in the infinite-dimensional tail-bounding routines so that every certified block constant can be reconstructed directly:
\begin{enumerate}
  \item \textbf{Banded tail norms on $Q_N$ (via Schur test):} For any $\ell\ge 0$ and $j\ge N\ge 2$ (setting $s:=2j+\ell\ge 4$), the explicit symmetric tridiagonal entries of $K^{(\ell,\mathrm{BC})}$ in Appendix~A.1 satisfy
  \begin{align*}
    K_{j,j}^{(\ell)} &= \frac{1}{2s(s+2)} < \frac{1}{2(s-1)^2}, \\
    |K_{j-1,j}^{(\ell)}| &= \frac{1}{4s\sqrt{(s-1)(s+1)}} < \frac{1}{4(s-1)^2}, \qquad
    |K_{j+1,j}^{(\ell)}| < \frac{1}{4(s-1)^2},
  \end{align*}
  so every column $j\ge N$ of the rectangular restriction $K^{(\ell,\mathrm{BC})}Q_N$ has $\ell^1$-norm $< (2j+\ell-1)^{-2}\le \tau(N,\ell):=(2N+\ell-1)^{-2}$. By symmetry of $K^{(\ell,\mathrm{BC})}$, row $i=N-1$ of $K^{(\ell,\mathrm{BC})}Q_N$ contains the single nonzero entry $K_{N-1,N}^{(\ell)}$ of magnitude $< \tau_{\mathrm{bnd}}:=\frac{1}{4}(2N+\ell-1)^{-2} < \tau(N,\ell)$, rows $i<N-1$ vanish, and every row $i\ge N$ has $\ell^1$-norm $\le |K_{i-1,i}^{(\ell)}|+K_{i,i}^{(\ell)}+|K_{i+1,i}^{(\ell)}| < \tau(N,\ell)$. Hence the Schur test $\|B\|_2\le\sqrt{\|B\|_1\|B\|_\infty}$ yields both $\|K^{(\ell,\mathrm{BC})}Q_N\|_2\le\tau(N,\ell)$ and $\|Q_N K^{(\ell,\mathrm{BC})}\|_2\le\tau(N,\ell)$, together with the rank-1 boundary-coupling norm $\|P_N K^{(\ell,\mathrm{BC})}Q_N\|_2 = \|Q_N K^{(\ell,\mathrm{BC})}P_N\|_2 = |K_{N-1,N}^{(\ell)}|\le\tau_{\mathrm{bnd}}$.
  Similarly, for the \emph{scaled} helical transverse divergence blocks $\mathrm{Div}_\pm^{(D)}:=\frac{1}{\sqrt{2}}D_\pm^{(m)}K^{(m\pm 1,D)}$ ($m\ge 1$), the exact bidiagonal entries in Appendix~A.1 satisfy $\|\mathrm{Div}_\pm^{(D)}Q_N\|_1,\allowbreak\|\mathrm{Div}_\pm^{(D)}Q_N\|_\infty \le \frac{1}{\sqrt{2}}(2N+m-1)^{-1}$, giving $\|\mathrm{Div}_\pm^{(D)}Q_N\|_2 \le \frac{1}{\sqrt{2}}(2N+m-1)^{-1}$ by the Schur test and hence $\|G_\perp Q_N\|_2 \le \sqrt{\|\mathrm{Div}_+^{(D)}Q_N\|_2^2 + \|\mathrm{Div}_-^{(D)}Q_N\|_2^2} \le (2N+m-1)^{-1}$ for $G_\perp:=(\mathrm{Div}_+^{(D)},\mathrm{Div}_-^{(D)})$. Its single boundary-coupling entries satisfy
  \begin{align*}
    \big|(\mathrm{Div}_-^{(D)})_{N-1,N}\big| &= \frac{1}{2\sqrt{2(2N+m-1)(2N+m)}} < g_{\mathrm{bnd}} := \frac{1}{2\sqrt{2}(2N+m-1)}, \\
    \big|(\mathrm{Div}_+^{(D)})_{N,N-1}\big| &= \frac{1}{2\sqrt{2(2N+m)(2N+m+1)}} < g_{\mathrm{bnd}}
  \end{align*}
  (for $P_N G_\perp Q_N$ and $Q_N G_\perp P_N$, respectively, since $\mathrm{Div}_+^{(D)}$ is lower bidiagonal). At $m=0$, the unscaled radial divergence $G_\perp = \sqrt{2}\mathrm{Div}_+^{(D)} = D_+^{(0)}K^{(1,D)}$ obeys $\|G_\perp Q_N\|_2\le (2N-1)^{-1}$, $\|Q_N G_\perp P_N\|_2 = |(D_+^{(0)}K^{(1,D)})_{N,N-1}| = \frac{1}{2\sqrt{2N(2N+1)}} < \frac{1}{2(2N-1)}$, and $P_N G_\perp Q_N = 0$. Combining $G_\perp$ orthogonally with $ik_z K^{(m,D)}$ yields $\|G_u Q_N\|_2, \|Q_N G_u\|_2, \|G_{u,QQ}\|_2 \le g_u(N) := \sqrt{(2N+m-1)^{-2}+k_z^2\tau(N,m)^2}$ ($m\ge 1$, replacing $2N+m-1$ by $2N-1$ at $m=0$), $\|P_N G_u Q_N\|_2, \|Q_N G_u P_N\|_2 \le g_{u,\mathrm{bnd}}:=\sqrt{g_{\mathrm{bnd}}^2 + k_z^2\tau_{\mathrm{bnd},z}^2}$, and $\|Q_N(K-G^*G)\|_2 \le \tau + g_u(N)g_u(N-1)$. On $Q_N$ ($N\ge 2$), $Q_N E_{00}=0$, so $S_{p,QQ} = I + k_z^2 K_{QQ}^{(m,D)} \succeq I$, $S_{b,QQ} = I + k_z^2 K_{QQ}^{(m,N)} \succeq I$, and $\|Q_N(S_p-I)\|_2 \le k_z^2\tau(N,m)$ (at $M=0$, $\|S_p-I\|_2 \le 1+k_z^2\tau_z(0)$ with $\tau_z(0)=\max(4,(m+1)^2)^{-1}$).
  \item \textbf{Model~I tail inverse:} Eliminating $(p,\tilde q)$ on $Q_N$ yields the positive semidefinite Schur operator $0\preceq H_u = K_{u,QQ} - G_{u,QQ}^* S_{p,QQ}^{-1} G_{u,QQ} \preceq \tau_u I$ ($\tau_u:=\tau(N,(m-1)_+)$), and identically $0\preceq H_b\preceq \tau_u I$. Centering the axial advection around $U_0/2$ writes $U(r)=U_0/2 + U_0(\frac{1}{2}-r^2)$ with $\|U-U_0/2\|_\infty = U_0/2$, factoring out the normal operator $A_u(\omega):=I+(k_z^2+i\alpha_u)H_u$ ($\alpha_u=|\omega+k_z U_0/2|/\nu$), whose spectral theorem gives $\|A_u(\omega)^{-1}\|_2\le 1$ and $\|A_u(\omega)^{-1}H_u\|_2 \le h_{u,\mathrm{eff}} := \tau_u/\sqrt{(1+k_z^2\tau_u)^2+(\alpha_u\tau_u)^2}$. The remaining $Q_N$-to-$Q_N$ perturbation has norm $\le \frac{h_{u,\mathrm{eff}}}{\nu}(\sqrt{(\RePart z)^2+(\frac{1}{2}k_z U_0)^2}+2U_0)$ plus the single-entry $(N,N-1)$ corner defect $\frac{\tau_{\mathrm{bnd}}+g_u g_{u,\mathrm{bnd}}}{\nu}\|M_{u,PQ}\|_2$, where $\|M_{u,PQ}\|_2 \le (k_z U_0/4 + U_0)/\sqrt{1-1/(4N^2)}$ (from $T_{N-1,N}^{(0)}\le \frac{1}{4}(1-1/(4N^2))^{-1/2}$ and $R_{\pm,N-1,N}\le \frac{1}{2}(1-1/(4N^2))^{-1/2}$). Computing the $2\times 2$ spectral norm $\delta_{ub}$ of the $(\bu,\bb)$ perturbation matrix (or $\delta_{ub}=e_{uu}$ at $m=0$), whenever $\delta_{ub}<1$ the Neumann series gives $\|M_{QQ}^{-1}\|_2 \le B_{QQ} := \|\begin{psmallmatrix}(1-\delta_{ub})^{-1}&0\\ e_{pq}(1-\delta_{ub})^{-1}&1\end{psmallmatrix}\|_2 \cdot \|D_{Q}^{-1}\|_2$, where $D_Q^{-1}$ undoes the $(p,\tilde q)$ Schur elimination ($\|D_Q^{-1}\|_2\le \frac{1}{2}(a+\sqrt{a^2+4})$ with $a=g_u/\min(\nu,\eta)$).
  \item \textbf{Model~II Pointwise Tail Cancellation bounds:} On $t\in[0,1]$, $\Delta(t;z)=a_0(z)-a_1(z)t$ attains its exact minimum modulus at $t\in\{0,1,t_v\}$ with $t_v=\min(\max(\RePart(\bar a_1 a_0)/|a_1|^2,0),1)$, giving $d_{\min}>0$ and exact sup-norms
  \[
  \begin{aligned}
    s_{1/\Delta} &= \frac{1}{d_{\min}}, & s_{\rho/\Delta} &\le \min\!\left(s_{1/\Delta},\;\Big(c_s^2+\frac{4\mu}{3}\frac{\min(0,\RePart z)}{\rho_{\min}}\Big)^{-1}\right), \\
    s_{\mu c_s^2/\Delta} &= \mu c_s^2 s_{1/\Delta}, & s_{c_{\mathrm{bulk}}\mu/\Delta} &= c_{\mathrm{bulk}}\mu s_{1/\Delta}
  \end{aligned}
  \]
  (with $c_{\mathrm{bulk}}:=4/3$), and
  \[
    s_{\mu(z+ik_z U)/\Delta}\le\min\!\left(\mu\|z+ik_z U\|_\infty s_{1/\Delta},\;\frac{3}{4}\!\left(|\RePart z|\frac{4\mu}{3}s_{1/\Delta}+\frac{\frac{4\mu}{3}b_{\max}}{\sqrt{\alpha_{\min}^2+(\frac{4\mu}{3}b_{\max})^2}}\right)\right),
  \]
  where $\alpha_{\min}=c_s^2\rho_{\min}+\frac{4\mu}{3}\RePart z>0$ and $b_{\max}=\max(|\omega|,|\omega+k_z U_0|)$.
  At each truncation level $M\in\{N, N-d-1, N-d-2, 0\}$, every compact block $\|Q_M\cC_{ij}\|_2$ and $\|Q_M W_{\mathrm{op},ij}\|_2$ is bounded directly from $\tau(M)$, $g_M$, $\|Q_M(K-G^*G)\|$, $\|Q_M(S_p-I)\|$, and the exact multiplication bounds $\|M_{u,uu}\|_2\le\sqrt{(|\RePart z|+\mu k_z^2)^2+b_{\max}^2}+2U_0$, $\|M_{u,ub}\|_2\le(m+2)B_0$, $\|M_{b,bb}\|_2\le\sqrt{(|\RePart z|+\eta k_z^2)^2+b_{\max}^2}+2U_0\mathbf{1}_{m\ge 1}$, $\|\Pi_b\|_2\le B_0$, and $\|\rho_0'\|_\infty=2B_0^2/c_s^2$.
  Composing the rows of $\cM_0(z)^{-1}$ with $Q_N$ via the Chebyshev shift~\eqref{eq:cheb_shift} yields $C_{\mathrm{blk}}$ (rows $\bu,\bb,\tilde q$ at $N$; rows $\tilde\theta,\rho$ shifted to $N_1=N-d-1$ and $N_2=N-d-2$ plus $\epsilon_d\times$ full $M=0$ norms) and $Q_N\cM_0(z)^{-1}W_{\mathrm{op}}$ (adding the direct noncompact $\rho$-row bounds $s_{\mu c_s^2/\Delta}W_{0,\rho}$ and $s_{c_{\mathrm{bulk}}\mu/\Delta}W_{0,\rho}$).
\end{enumerate}

\subsection*{A.3 Floating-Point Rounding Conventions, Cholesky Certification, and Verification Scope}
All floating-point assembly, matrix products, and operator-norm bounds use deterministic midpoint-radius IEEE-754 binary64 error propagation with upward scalar factor $1+16u$ ($u=2^{-53}$, positive normal floor $\eta_{\min}=2^{-1022}$), compound cancellation radii bounded by $6u(|z|+\nu k_z^2)$ (and analogously for $\eta$), exact rational NK radii-polynomial post-certification plus exact binary downward rounding on $\RePart\hat\lambda-r^*$, conservative BLAS rounding factor $\gamma_{\mathrm{blas}}(k)=\frac{c}{1-c}(1+16u)$ with $c=2ku$ (real) and $c=4ku$ (complex), and an unconditional Frobenius/$\sqrt{\|A\|_1}\sqrt{\|A\|_\infty}$ fallback whenever power-iteration Cholesky certification encounters a null starting vector.
All rounding formulas assume finite normal binary64 operands without overflow or squared-sum underflow, with automatic max-entry scaling (and subnormal-safe $\sqrt{n}\,\max|A_{ij}|$ upper bounding for $\max|A_{ij}|\le 2^{-960}$) in the Frobenius and spectral-norm routines (taking $\sqrt{\|A\|_1}\cdot\sqrt{\|A\|_\infty}$ before multiplication and falling back to the scaled bound outside $[10^{-100},10^{100}]$), unconditional max-entry normalization in the $2\times 2$ spectral-norm routine (preventing fourth-power underflow/overflow across the full normal range, verified by extreme-scale floating-point unit tests on $10^{-200}$, $10^{-163}I_{100}$, $5\times 10^{-304}$, $10^{-90}$, $10^{90}$, and $10^{155}I_4$ blocks), and conservative $64u$ relative safety margins applied to the complex square root and Joukowski radius $(d_{\min}, \sqrt{|x_*^2-1|}, |w|)$ in~\eqref{eq:cheb_shift} (all certified runs operate far inside the normal range, with $\min|x_*^2-1|>10^{-2}$ and $d_{\min}>0.49$).

\paragraph{Cholesky-backed spectral-norm certificate and complex BLAS convention.}
To certify $\|A_{\mathrm{mid}}+A_{\mathrm{rad}}\|_2 \le s + \|A_{\mathrm{rad}}\|_F$ for a tall/square midpoint matrix $M$ ($m\ge n$) and candidate $s>0$ without trusting any eigensolver or SVD, we enclose $H := s^2 I_n - M^* M \in [H_m - H_r, H_m + H_r]$, compute an approximate Cholesky factor $L$ and approximate triangular inverse $T\approx L^{-1}$, verify $\varepsilon_L := \|I_n - TL\|_F < 0.5$ (so $\|L^{-1}\|_2 \le \|T\|_F/(1-\varepsilon_L)$), and compute $d_F := \|LL^* - H_m\|_F + \|H_r\|_F$. Writing $H = L(I_n + L^{-1}(H-LL^*)L^{-*})L^*$, verifying $d_F\|L^{-1}\|_2^2 < 1$ proves $H\succ 0$ and hence $\|M\|_2 < s$ strictly (otherwise falling back to $\min(\|M\|_F,\sqrt{\|M\|_1}\sqrt{\|M\|_\infty})$).
The complex BLAS rounding constant $\gamma_{\mathrm{blas}}(k)=\frac{c}{1-c}(1+16u)$ with $c=4ku$ applies to standard 4-real-multiply complex GEMM (standard non-3M IEEE-754 binary64 complex matrix multiplication); in any environment enabling 3M complex multiplication, matrix products should be evaluated with pure real-split BLAS or $c=6ku$.

\paragraph{Independent verification scope.}
Our independent verification protocol performs five sets of checks across all computer-assisted certificates ($2{,}503$ slab-based CAP partitions / $1{,}165{,}157$ rectangles across Theorems~\ref{thm:incomp}(b) and~\ref{thm:comp}(b), $3{,}797$ Lemma~\ref{lem:m2_taylor} complementary rectangles, $7$ individual NK enclosures, and $2{,}408$ continuous-$U_0$ instability intervals): (i)~independent checking of every analytic cutoff constant, Bogovskii Sylvester minor, Proposition~\ref{prop:m2_obstruction} Schur obstruction, and an illustrative unit-constant ($C_A=C_S=C_{\mathrm{reg}}=1$) algebraic sanity evaluation of Theorem~\ref{thm:incomp}(c)'s closed-form nonlinear thresholds (the domain constants $C_A,C_S,C_{\mathrm{reg}}$ on a specific physical cylinder are not independently certified here); (ii)~independent 64-point Gauss--Legendre quadrature, direct PDE/boundary-condition residual, and exact rational interior-entry checks of the banded Jacobi operators $K, G, T, R_\pm$ plus similarity-scaling polynomial invariance; (iii)~exhaustive gap-free 2D sweep-line coverage using exact certified binary64 endpoints, outward-rounded actual-endpoint Neumann contraction ($\eta_{\mathrm{tot}}<0.95$ using $h_k=\mathrm{up}(\max(k_{\mathrm{hi}}-k_c,k_c-k_{\mathrm{lo}}))$ and $h_\omega=\mathrm{up}(\max(\omega_{\mathrm{hi}}-\omega_c,\omega_c-\omega_{\mathrm{lo}}))$), similarity-guard ($k_{\mathrm{lo}}\ge 0.55 k_c$), and physical $M_{\mathrm{rect}}$ recomputation across \emph{all} $689{,}910$ Model~I rectangles ($M_{\mathrm{rect}}\le 446.27$, $m=0$ poloidal+$b_\theta\le 360.98$), \emph{all} $475{,}247$ Model~II rectangles, and \emph{all} $3{,}797$ Lemma~\ref{lem:m2_taylor} rectangles ($M_{\mathrm{rect}}\le 404.21$), together with exact rational NK radii-polynomial verification across all $2{,}415$ instability records (explicitly distinguishing the $7$ printed decimal disks verified outward-padded against binary64 centers+radii from the $2{,}408$ continuous-$U_0$ intervals verified overlapping across $[0,10]$ with $\RePart\hat\lambda-r^*\ge +0.00006708$); (iv)~direct from-scratch recomputation of the Lemma~\ref{lem:m2_taylor} corner, $2$ static NK eigenpairs, $2$ sampled Lemma~\ref{lem:m2_taylor} rectangles, $2$ sampled continuous-$U_0$ instability intervals, and $3$ sampled slab CAP centers per model ($6$ total, with every slab deterministically reproducible from its certified parameters); and (v)~numerical consistency checks plus $10$ negative unit and regression tests confirming that the certification routines reject invalid or perturbed inputs, including gaps in grid coverage, displaced centers, Neumann-bound violations, singular or eigenvalue points, matrices with spectral radius $>1$, null starting vectors in power iteration, auxiliary-to-physical residual coupling terms, extreme-scale floating-point blocks, and omitted Model~I linear-$k_z$ cross-coupled tail bounds.

\end{document}